\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\newcommand{\versiondate}{December 22, 2026}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Uniform open image for rank-two Drinfeld modules (Version 3)},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3, \versiondate}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{introthm}{Theorem}

\newtheorem{introcor}[introthm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\FQ}{\mathbb{F}_Q}
\newcommand{\Fbar}{\overline{\mathbb{F}}_q}
\newcommand{\kbar}{\overline{k}}
\newcommand{\Ahat}{\widehat{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fd}{\mathfrak{d}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fh}{\mathfrak{h}}
\newcommand{\fD}{\mathfrak{D}}
\newcommand{\nuG}{\nu_{\mathrm{G}}}
\newcommand{\qb}[1]{[#1]_q}
\newcommand{\wsum}{\sideset{}{^*}\sum}
\newcommand{\tsum}{\sideset{}{^*}{\mathop{\textstyle\sum}}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\gon}{gon}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\divv}{div}

\title{Uniform open image for rank-two Drinfeld modules}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}


\begin{document}

\begin{abstract}
Let $q$ be a prime power, $A=\Fq[T]$ and $k=\Fq(\theta)$, with $A$ mapped
to $k$ by $T\mapsto\theta$.  We prove that for every integer $D\ge1$ there
is a constant $C(q,D)$ with the following property: for every finite
extension $L$ of $k$ of degree at most $D$ and every Drinfeld $A$-module
$\phi$ of rank two over $L$ with characteristic map $T\mapsto\theta$ and
$\End_{\overline L}(\phi)=A$, the image of the adelic Galois representation
of $\phi$ has index at most $C(q,D)$ in $\GL_2(\Ahat)$.  Moreover the
residual image at every prime of degree larger than a bound depending only
on $q$ and $D$ contains $\SL_2$, and the closed commutator subgroup of the
adelic image contains a principal congruence subgroup of $\SL_2(\Ahat)$
whose level depends only on $q$ and $D$.  As consequences, primitive
isogenies over extensions of bounded degree have kernels of bounded size,
and division fields have degree bounded below by the order of $\GL_2$ over
the corresponding quotient of $A$, up to the constant.  The main
large-prime input is a projective division bound.
Fix $q$ and an integer $D_0\ge1$.  There is an integer $N_0(q,D_0)$ with
the following property.  Let $g\in\kbar$ be such that the Drinfeld module
$\phi_T=\theta+g\tau+\tau^2$ satisfies $\End_{\kbar}(\phi)=A$, let
$F\subset\kbar$ be a field containing $k(g)$ with $[F:k]\le D_0$, and let
$\lambda$ be a prime of $A$ of degree $n>N_0(q,D_0)$.  Then no
one-dimensional $\mathbb{F}_{q^{2n}}$-subspace of
$\phi[\lambda]\otimes_{A/\lambda}\mathbb{F}_{q^{2n}}$ is stable under $G_F$.
Here $G_F$ is the absolute Galois group of $F$ and acts through
the first factor.
To prove the bound we compare the conjugates of the coordinates
of a putative stable line, use the Frobenius twist to amplify
their contacts, and bound the different
of the field they generate.  At the finitely many small primes
we combine a
finite-level commutator certificate with the finiteness of points of
bounded degree on Drinfeld modular curves.  We deduce this finiteness
from Hrushovski's function-field Mordell--Lang theorem, the analytic
uniformization of Gekeler and Reversat, and a lower bound for
geometric gonality.  For every $q$ and each fixed odd-degree
prime, reduction at that prime gives a bound linear in the
index for levels prime to it.  We do not make $C(q,D)$ explicit.
\end{abstract}

\maketitle

\begin{center}
\small Version 3 (\versiondate)
\end{center}

\section{Introduction}
\label{sec:intro}

\subsection{Setting}

Let $q$ be a power of a prime $p$, let $A=\Fq[T]$, and let $k=\Fq(\theta)$
be a rational function field, regarded as an $A$-field through
$T\mapsto\theta$.  Throughout, $L$ denotes a finite extension of $k$ inside a
fixed algebraic closure $\kbar$, $L^{\rm sep}$ its separable closure in
$\kbar$, and $G_L=\Gal(L^{\rm sep}/L)$.  A Drinfeld $A$-module of rank two
over $L$, with characteristic map $T\mapsto\theta$, is given by
\[
  \phi_T=\theta+g\tau+\Delta\tau^2,\qquad g\in L,\ \Delta\in L^\times,
\]
where $\tau$ is the $q$-th power map and $\phi$ extends to an
$\Fq$-algebra homomorphism $a\mapsto\phi_a$ from $A$ to the twisted
polynomial ring $L\{\tau\}$ \cite{Dri74,Gos96}.  For a nonzero $a\in A$
the $a$-division points $\phi[a]$ form a free $A/a$-module of rank two
inside $L^{\rm sep}$, and $G_L$ acts on them.  Passing to the limit gives
the adelic representation
\[
  \rho_\phi\colon G_L\longrightarrow\GL_2(\Ahat),\qquad
  \Ahat=\varprojlim A/a=\prod_\lambda A_\lambda,
\]
and its reductions $\bar\rho_{\phi,\lambda}\colon G_L\to\GL_2(A/\lambda)$ at
the primes $\lambda$ of $A$ (monic irreducible polynomials).  Pink and
R\"utsche proved that if $\End_{\overline L}(\phi)=A$ then $\rho_\phi(G_L)$
is open in $\GL_2(\Ahat)$ \cite{PR09}.  This is the Drinfeld analogue
of Serre's open image theorem for elliptic curves without complex
multiplication over number fields \cite[\S4.4, Thm.~3, p.~299]{Ser72}.
The index can depend on $\phi$.
For elliptic curves over $\mathbb Q$ without complex multiplication,
Serre asked whether the residual image is surjective at every prime
above a bound independent of the curve \cite[\S4.3, p.~299]{Ser72}.
Mazur \cite[Thm.~1, pp.~129--130]{Maz78} gave a finite list containing
all possible prime degrees of rational isogenies of elliptic curves
over $\mathbb Q$.

\subsection{Results}

We prove the following uniform form of the open image theorem in rank two.

\begin{introthm}
\label{thm:A}
Fix a prime power $q$ and an integer $D\ge1$.  There are a constant
$C(q,D)$, an integer $N(q,D)$ and a nonzero $\fa_{q,D}\in A$ such that
for every finite extension $L/k$ with $[L:k]\le D$ and every Drinfeld
$A$-module $\phi$ of rank two over $L$ with characteristic map
$T\mapsto\theta$ and $\End_{\overline L}(\phi)=A$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $[\GL_2(\Ahat):\rho_\phi(G_L)]\le C(q,D)$;
\item $\bar\rho_{\phi,\lambda}(G_L)\supseteq\SL_2(A/\lambda)$ for every
      prime $\lambda$ of $A$ with $\deg\lambda>N(q,D)$;
\item the closure of the commutator subgroup of $\rho_\phi(G_L)$ contains
      the principal congruence subgroup
      $\ker\bigl(\SL_2(\Ahat)\to\SL_2(A/\fa_{q,D})\bigr)$.
\end{enumerate}
\end{introthm}

The degree $[L:k]$ is the total degree; $L$ need not be separable over $k$.
Our proof does not produce explicit values of $C(q,D)$, $N(q,D)$ or
$\fa_{q,D}$.

Call an isogeny of Drinfeld modules \emph{primitive} if its kernel contains
$\phi[\lambda]$ for no prime $\lambda$ of $A$.

\begin{introcor}
\label{cor:B}
Let $q$, $D$, $L$ and $\phi$ be as in Theorem~\ref{thm:A}, and put
$C=C(q,D)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $L'/L$ is a finite extension of degree at most $d$ and
      $f\colon\phi\to\psi$ is a primitive isogeny defined over $L'$, then
      $\#\ker f\le C d$.
\item For every nonzero $a\in A$,
      $[L(\phi[a]):L]\ge\#\GL_2(A/a)/C$.
\end{enumerate}
\end{introcor}

For a fixed module and field, Breuer
\cite[Thm.~3.1, Prop.~4.1 and Cor.~4.2]{Bre10} records the
finite-level index bound from Pink--R\"utsche and gives the
stabilizer argument for cyclic isogenies.  In generic characteristic
with geometric endomorphism ring $A$, his exponent of the
extension degree for rank $r\ge2$ is $1/(r-1)$, already one
in rank two.  In Corollary~\ref{cor:B} the same $C(q,D)$
works in both parts throughout the family of Theorem~\ref{thm:A}.
For $L=L'=k$, \cite[Thm.~1.1]{IS26} even gives
$\#\ker f\le q^2$ in (a), since the nontrivial primitive kernels
are cyclic and the higher-degree exceptions have complex multiplication.

The proof of Theorem~\ref{thm:A}(b) rests on the following bound, which
contains both the split and the nonsplit Cartan cases.  For a prime
$\lambda$ of degree $n$ we regard $\mathbb{F}_{q^{2n}}$ as an extension of
$A/\lambda$ through a fixed embedding, and we let $G_F$ act on
$\phi[\lambda]\otimes_{A/\lambda}\mathbb{F}_{q^{2n}}$ through the first
factor.

\begin{introthm}
\label{thm:C}
Fix $q$ and an integer $D_0\ge1$.  There is an integer $N_0(q,D_0)$ with
the following property.  Let $g\in\kbar$ be such that the Drinfeld module
$\phi_T=\theta+g\tau+\tau^2$ satisfies $\End_{\kbar}(\phi)=A$, let
$F\subset\kbar$ be a field containing $k(g)$ with $[F:k]\le D_0$, and let
$\lambda$ be a prime of $A$ of degree $n>N_0(q,D_0)$.  Then no
one-dimensional $\mathbb{F}_{q^{2n}}$-subspace of
$\phi[\lambda]\otimes_{A/\lambda}\mathbb{F}_{q^{2n}}$ is stable under $G_F$.
\end{introthm}

By Lemma~\ref{lem:normalize}, every rank-two module over $L$ is isomorphic,
over an extension of $L$ of degree at most $q^2-1$, to a module of the
form $\tilde\phi_T=\theta+g'\tau+\tau^2$.

\subsection{The method}
\label{subsec:method}

The proof has a large-prime part and a small-prime part.

At a large prime $\lambda$ the residual image either contains $\SL_2$ or,
after an extension of degree at most two, fixes a geometric line in the
$\lambda$-division points (Section~\ref{sec:large}); the inertia groups at
the places above $\lambda$ supply a large torus or a large unipotent group,
and an elementary generation argument does the rest.  Theorem~\ref{thm:C}
excludes the line.  Its proof does not choose a generator of the line.  The
two coordinates of the line in the Moore basis, evaluated at the $n$
conjugate roots of $\lambda$, form a projective \emph{packet}: an array of
points of $\PP^1$ satisfying a first-order Frobenius difference equation
whose matrix is linear in the coefficient variable.  The heights of the
packet points are bounded independently of $n$.  Twisting by the $\ell$-th
power of Frobenius multiplies the contact of two packets at a place by
$q^\ell$, while the cost of expressing the twisted contact in the original
coordinates grows only linearly in $\ell$, because it is measured by the
degree in the coefficient variable.  This yields detectors: either the
packets of two conjugate fields are far apart at almost all places, or they
satisfy a bilinear relation of bounded degree, and the latter case produces
an isogeny that is detected in turn.  At a pole of the module coefficient
$g$ the detector alone is too weak; there, an interpolation of the packet
in the coefficient variable shows that the packet coefficients have
explicitly separated valuations, and two packets that are close in the
uniformizer are then closer by exactly the amount the detector loses.  The
outcome is that the different of the field generated by the packet is small
compared with the height of $g$.  A differential computation shows the
opposite inequality, which bounds the height of $g$, so that only finitely
many $g$ occur and the individual theorem of Pink and R\"utsche finishes
the proof.  The determinant is controlled by the Carlitz module, and
explicit commutator identities lift $\SL_2(A/\lambda)$ to $\SL_2(A_\lambda)$
and show that distinct large primes are independent.

At the finitely many small primes we use a finite-level certificate: either
the index of the image grows by a factor of two between two fixed levels,
or the commutator subgroup contains a fixed principal congruence subgroup.
At one fixed level, a high index places the module on a Drinfeld modular
curve of large gonality, and such a curve has only finitely many points of
bounded degree.  We adapt Frey's argument over number fields
\cite{Fre94} (see also Abramovich--Harris \cite{AH91}), using
Hrushovski's function-field Mordell--Lang theorem
(Fact~\ref{fact:Hr}) in place of Faltings's theorem.
As Armana, Ho and Papikian explain
\cite[v1, Thm.~5.3, p.~23, and \S5.2, p.~26]{AHP24}, Schweizer
\cite{Sch03} used Hrushovski's theorem on the Drinfeld modular curves
$X_0(\mathfrak p^e)$.  For fixed $q$, $d\ge1$ and prime $\mathfrak p$
of $A$, he bounded the size of the $\mathfrak p$-primary part of the
$L$-rational torsion uniformly over all extensions $L/k$ of degree
at most $d$ and all rank-two Drinfeld $A$-modules over $L$.
For every $q$, Proposition~\ref{prop:gonality} gives a lower
bound for geometric gonality linear in the index when the levels
avoid a fixed prime $\mathfrak p$ of odd degree.  Its coefficient
depends on $q$ and $\deg\mathfrak p$.  The spectral bound of
Cornelissen, Kato and Kool at $\infty$ \cite[Thm.~8.4]{CKK15}
has positive coefficient here only for $q\ge5$.
For an earlier nonlinear gonality bound for $X_0(\mathfrak n)$ over the
rational function field via finite-prime point counting, see Schweizer
\cite[Thm.~2.4]{Sch04}, as recalled by Cornelissen, Kato and Kool
\cite[Rem.~8.9]{CKK15}.  We use reduction at $\mathfrak p$.  In
characteristic $\mathfrak{p}$ the points above $j=0$ are supersingular, and
the $q^{2\deg\mathfrak{p}}$-power Frobenius acts on them as the central
element $\mathfrak{p}$ of $\GL_2(A/\fa)$, so a twisted Frobenius fixes them
on every quotient $M_\fa/\cJ$; and a curve over a finite field with many
fixed points of a twisted Frobenius has large geometric gonality
(Lemma~\ref{lem:frobbound}), in the spirit of Ogg \cite{Ogg74} and Poonen
\cite{Poo07}.  The good reduction away from the level used in
Fact~\ref{fact:goodred} goes back to Drinfeld \cite{Dri74}.  See
\cite[v1, Thm.~5.5.1(i)--(iv), p.~24]{Tae06} for the full-level
compactification in that fact.  Lehmkuhl \cite{Leh09} describes a
compactification of moduli schemes of rank-two Drinfeld modules
with level structure.
The hypothesis that the Jacobian has no constant part comes
from the analytic uniformization of Gekeler and Reversat \cite{GR96}, and
finite generation of the Mordell--Weil group from Lang--N\'eron
(Fact~\ref{fact:LN}).

\subsection{Related work}

For a Drinfeld module of rank $r$ in generic characteristic over a
finitely generated field $K'$ with $\End_{\overline{K'}}(\phi)=A$,
Pink and R\"utsche \cite[Thm.~0.1, author version]{PR09} prove
openness in $\GL_r(\Ahat)$ for each fixed module.  For related work
on simple $\tau$-modules of dimension one, see Gardeyn \cite{Gar03}
and the discussion in \cite[author version, Appendix~A, p.~18]{PR09}.
Zywina \cite[Thm.~1.2]{Zyw11} gave, for each odd $q\ge5$, an explicit
rank-two module over $k$, $\phi_T=\theta+\tau-\theta^{q-1}\tau^2$, whose
adelic Galois representation is surjective.
Chien-Hua Chen \cite[Thms.~4.4, 5.4, 5.7 and~6.2]{Che21} studied adelic surjectivity in rank
two for even $q$ and for $q=3$.

For rank two over $k$, Zywina
\cite[Thms.~1.2(ii)--(iii) and~9.1]{Zyw25} considers pairs
$(g,\Delta)\in A^2$ with $\Delta\ne0$, ordered by maximum
degree.  On a set of density one the adelic index divides
$q-1$ for $q>2$ and $4$ for $q=2$, every $\lambda$-adic
projection is full, and the commutator subgroup of the image
equals that of $\GL_2(\Ahat)$.  The latter is $\SL_2(\Ahat)$
for $q>2$.  For $q=2$ it has index four in $\SL_2(\Ahat)$
and contains the principal kernel of level $T(T+1)$
\cite[Rem.~1.3(ii) and Prop.~2.9]{Zyw25}.

For odd $q$ and rank $r\ge3$, Ray \cite[Thm.~A]{Ray26} obtains adelic
index dividing $q-1$ for a density-one set of polynomial tuples
$(g_1,\ldots,g_r)$ ordered by maximum degree, with
$\phi_T=\theta+g_1\tau+\cdots+g_r\tau^r$ over $k$.

Ishii and Sakamoto \cite[Thm.~1.1]{IS26} determine
$Y_0(\mathfrak n)(k)$, the noncuspidal $k$-points of
$X_0(\mathfrak n)$.  This classifies rational cyclic isogenies of
rank-two modules over $k$.  They also give a uniform bound for
the number of isomorphism classes in a $k$-isogeny class
\cite[Thm.~1.6]{IS26}.

For non-CM rank-two modules over $k$ and odd $q$, Imin Chen
and Yoonjin Lee \cite[Thm.~2.1]{CL19} give explicit
module-dependent bounds in the Borel and Cartan-normalizer
cases of residual nonsurjectivity, allowing separately for bad
reduction at $\lambda$ and $\#(A/\lambda)\le5$.  In arbitrary
rank, Chien-Hua Chen \cite[Thm.~1.1]{Che24} bounds the degree
of a prime of reducibility over $A/\lambda$ in terms involving
the field degree and the module height, for generic characteristic
and geometric endomorphism ring $A$.

In a preprint submitted on 14 December 2026, Chien-Hua Chen
\cite[Thm.~A and Cor.~A]{Che26} treats rank two over $k$ for
odd $q$.  With good reduction at every finite prime, complex
multiplication is equivalent to $j=0$, and for $j\ne0$ the
residual image is $\GL_2(A/\lambda)$ whenever $\deg\lambda\ge3$.
For $j=c h^{q+1}$ with $c\in\Fq^\times$ and $0\ne h\in A$,
Corollary~A gives containment of $\SL_2(A/\lambda)$ in the same
degree range, allowing bad reduction.

Combining Ishii--Sakamoto with Chen gives a special case of
Theorem~\ref{thm:C} over $k$.  Suppose $q$ is odd,
$n=\deg\lambda\ge3$, $\End_{\kbar}(\phi)=A$ and $\phi$ has
good reduction at $\lambda$, with no reduction hypothesis at
other primes.  A stable line over
$A/\lambda$ would give a $k$-point of $Y_0(\lambda)$, excluded
by \cite[Thm.~1.1]{IS26} since the exceptional points have
complex multiplication.  A stable line over $\mathbb F_{q^{2n}}$
not defined over $A/\lambda$ has a distinct stable conjugate
under coefficient Frobenius.  The image fixes both lines
individually, hence lies in a nonsplit Cartan.  Indeed, in a
basis formed by a vector and its conjugate the diagonal entries
are $a,a^{q^n}$.  By \cite[\S3, Thm.~3.4]{Che26} containment in
its normalizer would force equality with the normalizer, which
also contains an element interchanging the lines.  Here $p\nmid2$
and $q^n-1>2$, as required.

For each prime power $q$ and degree bound $D_0$,
Theorem~\ref{thm:C} gives one threshold for all normalized
modules with $\End_{\kbar}(\phi)=A$ and all fields
$F\supseteq k(g)$ with $[F:k]\le D_0$, even when $g$ has a
pole above the moving prime.  Theorem~\ref{thm:A} covers every
eligible module, including
polynomial pairs over $k$ with geometric endomorphism ring $A$ outside Zywina's density-one set and modules defined only over extensions.
It gives a common adelic index bound and a common commutator level.
Our proof gives no explicit values for these bounds.

Poonen \cite[Conj.~2]{Poo97} conjectured that the torsion of Drinfeld
modules of fixed rank over extensions of $k$ of bounded degree is uniformly
bounded, and proved it in rank one.  In rank two and in the same setting,
Schweizer \cite{Sch03} (as stated in \cite[Thm.~5.3, p.~23]{AHP24})
bounded the $\mathfrak p$-primary torsion uniformly for each fixed
prime $\mathfrak p$ of $A$,
Cornelissen, Kato and Kool \cite[Cor.~11.4]{CKK15} extended this to more
general function fields when $q^{\delta}\ge5$, where $\delta$ is the degree of
the place at infinity (their proof uses the constant of
\cite[Thm.~8.4]{CKK15}), and P\'al
\cite[Thms.~1.4 and~1.6]{Pal10} proved the conjecture in rank two for $q=2$
and $L=k$.  Armana, Ho and Papikian survey these results \cite[\S5]{AHP24}.
For $A=\Fq[T]$ the conjecture is proved in every rank in
\cite[Thm.~5]{Bak26}: a Drinfeld $A$-module of rank $r\ge1$ over a finite
extension $L$ of $k$ with characteristic map $T\mapsto\theta$ has at most
$\bigl(10^7(r+1)^4q^{8r}[L:k]\bigr)^{4r(r+1)(2r+1)}$ torsion points in $L$.
Armana, Ho and Papikian also describe Chen's examples
\cite[\S4.2, Counterexample~1, p.~60]{Che22}. For $q\equiv1\pmod4$
and each monic prime $\lambda\in A$ of odd degree, the module over $k$
given by $\phi_T=\theta+\tau-\lambda(\theta)\tau^2$ has non-surjective
residual representation at $\lambda$ \cite[Rem.~5.6(1)]{AHP24}.
Accordingly,
Theorem~\ref{thm:A}(b) asserts only that the residual image contains
$\SL_2(A/\lambda)$, and the determinant is described separately in
Proposition~\ref{prop:det}.  Armana, Ho and Papikian ask
whether the index bound in the open image theorem of Pink and
R\"utsche can be taken independently of the module
\cite[\S5.1, Thm.~5.5 and the paragraph after it]{AHP24}.
Theorem~\ref{thm:A}(a) gives such a bound in rank
two.  To our knowledge, no earlier adelic index bound with
constant depending only on $q,D$ covers every rank-two module
with geometric endomorphism ring $A$ over every finite extension
of $k$ of total degree at most $D$.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Drinfeld modules and normalization}
\label{subsec:normal}

Let $\phi$ be a Drinfeld $A$-module of rank two over $L$ as in the
introduction.  For $0\ne a\in A$ the derivative of $\phi_a(x)$ is
$a(\theta)\ne0$, so $\phi[a]\subset L^{\rm sep}$.  For a nonunit
$a$, applying \cite[author version, \S0, p.~1]{PR09} to the ideal
$(a)$ gives $\phi[a]\cong(A/a)^2$ as $A/a$-modules.  For a unit
$a$ both sides are zero.
An \emph{isogeny} $f\colon\phi\to\psi$ over a field $L'\supseteq L$ is a
nonzero $f\in L'\{\tau\}$ with $f\phi_a=\psi_af$ for all $a\in A$.  Comparing
the lowest terms of $f\phi_T=\psi_Tf$ shows that the lowest term of $f$ is
linear: if it were $c\tau^j$ with $j>0$ we would get
$c\theta^{q^j}=\theta c$.  Hence $f$ is separable, its kernel
$\ker f=\{x\in\kbar:f(x)=0\}$ is a finite $A$-submodule of the torsion of
$\phi$, and $\#\ker f=q^{\deg_\tau f}$.

We call $\phi$ \emph{normalized} if $\Delta=1$, that is,
$\phi_T=\theta+g\tau+\tau^2$.

\begin{lemma}
\label{lem:normalize}
Let $\phi_T=\theta+g\tau+\Delta\tau^2$ over $L$, let $\xi\in\kbar$ with
$\xi^{q^2-1}=\Delta^{-1}$, and put $L'=L(\xi)$.  Then
$\tilde\phi:=\xi^{-1}\phi\,\xi$ is the normalized module
$\tilde\phi_T=\theta+g\xi^{q-1}\tau+\tau^2$ over $L'$, the map
$x\mapsto\xi^{-1}x$ is a $G_{L'}$-equivariant isomorphism of $A$-modules
from the torsion of $\phi$ to that of $\tilde\phi$, and $[L':L]\le q^2-1$.
In particular $\End_{\kbar}(\tilde\phi)\cong\End_{\kbar}(\phi)$, and
$\rho_{\tilde\phi}(G_{L'})$ is conjugate in $\GL_2(\Ahat)$ to
$\rho_\phi(G_{L'})\subseteq\rho_\phi(G_L)$.
\end{lemma}

\begin{proof}
$\xi^{-1}(\theta+g\tau+\Delta\tau^2)\xi
=\theta+g\xi^{q-1}\tau+\Delta\xi^{q^2-1}\tau^2$, and $\xi\in L'$ is fixed by
$G_{L'}$.  For $a\in A$ we have $\tilde\phi_a=\xi^{-1}\phi_a\xi$, so $\tilde\phi_a(\xi^{-1}x)=\xi^{-1}\phi_a(x)$;
hence $x\mapsto\xi^{-1}x$ maps the torsion of $\phi$ $A$-linearly onto that of $\tilde\phi$, and it
commutes with $G_{L'}$ because $\xi\in L'$.  The degree $[L':L]$ is at most the degree $q^2-1$ of
$X^{q^2-1}-\Delta^{-1}$.  The map $f\mapsto\xi^{-1}f\xi$ is a ring isomorphism
$\End_{\kbar}(\phi)\to\End_{\kbar}(\tilde\phi)$.  If $\alpha$ is a compatible system of bases of
the torsion of $\phi$, then $\xi^{-1}\alpha$ is one for $\tilde\phi$, and in these bases
$\rho_\phi$ and $\rho_{\tilde\phi}$ agree on $G_{L'}$; another choice of bases conjugates the image.
\end{proof}

\subsection{The determinant}

\begin{proposition}
\label{prop:det}
Let $\phi_T=\theta+g\tau+\Delta\tau^2$ over $L$ and let $\psi$ be the
rank-one module $\psi_T=\theta-\Delta\tau$.  For every nonzero $a\in A$ the
character $\det\bar\rho_{\phi,a}\colon G_L\to(A/a)^\times$ is the character
of $G_L$ on $\psi[a]$.  Consequently
\begin{equation}\label{eq:det}
  [\Ahat^\times:\det\rho_\phi(G_L)]\le(q-1)[L:k].
\end{equation}
If $\phi$ is normalized, then $\psi_T=\theta-\tau$ does not depend on
$\phi$.
\end{proposition}

For the relation between the determinant and van der Heiden's
Weil pairing \cite{vdH04}, see Katen
\cite[v1, \S1, p.~2, and Thm.~4.3, p.~17]{Kat20}.
For the Carlitz module $C_T=\theta+\tau$,
the theory of Carlitz and Hayes \cite{Car38,Hay74} gives
$\Gal(k(C[a])/k)\cong(A/a)^\times$ for every monic $a$ of positive
degree, via the action on $C[a]$ \cite[Ex.~3.5]{AHP24}.
Thus $\rho_C(G_k)$ surjects at every finite level and, being compact,
equals $\Ahat^\times$. We include the short proof of the determinant formula.

\begin{proof}
Replacing $a$ by its monic associate preserves the ideal and both
kernels, since a nonzero constant acts by an invertible scalar.
For a unit the torsion modules are zero and both characters are
trivial.  For the character identity it remains to take $a$ monic
of positive degree.  Put $R=A/a$ and $t=T\bmod a$.  Each free
rank-one $A/a$-summand of $\phi[a]$ becomes, on tensoring over
$\Fq$ with $R$, a copy of $R[U]/(a(U))$ of rank $\deg a$ over
$R$, with $T\otimes1$ acting as $U$.  On this copy multiplication
by $U-t$ has kernel freely generated over $R$ by
\[
 h(U)=\frac{a(U)-a(t)}{U-t}.
\]
Indeed $a(U)=(U-t)h(U)$ in $R[U]$, and the monic factor $U-t$
can be cancelled there.  Every multiple of $h$ modulo $a(U)$
is a scalar multiple since $Uh=th$, and these scalar multiples
are distinct since $h$ is monic of degree $\deg a-1$.  Thus the
kernel of $T\otimes1-1\otimes t$ on $\phi[a]\otimes_{\Fq}R$ is
free of rank two over $R$.  On this kernel the forms $x\mapsto x$
and $x\mapsto x^q$, extended $R$-linearly to
$\kbar\otimes_{\Fq}R$, give a $2\times2$ matrix $\cU$ over
$\kbar\otimes_{\Fq}R$.  It is invertible.  Indeed,
the maximal ideals of the finite $\kbar$-algebra $\kbar\otimes_{\Fq}R$
correspond to the roots $t_i\in\Fbar$ of $a$; modulo such an ideal the two
generators specialize to a basis of the kernel $V_i$ of $T-t_i$ on
$\phi[a]\otimes_{\Fq}\kbar$, a two-dimensional space, because
$a(U)/(U-t_i)$ generates the kernel of $U-t_i$ on $\kbar[U]/(a(U))$.  On
$V_i$ the forms $r_j\colon x\mapsto x^{q^j}$ satisfy
$\Delta^{q^j}r_{j+2}=(t_i-\theta^{q^j})r_j-g^{q^j}r_{j+1}$, so a vector of
$V_i$ killed by $r_0$ and $r_1$ is killed by every $r_j$; this is
impossible for a nonzero vector, since the $2\deg a$ forms $r_j$ with
$0\le j<2\deg a$ are linearly independent on the $2\deg a$-dimensional
space $\phi[a]\otimes_{\Fq}\kbar$, hence span its dual.
Indeed, for $c_j\in\kbar$ not all zero,
$\sum_jc_jX^{q^j}$ is a nonzero polynomial of degree at most
$q^{2\deg a-1}$, so it does not vanish on all $q^{2\deg a}$ points of
$\phi[a]$, which span $\phi[a]\otimes_{\Fq}\kbar$.  (Equivalently, the
Moore determinant of an $\Fq$-basis of $\phi[a]$ is nonzero.)
Let
$\sigma$ act on $\kbar\otimes R$ by $x\otimes r\mapsto x^q\otimes r$.  The
same relation gives
$\sigma\cU=\left(\begin{smallmatrix}0&1\\(t-\theta)/\Delta&-g/\Delta
\end{smallmatrix}\right)\cU$, so $d=\det\cU$ satisfies
$\sigma d=-\Delta^{-1}(t-\theta)\,d$.  The analogous construction for
$\psi$, where $x^q=-\Delta^{-1}(t-\theta)x$ on the $t$-eigenspace, gives an
invertible solution $d_\psi$ of the same equation.  The ratio $d/d_\psi$ is
a unit of $\kbar\otimes R$ fixed by $\sigma$, hence lies in $R^\times$.  Let $e_1,e_2$ be the $A/a$-basis of $\phi[a]$ that gives the two free summands, so that the
generators of the kernel are $b_c=h(U)\,e_c$ with $h=(a(U)-a(t))/(U-t)$.  An element
$\gamma\in G_L$ acts on $\phi[a]$ by a matrix $M_\gamma$ over $A/a$ in this basis; as $U$ acts on
the kernel as $t$, it acts on $(b_1,b_2)$ by $M_\gamma$ read in $R$, and it commutes with
$x\mapsto x^q$.  So $\gamma$ multiplies $d$ by $\det M_\gamma$ and $d_\psi$ by its
character on $\psi[a]$; since $d/d_\psi$ is fixed, the two characters agree.

For the index, choose $\xi\in\kbar$ with $\xi^{q-1}=-\Delta^{-1}$; then
$\xi^{-1}\psi\xi=C$, so over $L(\xi)$ the characters of $\psi$ and of $C$
coincide after an identification of their torsion.  Put $L'=L(\xi)$.  Since
$L'^{\rm sep}=L'k^{\rm sep}$, restriction to $k^{\rm sep}$ identifies
$G_{L'}$ with $\Gal(k^{\rm sep}/L'\cap k^{\rm sep})$, a subgroup of $G_k$ of
index $[L'\cap k^{\rm sep}:k]$, the separable degree of $L'/k$; this is at
most $[L':k]\le(q-1)[L:k]$.  The torsion of $C$ lies in $k^{\rm sep}$, so
$\rho_C(G_{L'})$ has index at most $(q-1)[L:k]$ in
$\rho_C(G_k)=\Ahat^\times$, and $\det\rho_\phi(G_L)$ contains
$\det\rho_\phi(G_{L'})=\rho_C(G_{L'})$.
\end{proof}

\subsection{Valuations and Gauss valuations}
\label{subsec:val}

For a field $E$ with a valuation $v$ and a polynomial or a matrix of
polynomials in a variable $t$ over $E$, the \emph{Gauss valuation} $\nuG$ is
the minimum of the valuations of the coefficients; it extends to rational
functions in $t$ and satisfies $\nuG(xy)=\nuG(x)+\nuG(y)$ for scalar
polynomials (Gauss's lemma; over the completion of $E$ this is
\cite[Prop.~1(3)]{Laz62} with $\mu=0$).  For a vector or matrix of elements of $E$, $\nu$ denotes the
minimum valuation of the entries.  For points $P,P'\in\PP^1(E)$ with
representatives $p,p'$ whose coordinates have minimum valuation zero
(\emph{primitive} representatives), the \emph{contact} is
$\dist_v(P,P')=v(p\wedge p')$, where $(x,y)\wedge(x',y')=xy'-yx'$; it does
not depend on the choice of primitive representatives.

We use Newton polygons in the following form.  Let $f=\sum_ia_iX^i\ne0$ be
a polynomial of degree $d$ over a field complete for a rank-one valuation
$v$, with roots $x_1,\dots,x_d$ in an algebraic closure, counted with
multiplicity, and let $\mu$ be a real number.  The least (resp.\ largest)
index $i$ at which $v(a_i)+i\mu$ attains its minimum $m(\mu)$ is
$\#\{j:v(x_j)>\mu\}$ (resp.\ $\#\{j:v(x_j)\ge\mu\}$), and
$m(\mu)=v(a_d)+\sum_j\min\bigl(v(x_j),\mu\bigr)$.  For a linear polynomial
$X-x$ both assertions are checked directly, and they pass to products by
\cite[Prop.~1]{Laz62}, applied to $f=a_d\prod_j(X-x_j)$ over the finite, hence complete, extension
generated by the $x_j$; here $v(0)=+\infty$, so a root $0$ is counted in
$\#\{j:v(x_j)>\mu\}$ for every $\mu$.  In the usual picture, the lower convex
hull of the points $(i,v(a_i))$ has a side of slope $s$ exactly when
$m(-s)$ is attained at two distinct indices, and a vertex at abscissa $i$
exactly when $m(\mu)$ is attained at $i$ alone for all $\mu$ in an open
interval.  By the formula for $m(\mu)$, if $a_0\ne0$, the positive
$v(x_j)$ sum to $v(a_0)-m(0)$, since $v(a_0)=v(a_d)+\sum_jv(x_j)$.  If
$m(c)$ is attained at two distinct indices, then $f$ has a root of valuation
$c$ \cite[Prop.~2 and (2.7$'$)]{Laz62}.

\subsection{Results from the literature}
\label{subsec:inputs}

Besides standard facts on global function fields and local fields (the
product formula, Newton polygons over complete discretely valued fields
(in the form stated in Section~\ref{subsec:val}),
the structure of finite extensions of such fields with finite residue
field, the local different and Riemann--Hurwitz for differentials,
as in \cite{Ser79,Sti09,Ros02}) and on
curves and abelian varieties (Abel maps, Poincar\'e reducibility, N\'eron
models; see \cite{BLR90}), we use the following results.  Each is stated in
the form in which it is used; the consequences we draw from them are proved
in the remarks and lemmas that follow them.

\begin{fact}[Pink--R\"utsche {\cite[Thm.~0.1, author version]{PR09}}]
\label{fact:PR}
Let $K'$ be a finitely generated extension of $k$ and $\phi$ a Drinfeld
$A$-module of rank $r$ over $K'$ with characteristic map $T\mapsto\theta$
and $\End_{\overline{K'}}(\phi)=A$.  Then $\rho_\phi(G_{K'})$ is open in
$\GL_r(\Ahat)$.
\end{fact}
In \cite{PR09} the adelic image lies in the product of the integral
groups at all finite places. Its openness in the finite adelic group
therefore gives openness in $\GL_r(\Ahat)$ with the induced topology.

Here $\End_{\overline{K'}}(\phi)=\End_{K'^{\rm sep}}(\phi)$.  Indeed, the
argument of Section~\ref{subsec:normal}, which does not use the rank, shows
that an endomorphism $f\ne0$ of $\phi$ over $\overline{K'}$ is separable with
kernel in the torsion of $\phi$, so $f(x)=c\prod_{y\in\ker f}(x-y)$; and
comparing leading coefficients in $f\phi_T=\phi_Tf$ shows that $c$ is a root
of $X^{q^r-1}-\beta$ for some $\beta\ne0$, a separable polynomial.

We use Fact~\ref{fact:PR} only for $r=2$, and only for one module at a time
or for finitely many modules fixed in advance, through the following
consequence.  An open subgroup of $\GL_2(\Ahat)=\prod_\mu\GL_2(A_\mu)$
contains a basic neighbourhood of the identity, of the form
$\prod_{\mu\in\Sigma}U_\mu\times\prod_{\mu\notin\Sigma}\GL_2(A_\mu)$ with
$\Sigma$ a finite set of primes and $U_\mu$ open.  Hence, under the
hypotheses of Fact~\ref{fact:PR} with $r=2$,
$\bar\rho_{\phi,\mu}(G_{K'})=\GL_2(A/\mu)$ for all but finitely many primes
$\mu$, and $[\GL_2(\Ahat):\rho_\phi(G_{K'})]<\infty$ because $\GL_2(\Ahat)$
is compact.

Let $k_\infty$ be the completion of $k$ at the place $\infty$ (the pole of
$\theta$), $\mathbb{C}_\infty$ the completion of an algebraic closure of
$k_\infty$, and fix a $k$-embedding $\kbar\subset\mathbb{C}_\infty$.

For background on Drinfeld modular curves see Gekeler \cite{Gek86}.
\begin{fact}[Drinfeld modular curves {\cite{Dri74,Pin12,Hub11}}]
\label{fact:MC}
Let $\fa\in A$ be monic of positive degree.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Rank-two Drinfeld $A$-modules with characteristic map
      $T\mapsto\theta$ and a full level-$\fa$ structure (an isomorphism
      $\alpha\colon(A/\fa)^2\to\phi[\fa]$) are classified by a smooth affine
      curve $M_\fa$ over $k$.  The group $\GL_2(A/\fa)$ acts on $M_\fa$ on
      the right by $(\phi,\alpha)\cdot h=(\phi,\alpha\circ h)$, and
      $(\phi,\alpha)\mapsto j(\phi)=g^{q+1}/\Delta$ is a morphism to the
      affine line.
\item Let $\Omega=\PP^1(\mathbb{C}_\infty)\smallsetminus\PP^1(k_\infty)$ be
      the Drinfeld upper half-plane, a connected rigid analytic space on
      which $\GL_2(k_\infty)$ acts by fractional linear transformations.
      For every subgroup $\cH\subseteq\GL_2(A/\fa)$ there is an isomorphism
      of rigid analytic spaces
      \[
        \bigl((M_\fa/\cH)\otimes_k\mathbb{C}_\infty\bigr)^{\rm an}\cong
        \GL_2(A)\backslash\bigl(\Omega\times\GL_2(A/\fa)/\cH\bigr),
      \]
      where $\GL_2(A)$ acts diagonally, on $\GL_2(A/\fa)/\cH$ by left
      multiplication through reduction modulo $\fa$.
\end{enumerate}
\end{fact}
For (i), see \cite[\S1, pp.~3--4]{Pin12} and
\cite[proof of Thm.~1.1.2, p.~22]{Hub11}. Over $k$ one prime
dividing the level suffices. The ratio $g^{q+1}/\Delta$ is regular
and independent of the trivialization by the coefficient transformation
law \cite[Def.~3.8 and Ex.~3.9]{AHP24}.

For (ii), take the inverse image $U$ of $\cH$ in $\GL_2(\Ahat)$
in \cite[(1.1.3)--(1.1.6)]{Hub11}. Since $A$ is a principal ideal
domain, the lattice $k^2\cap h\Ahat^2$ of a finite adelic matrix $h$
has an $A$-basis. Using its columns as a change of basis gives an
integral adelic representative. The remaining left action is by
$\GL_2(A)$, and $\GL_2(\Ahat)/U=\GL_2(A/\fa)/\cH$.
Use the row $\omega_z=(1,-z)$ for the period embedding and identify
$A/\fa$ with $\fa^{-1}A/A$ by division by $\fa$. For
$\gamma=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)$
in $\GL_2(A)$ we have
\[
  \omega_{\gamma z}\gamma=\frac{\det\gamma}{cz+d}\,\omega_z.
\]
Thus the change $(z,h)\mapsto(\gamma z,\gamma h)$ scales the marked
lattice. Precomposing the marking by $u$ replaces $h$ by $hu$,
the left action of $u^{-1}$ in \cite[(1.1.5)]{Hub11}. For connectedness
of $\Omega$ see \cite[proof of Prop.~1.1.3, p.~28]{Hub11}.

For a Drinfeld module $\phi$ over $L$ and a basis $\alpha$ of $\phi[\fa]$,
let $x=(\phi,\alpha)\in M_\fa(L^{\rm sep})$.  For $\gamma\in G_L$ we have
$\gamma\circ\alpha=\alpha\circ\bar\rho_{\phi,\fa}(\gamma)$, where
$\bar\rho_{\phi,\fa}(\gamma)$ is the matrix of $\gamma$ in the basis
$\alpha$, and so
\begin{equation}\label{eq:galpoint}
  \gamma(x)=(\phi,\gamma\circ\alpha)=x\cdot\bar\rho_{\phi,\fa}(\gamma).
\end{equation}
For a subgroup $\cH\subseteq\GL_2(A/\fa)$ the quotient $M_\fa/\cH$ is an
affine curve of finite type over $k$, and $(M_\fa/\cH)\otimes_k\kbar=
(M_\fa\otimes_k\kbar)/\cH$ is normal, hence smooth.  The connected components
of $(M_\fa/\cH)\otimes_k\kbar$ are defined over a finite extension of $k$:
they are cut out by finitely many idempotents of the coordinate ring over
$\kbar$, and these idempotents have coefficients in a finite extension of
$k$.

\begin{lemma}
\label{lem:components}
Let $\fa\in A$ be monic of positive degree and $\cJ\subseteq\SL_2(A/\fa)$ a
subgroup.  For every connected component $Y$ of
$(M_\fa/\cJ)\otimes_k\mathbb{C}_\infty$ there is $h_0\in\GL_2(A/\fa)$ with
$Y^{\rm an}\cong\Gamma\backslash\Omega$, where
\[
  \Gamma=\{\gamma\in\GL_2(A):\bar\gamma\in h_0\cJ h_0^{-1}\}
\]
and $\bar\gamma$ is the reduction of $\gamma$ modulo $\fa$.  The group
$\Gamma$ is a congruence subgroup containing the principal congruence
subgroup $\Gamma(\fa)=\ker\bigl(\GL_2(A)\to\GL_2(A/\fa)\bigr)$, and
\[
  [\GL_2(A):\Gamma]=(q-1)\,[\SL_2(A/\fa):\cJ].
\]
In particular every connected component of $M_\fa\otimes_k\mathbb{C}_\infty$
has analytic space $\Gamma(\fa)\backslash\Omega$.
\end{lemma}

\begin{proof}
Embed $\Fq^\times$ in $(A/\fa)^\times$, injectively since $\deg\fa>0$, and
let $G^1=\{h\in\GL_2(A/\fa):\det h\in\Fq^\times\}$, a normal subgroup of
$\GL_2(A/\fa)$ containing $\SL_2(A/\fa)$.  The reduction map
$\GL_2(A)\to\GL_2(A/\fa)$ has image $G^1$.  It lands in $G^1$ because
$\det\GL_2(A)=A^\times=\Fq^\times$.  Conversely, for $h\in G^1$ the matrix
$h\,\diag(\det h,1)^{-1}$ lies in $\SL_2(A/\fa)$, which is generated by
elementary matrices because $A/\fa$ is a finite product of local rings; so
it lifts to $\SL_2(A)$, and $\diag(\det h,1)$ lifts to $\diag(c,1)$ with
$c\in\Fq^\times$.

By Fact~\ref{fact:MC}(ii) with $\cH=\cJ$, the analytic space of
$(M_\fa/\cJ)\otimes_k\mathbb{C}_\infty$ is $\GL_2(A)\backslash(\Omega\times
\GL_2(A/\fa)/\cJ)$.  The $\GL_2(A)$-orbit of a coset $h_0\cJ$ is
$G^1h_0\cJ/\cJ$, and the finitely many orbits $O$ give the disjoint open
and closed pieces $\GL_2(A)\backslash(\Omega\times O)$.  For the orbit $O$ of
$h_0\cJ$, every point of $\GL_2(A)\backslash(\Omega\times O)$ is the class of
some $(z,h_0\cJ)$, since $(z,\bar\gamma h_0\cJ)$ is equivalent to
$(\gamma^{-1}z,h_0\cJ)$; and $(z,h_0\cJ)$ and $(z',h_0\cJ)$ have the same
class if and only if $z'=\gamma z$ for some $\gamma\in\GL_2(A)$ with
$\bar\gamma h_0\cJ=h_0\cJ$, that is, with $\gamma\in\Gamma$.  So the piece is
$\Gamma\backslash\Omega$, which is connected because $\Omega$ is; the pieces
are therefore the connected components of the analytic space, and hence of the curve, since a curve over
$\mathbb{C}_\infty$ is connected if and only if its analytification is
\cite[Thm.~5.1.3(1)]{BC99}.

The group $\Gamma$ contains $\Gamma(\fa)$, the kernel of
$\GL_2(A)\to G^1$, so $[\GL_2(A):\Gamma]$ is the index in $G^1$ of the image
of $\Gamma$, which is $G^1\cap h_0\cJ h_0^{-1}=h_0\cJ h_0^{-1}$.  Since
$\det\colon G^1\to\Fq^\times$ is surjective with kernel $\SL_2(A/\fa)$, this
index is $(q-1)[\SL_2(A/\fa):h_0\cJ h_0^{-1}]=(q-1)[\SL_2(A/\fa):\cJ]$.  For
$\cJ=1$ we get $\Gamma=\Gamma(\fa)$.
\end{proof}

For a congruence subgroup $\Gamma\subseteq\GL_2(A)$ let
$\overline{M}_\Gamma$ be the smooth projective curve over
$\mathbb{C}_\infty$ whose analytic space is the compactification of
$\Gamma\backslash\Omega$ by finitely many cusps.

\begin{fact}[Gekeler--Reversat {\cite[Prop.~7.3.2 and Thm.~7.4.1]{GR96}}]
\label{fact:GR}
Let $\Gamma\subseteq\GL_2(A)$ be a congruence subgroup and $g_\Gamma$ the
genus of $\overline{M}_\Gamma$.  The Jacobian of $\overline{M}_\Gamma$ is
isomorphic, as a rigid analytic group over $\mathbb{C}_\infty$, to the
quotient of the torus $(\mathbb{G}_m^{\rm an})^{g_\Gamma}$ by a lattice,
that is, by a discrete subgroup of $(\mathbb{C}_\infty^\times)^{g_\Gamma}$
that is free of rank $g_\Gamma$.
\end{fact}
In \cite[\S2.1]{GR96} take the lattice $A^2$, so that every
congruence subgroup considered here is arithmetic in their sense.
For the particular period group $\Lambda$ in
\cite[(7.3.3)]{GR96} one has more.  By \cite[(7.2.1) and
Prop.~7.3.2]{GR96} the map
$(z_i)\mapsto(-\log|z_i|)_i$ takes $\Lambda$ onto a full lattice
in $\mathbb R^{g_\Gamma}$.  Its restriction to $\Lambda$ is
injective since both free groups have rank $g_\Gamma$.
Only torsion-freeness of the period group will be used below.

\begin{fact}[Potentially split toric reduction]
\label{fact:BL}
Let $K$ be a complete discretely valued field, $\widehat{\overline K}$ the
completion of an algebraic closure of $K$, and $J$ an abelian variety of
dimension $d$ over $K$.  If $J\otimes_K\widehat{\overline K}$ is
isomorphic, as a rigid analytic group, to $(\mathbb{G}_m^{\rm an})^d$
modulo a lattice, then there is a finite extension $K'$ of $K$ such that
the identity component of the special fibre of the N\'eron model of
$J\otimes_KK'$ is a split torus.
\end{fact}
\begin{proof}
The case $d=0$ is immediate.  Put $C=\widehat{\overline K}$,
$R=\mathcal O_C$ and $\kappa=R/\mathfrak m_C$.  Write
\[
  v\colon(\mathbb G_{m,C}^{\rm an})^d\longrightarrow J_C^{\rm an}
\]
for the quotient map followed by the given isomorphism.
By \cite[\S7.4, Thm.~1]{BLR90} there is a finite extension
$L/K$ in $\overline K$ over which $J$ has semiabelian reduction.
Let $\mathcal G$ be the identity component of the N\'eron model
over $\mathcal O_L$.  Over $\kappa$, an algebraic closure of the
residue field of $L$, write its special fibre as
\[
  1\longrightarrow T\longrightarrow \mathcal G_\kappa
    \longrightarrow B\longrightarrow 0
\]
with $T$ a torus of dimension $t$ and $B$ an abelian variety.
We have $t+\dim B=d$ by smoothness.

Complete $\mathcal G_R$ with respect to a uniformizer of $L$.
This gives a smooth formal group over $R$ with reduction
$\mathcal G_\kappa$.  Its rigid generic fibre is an open subgroup
of $J_C^{\rm an}$ by \cite[Thm.~5.3.1(3)]{BC99}, since
$\mathcal G_R$ is separated and finitely presented and the comparison
is functorial and respects products.

Restrict $v$ on each coordinate factor to the unit torus
$U=\{z\in\mathbb G_{m,C}^{\rm an}:|z|=1\}$, setting the other
coordinates equal to $1$.
This is a connected rigid space (its Laurent affinoid algebra is a
domain by the multiplicative Gauss norm) with smooth formal model
$\operatorname{Spf}R\langle z,z^{-1}\rangle$.  Each restriction
takes $1$ to the identity.  Write $\mathfrak G$ for the completion
of $\mathcal G_R$ above and $H$ for its generic fibre.  A finite
affine cover of $\mathcal G_R$ gives a finite affinoid cover of $H$,
so the open immersion $H\hookrightarrow J_C^{\rm an}$ is quasi-compact
since the target is separated.
The rigid--adic comparison
\cite[\S2.2, Convention~2.3 and the definitions after it, and \S2.3]{KW26}
therefore lets us work over
$\operatorname{Spa}(C,R)$ with $U$ and $H$ as the adic generic
fibres of their formal models (for an affine open
$\operatorname{Spf}\mathcal P$ of either of these smooth models and a
uniformizer $\varpi_L$ of $L$, $\mathcal P[\varpi_L^{-1}]^\circ=\mathcal P$
by the proof of \cite[Lemma~6.2(1)]{KW26}, so the adic generic fibre is the
adic space of the rigid generic fibre) and $H$ still an open subgroup.

The group $J_C^{\rm an}$ is commutative and locally of topologically
finite type, and it is connected and separated because $J_C$ is
\cite[Thm.~5.1.3(1), Thm.~5.2.1(1)]{BC99}.  The smooth commutative formal
group $\mathfrak G$ has semiabelian reduction $\mathcal G_\kappa$.
Thus $(H,\mathfrak G)$ is a marked N\'eron model of $J_C^{\rm an}$
by \cite[Def.~6.1 and Prop.~6.5]{KW26}.
In this rank-one case ($R=\mathcal O_C$) the proof of
\cite[Prop.~6.5]{KW26} is Proposition~5.4.6 of L\"utkebohmert's
\emph{Rigid Geometry of Curves and Their Jacobians} (Springer, 2016),
item~20 of their bibliography; see \cite[p.~18]{KW26}.  The smooth affine
formal model of $U$ has connected special fibre $\mathbb G_{m,\kappa}$
and section $1$.  By the pointed mapping property
\cite[Def.~6.3]{KW26}, each restriction factors through $H$ and
extends uniquely to a morphism from this formal model to $\mathfrak G$.
Thus on reduction we get maps
$\mathbb G_{m,\kappa}\to\mathcal G_\kappa$.
They are homomorphisms.  Indeed every residue unit lifts to a unit
of $R$, and evaluation of a formal morphism at such a lift gives an
$R$-point of $\mathcal G_R$ (on an affine neighbourhood of the
reduction this follows by completeness).  These points multiply
according to the generic group law by separatedness.  This proves
the assertion on $\kappa$-points, hence on the reduced source of
the group law since $\kappa$ is algebraically closed.

Composing with the projection to $B$ gives homomorphisms
$h\colon\mathbb G_{m,\kappa}\to B$, each of which extends across
zero by properness.  For $a\in\kappa^\times$ the
identity $h(az)=h(a)+h(z)$ at $z=0$ gives $h(a)=0$.  Thus the
reductions of $v((R^\times)^d)$ lie in $T(\kappa)$.

Choose a prime $\ell$ invertible in $R$.  The kernel of $v$ is a
free abelian group, so the $\ell^d$ points of $\mu_\ell(C)^d$
have distinct images.  They are units in each coordinate, so these
images extend to $R$-points of $\mathcal G_R$ killed by $\ell$,
again by separatedness.  They remain distinct on reduction.
Indeed $\mathcal G_R[\ell]$ is \'etale over $R$ by
\cite[\S7.3, Lemma~2(b)]{BLR90}, so the equalizer of two sections
is open and, if it contains the closed point of $\operatorname{Spec}R$,
is the whole base.  Consequently
\[
  \ell^d\le \#T[\ell](\kappa)=\ell^t .
\]
It follows that $t=d$ and $B=0$.

The special identity component over the residue field of $L$ is
therefore a torus.  A finite separable residue field extension
splits it, since the continuous Galois action on its character
lattice has finite image.  Lift this extension to a finite
unramified extension $K'/L$ by henselianity.  Formation of the
N\'eron identity component commutes with this extension of
discrete valuation rings by \cite[\S7.4, Cor.~4]{BLR90}.
This gives the required split torus over the residue field of $K'$.
\end{proof}

\begin{lemma}
\label{lem:toric}
Let $\fa\in A$ be monic of positive degree, let $K_1\subset\kbar$ be a finite
extension of $k$ over which the connected components of
$M_\fa\otimes_k\kbar$ are defined, and let $X$ be the smooth projective model
over $K_1$ of one of them (enlarging $K_1$ by a finite extension, we may assume that the
regular projective completion is smooth).  Let $w$ be the place of $K_1$ induced by
$K_1\subset\mathbb{C}_\infty$; it lies above $\infty$.  Then $\Jac(X)$
acquires split toric reduction (the identity component of the special fibre
of its N\'eron model is a split torus) over a finite extension of the
completion $K_{1,w}$.
\end{lemma}

\begin{proof}
The completion $K_{1,w}$ is the closure of $K_1$ in $\mathbb{C}_\infty$, a
finite extension of $k_\infty$, so $\mathbb{C}_\infty$ is the completion of
an algebraic closure of $K_{1,w}$.  The curve $X\otimes_{K_1}\mathbb{C}_\infty$
is the smooth projective model of a connected component of
$M_\fa\otimes_k\mathbb{C}_\infty$, so by Lemma~\ref{lem:components} it is
$\overline{M}_{\Gamma(\fa)}$.  By Fact~\ref{fact:GR},
$\Jac(X)\otimes_{K_1}\mathbb{C}_\infty$ is a torus modulo a lattice as a
rigid analytic group, and Fact~\ref{fact:BL}, applied to
$\Jac(X)\otimes_{K_1}K_{1,w}$, gives the claim.
\end{proof}

\begin{fact}[Drinfeld {\cite[\S\S5, 9]{Dri74}}, {\cite[Thms.~5.3.3 and~5.5.1]{Tae06}}]
\label{fact:goodred}
Let $\fa\in A$ be monic with at least two distinct prime factors.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The moduli problem of Fact~\ref{fact:MC}(i), on schemes over $A[1/\fa]$, is
      represented by an affine scheme $\mathcal{M}_\fa$, smooth of relative dimension one
      over $A[1/\fa]$, with generic fibre $M_\fa$, on which $\GL_2(A/\fa)$ acts by
      $(\phi,\alpha)\cdot h=(\phi,\alpha\circ h)$.
\item $\mathcal{M}_\fa$ is an open dense subscheme of a scheme
      $\overline{\mathcal{M}}_\fa$, proper and smooth of relative dimension one over
      $A[1/\fa]$, such that $\overline{\mathcal{M}}_\fa\smallsetminus\mathcal{M}_\fa$ is
      finite over $A[1/\fa]$.
\end{enumerate}
\end{fact}

For (i) see \cite[\S3.2, pp.~12--13]{AHP24} and
\cite[Thms.~5.3.3 and~5.4.11]{Tae06}. For (ii) see
\cite[Prop.~9.3]{Dri74} and \cite[Thm.~5.5.1(i)--(iv)]{Tae06}
with $\mathfrak n=\fa A$. In particular, (iv) gives smoothness of
relative dimension one over $A[1/\fa]$, also on the open subscheme.
Here $A(\mathfrak{n})$ in \cite{Tae06} denotes $A$ with $\mathfrak{n}$ inverted; see the
proof of \cite[Thm.~5.3.3]{Tae06}.  Since $\phi[\fa]$ is \'etale over $A[1/\fa]$, a level structure there is an isomorphism
$(A/\fa)^2\to\phi[\fa]$; so for every algebraically closed field $\Omega_0$ with a ring
homomorphism $A[1/\fa]\to\Omega_0$, the $\Omega_0$-points of $\mathcal{M}_\fa$ above it are
the isomorphism classes of pairs $(\phi,\alpha)$ over $\Omega_0$, compatibly with
homomorphisms of such fields.  The action of $\GL_2(A/\fa)$ extends to
$\overline{\mathcal{M}}_\fa$.  Indeed, for $g\in\GL_2(A/\fa)$ let $\Gamma_g$ be the closure of
the graph of $g$ in
$\overline{\mathcal{M}}_\fa\times_{A[1/\fa]}\overline{\mathcal{M}}_\fa$.  It meets
$\overline{\mathcal{M}}_\fa\times\mathcal{M}_\fa$ only in the graph of $g$, which is closed
there, being the transposed graph of $g^{-1}$.  So above a point of the boundary
$\overline{\mathcal{M}}_\fa\smallsetminus\mathcal{M}_\fa$ the second coordinate also lies in
the boundary, which is finite over $A[1/\fa]$.  Hence the first projection
$\Gamma_g\to\overline{\mathcal{M}}_\fa$ is proper, quasi-finite and birational, and by
Zariski's main theorem it is an isomorphism, $\overline{\mathcal{M}}_\fa$ being normal; the
second projection then extends $g$.

\begin{fact}[Lang--N\'eron {\cite{LN59}}, as stated in
{\cite[arXiv:math/0703063v1, Thm.~1, p.~1]{Kah07}}]
\label{fact:LN}
Let $K_1$ be a finitely generated regular extension of a field $\kappa_0$,
and let $\mathcal{A}$ be an abelian variety over $K_1$ with
$K_1/\kappa_0$-trace $(B,\mathrm{Tr})$.  Then $\mathcal{A}(K_1)/\mathrm{Tr}\,B(\kappa_0)$
is finitely generated.
\end{fact}

If $\kappa_0$ is finite, then $B(\kappa_0)$ is finite, so $\mathcal{A}(K_1)$
is finitely generated.  We apply this when $K_1$ is a finite extension of
$k$ and $\kappa_0$ is its field of constants, the algebraic closure of $\Fq$
in $K_1$; then $K_1/\kappa_0$ is regular, since $\kappa_0$ is perfect and
algebraically closed in $K_1$.

An abelian variety $V$ over an algebraically closed field of characteristic
$p$ is \emph{isotrivial} if it is isomorphic to the base change of an
abelian variety over $\Fbar$.

\begin{fact}[Hrushovski {\cite{Hru96}}, in the form of
{\cite[arXiv:1104.4311v3, Thm.~1.1, pp.~1--2]{RosML}}]
\label{fact:Hr}
Let $\mathbb{K}$ be an algebraically closed field of characteristic $p$,
$\mathcal{A}$ a semiabelian variety over $\mathbb{K}$, $\Gamma\subseteq
\mathcal{A}(\mathbb{K})$ a finitely generated subgroup, and $Y\subseteq\mathcal{A}$
an irreducible closed subvariety such that $Y\cap\Gamma$ is Zariski dense in $Y$.
Let $C$ be the stabilizer of $Y$ in $\mathcal{A}$, with its reduced structure.  Then
there are a semiabelian variety $B_0$ over a finite field $\mathbb{F}_0\subseteq
\mathbb{K}$, a closed subvariety $Y_0\subseteq B_0$, a homomorphism
$h\colon B_0\otimes_{\mathbb{F}_0}\mathbb{K}\to\mathcal{A}/C$ with finite kernel, and
$b\in(\mathcal{A}/C)(\mathbb{K})$, such that the image $Y/C$ of $Y$ in
$\mathcal{A}/C$ is $b+h(Y_0\otimes_{\mathbb{F}_0}\mathbb{K})$.
\end{fact}
Finite generation implies the finiteness hypothesis on
$\Gamma\otimes_{\mathbb Z}\mathbb Z_{(p)}$ in \cite{RosML}.
For the finitely generated case see also \cite[Thm.~1.2]{Zie},
where the stabilizer is defined scheme-theoretically in \S3.

We use Fact~\ref{fact:Hr} for abelian varieties, through the following standard consequence.

\begin{lemma}
\label{lem:MLnoconst}
In the setting of Fact~\ref{fact:Hr}, with $\mathcal{A}$ an abelian variety, suppose that no nonzero isotrivial
abelian variety is a quotient of an abelian subvariety of a quotient of
$\mathcal{A}$.  If $Y\subseteq\mathcal{A}$ is irreducible and closed and
$Y\cap\Gamma$ is dense in $Y$, then $Y$ is a translate of an abelian
subvariety of $\mathcal{A}$.
\end{lemma}

\begin{proof}
Let $C$ be the stabilizer of $Y$, with its reduced structure, and
$\pi\colon\mathcal{A}\to\mathcal{A}/C$ the quotient, an abelian variety.  Since
$Y+C=Y$, we have $Y=\pi^{-1}(\pi Y)$.  Fact~\ref{fact:Hr} gives $B_0$, $Y_0$, $h$
and $b$ with $\pi Y=b+h(Y_0\otimes\mathbb{K})$.  Put
$B=B_0\otimes_{\mathbb{F}_0}\mathbb K$ and $\mathcal A_1=h(B)$,
a connected closed subgroup with its reduced structure, hence an
abelian subvariety of $\mathcal A/C$.  Over $\mathbb K$ the torus
part of $B$ is split.  On each factor the restriction
$a\colon\mathbb G_m\to\mathcal A/C$ extends across zero by
properness.  For $t\in\mathbb K^\times$, evaluating
$a(tz)=a(t)+a(z)$ at $z=0$ gives $a(t)=0$.  Since the source is
reduced this is the zero morphism.  Thus the torus lies in the
finite kernel of $h$ and has dimension zero.  Consequently $B$
is an abelian variety, isotrivial by its definition.
The homomorphism $h\colon B\to\mathcal{A}_1$ is surjective with finite
kernel, hence an isogeny of abelian varieties.  Its kernel is a finite
commutative group scheme, so it is killed by its order $N$
\cite[\S1, Theorem (Deligne)]{TO70}, and
$[N]_B=h'\circ h$ for a homomorphism $h'\colon\mathcal{A}_1\to B$
\cite[Remark~8.6]{MilAV}, which is
surjective because $[N]_B$ is.  Thus $B$ is an isotrivial quotient of the abelian
subvariety $\mathcal{A}_1$ of the quotient $\mathcal{A}/C$ of $\mathcal{A}$, and by
hypothesis $B=0$.  Hence $\pi Y=\{b\}$, and $Y=\pi^{-1}(b)$ is a coset of $C$.  As
$Y$ is irreducible, $C$ is connected, hence an abelian subvariety, and $Y$ is a
translate of it.
\end{proof}

\subsection{Gonality of Drinfeld modular curves}
\label{subsec:gonality}

For a smooth projective geometrically integral curve $X$ over a field $K_1$, the
\emph{geometric gonality} $\gon(X)$ is the least degree of a nonconstant morphism
$X_{\overline{K_1}}\to\PP^1$.  We bound it from below for the components of the curves
$M_\fa/\cJ$, for every $q$, by reduction modulo a prime of odd degree.
For earlier bounds, see Section~\ref{subsec:method}.

In this subsection $G=\GL_2(A/\fa)$ and $G^1=\{h\in G:\det h\in\Fq^\times\}$, as in the
proof of Lemma~\ref{lem:components}; $\#(G^1/\Fq^\times)=\#\SL_2(A/\fa)$.  For a subgroup
$\cJ\subseteq G$ put $\bar\cJ=\cJ/(\cJ\cap\Fq^\times)$.  Every $c\in\Fq^\times$ is an
automorphism of every Drinfeld module, so the scalars $\Fq^\times$ act trivially on moduli
points.  An isomorphism of Drinfeld modules over a field is a nonzero constant $c$ with
$c\phi_T=\psi_Tc$; so for $\phi_T=\theta'+g\tau+\Delta\tau^2$ over a field containing $\Fbar$,
the automorphism group of $\phi$ is $\Fq^\times$ if $g\ne0$, that is, if $j(\phi)\ne0$, and
$\mathbb{F}_{q^2}^\times$ if $g=0$.

Let $\cH\subseteq G$ be a subgroup.  The argument of the proof of
Lemma~\ref{lem:components}, which does not use $\cH\subseteq\SL_2(A/\fa)$, shows with
Fact~\ref{fact:MC}(ii) that the connected components of $(M_\fa/\cH)\otimes_k\mathbb{C}_\infty$
correspond to the orbits of $\GL_2(A)$ on $G/\cH$, that is, to the double cosets $G^1h\cH$.
The components of $(M_\fa/\cH)\otimes_k\kbar=(M_\fa\otimes_k\kbar)/\cH$ are geometrically
connected, so there are $\#(G^1\backslash G/\cH)$ of them, and they are the images of the
$\cH$-orbits of components of $M_\fa\otimes_k\kbar$.  For $\cH=1$, $G^1$ and $G$ these numbers
are $[G:G^1]$, $[G:G^1]$ (as $G^1$ is normal) and $1$.  Hence $G^1$ fixes every component of
$M_\fa\otimes_k\kbar$, $G$ permutes the components transitively, and the stabilizer of a
component, which contains $G^1$ and has index equal to the number of components, is $G^1$:
\begin{equation}\label{eq:compstab}
  \text{$G$ permutes the components of $M_\fa\otimes_k\kbar$ transitively, and $G^1$ is
  the stabilizer of each.}
\end{equation}
In particular $\SL_2(A/\fa)$ preserves each component.

\begin{lemma}
\label{lem:frobbound}
Let $Q_0$ be a power of $p$, $\overline{\mathbb{F}}$ an algebraic closure of
$\mathbb{F}_{Q_0}$, $Y_0$ a smooth affine curve over $\mathbb{F}_{Q_0}$, not necessarily
geometrically connected, $Y=Y_0\otimes_{\mathbb{F}_{Q_0}}\overline{\mathbb{F}}$, and $F\colon Y\to Y$ the base change
of the relative $Q_0$-power Frobenius of $Y_0$.  Let $\beta$ be an automorphism of $Y_0$ over
$\mathbb{F}_{Q_0}$, also denoted $\beta$ on $Y$.  Let $Z$ be an irreducible component of
$Y$, $\tilde Z$ its smooth projective model, and $\Sigma\subseteq Z(\overline{\mathbb{F}})$ a
set of points with $\beta(F(z))=z$.  Then $\#\Sigma\le(Q_0+1)\gon(\tilde Z)$.
\end{lemma}

\begin{proof}
Put $B=\mathcal{O}(Y_0)$ and $\bar B=B\otimes_{\mathbb{F}_{Q_0}}\overline{\mathbb{F}}=
\mathcal{O}(Y)$, and let $\sigma^{-1}$ be the ring automorphism
$\mathrm{id}\otimes(c\mapsto c^{1/Q_0})$ of $\bar B$.  A point $y\in Y(\overline{\mathbb{F}})$
is determined by its restriction $y_0\colon B\to\overline{\mathbb{F}}$, and $F(y)$ restricts
to $c\mapsto c^{Q_0}$ composed with $y_0$, because the relative Frobenius of $Y_0$ is
$b\mapsto b^{Q_0}$ on $B$.  For $b=\sum_ib_i\otimes c_i\in\bar B$ this gives
\begin{equation}\label{eq:frobconj}
  b(F(y))=\sum_ic_i\,y_0(b_i)^{Q_0}=\bigl(\sigma^{-1}(b)(y)\bigr)^{Q_0}.
\end{equation}
So $\sigma^{-1}$ maps the maximal ideal of $F(y)$ onto that of $y$.  If $\mathfrak{P}$ is a
minimal prime of $\bar B$ with component $Z_1$, then $\sigma^{-1}(\mathfrak{P})$ is a minimal
prime whose component $Z_2$ satisfies $F(Z_2)\subseteq Z_1$.  Moreover $\sigma^{-1}$ induces
a field isomorphism $h\mapsto h^{\sigma^{-1}}$ of $\overline{\mathbb{F}}(Z_1)$ onto
$\overline{\mathbb{F}}(Z_2)$ that maps $\overline{\mathbb{F}}$ onto itself, so it preserves
the degree of rational functions; it maps the local ring of $Z_1$ at $F(y)$ onto that of
$Z_2$ at $y$, so $\ord_{F(y)}h=\ord_yh^{\sigma^{-1}}$; and $h(F(y))=h^{\sigma^{-1}}(y)^{Q_0}$
when $h$ is regular at $F(y)$, by \eqref{eq:frobconj}.

We may assume $\Sigma\ne\emptyset$.  Let $Z_1=\beta^{-1}(Z)$ and attach $Z_2$ to $Z_1$ as
above.  For $z\in\Sigma$ the point $F(z)=\beta^{-1}(z)$ lies on $Z_1$, so $z$ lies on $Z_2$;
as the components of the smooth curve $Y$ are disjoint, $Z_2=Z$.  Let $d=\gon(\tilde Z)$ and
let $\Sigma'\subseteq\Sigma$ be finite.  Composing a function of degree $d$ with a suitable
fractional linear transformation, choose $f\in\overline{\mathbb{F}}(Z)$ of degree $d$ that is
regular on $\Sigma'$.  Put $g=f\circ\beta\in\overline{\mathbb{F}}(Z_1)$ and
$f'=g^{\sigma^{-1}}\in\overline{\mathbb{F}}(Z)$, both of degree $d$.  For $z\in\Sigma'$ the
function $g$ is regular at $F(z)$ with $g(F(z))=f(z)$, so $f'$ is regular at $z$ and
$f(z)=f'(z)^{Q_0}$.  Thus every $z\in\Sigma'$ is a zero of $u=f-f'^{Q_0}$.  As $f$ has degree
$d$ and $f'^{Q_0}$ has degree $Q_0d$, $u\ne0$; its divisor of poles is at most that of $f$
plus $Q_0$ times that of $f'$, so $u$ has at most $(Q_0+1)d$ zeros.  Hence
$\#\Sigma'\le(Q_0+1)d$ for every finite $\Sigma'\subseteq\Sigma$.
\end{proof}

Applied with $\beta=\mathrm{id}$ to the complement of a closed point of degree at least two,
Lemma~\ref{lem:frobbound} says that a smooth projective
geometrically connected curve over a finite field $\mathbb{F}_{Q_0}$ with $N$ rational points
has geometric gonality at least $N/(Q_0+1)$.  Compare Ogg's counting argument \cite{Ogg74}
and \cite[Prop.~3.1 and Thm.~2.5]{Poo07}, where the gonality over $\mathbb{F}_{Q_0}$ is bounded
first.

\begin{lemma}
\label{lem:jzero}
Let $\mathfrak{p}$ be a prime of $A$ of odd degree $n$, $\Fbar$ an algebraic closure of
$A/\mathfrak{p}$, $\bar\theta$ the image of $\theta$, and $\phi_0$ the Drinfeld module
$\phi_{0,T}=\bar\theta+\tau^2$ over $A/\mathfrak{p}$, of characteristic $\mathfrak{p}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\phi_{0,\mathfrak{p}}=c\,\tau^{2n}$ with $c$ an automorphism of $\phi_0$, that is,
      $c\in\mathbb{F}_{q^2}^\times$.
\item Every rank-two Drinfeld module over $\Fbar$ with characteristic map
      $T\mapsto\bar\theta$ and $j=0$ is isomorphic to $\phi_0$.
\item Let $\fa\in A$ be monic and prime to $\mathfrak{p}$, and
      $\alpha\colon(A/\fa)^2\to\phi_0[\fa](\Fbar)$ an isomorphism.  Then the pair
      $\bigl(\phi_0,\,x\mapsto\alpha(x)^{q^{2n}}\bigr)$ is isomorphic to
      $(\phi_0,\alpha\circ s)$, where $s\in\GL_2(A/\fa)$ is the scalar matrix of
      $\mathfrak{p}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $c\in\mathbb{F}_{q^2}$, multiplication by $c$ commutes with $\bar\theta$ and with
$\tau^2$, so $\phi_0[\mathfrak{p}](\Fbar)$ is a module over
$\mathbb{F}_{q^2}\otimes_{\Fq}A/\mathfrak{p}$.  As $n$ is odd, $A/\mathfrak{p}=
\mathbb{F}_{q^n}$ contains no field of degree two over $\Fq$, so this ring is a field of
degree $2n$ over $\Fq$, and a nonzero module over it has $\Fq$-dimension at least $2n$.  On
the other hand, the constant term of $\phi_{0,\mathfrak{p}}$ is $\mathfrak{p}(\bar\theta)=0$,
so $\phi_{0,\mathfrak p}=\sum_{i=m}^{2n}a_i\tau^i$ with
$m\ge1$ and $a_ma_{2n}\ne0$.  Over $\Fbar$ we have
\[
 \phi_{0,\mathfrak p}(X)=
 \left(\sum_{i=m}^{2n}a_i^{q^{-m}}X^{q^{i-m}}\right)^{q^m},
\]
where $a_i^{q^{-m}}$ is the unique $q^m$-th root of $a_i$.
The inner additive polynomial has nonzero derivative
$a_m^{q^{-m}}$ and degree $q^{2n-m}$.  Its roots are exactly
the distinct roots of $\phi_{0,\mathfrak p}$ and form an
$\Fq$-space of dimension $2n-m<2n$.  Hence
$\phi_0[\mathfrak p](\Fbar)=0$, $m=2n$ and
$\phi_{0,\mathfrak{p}}=c\tau^{2n}$ with $c\ne0$.  (In fact
$c=1$: for monic $b$ the leading coefficient of $\phi_{0,b}$ is a power of $\Delta=1$.)  The coefficients of $\phi_0$ lie in
$\mathbb{F}_{q^n}$, so $\tau^{2n}$ commutes with $\phi_{0,T}$, and so does
$\phi_{0,\mathfrak{p}}$.  Then $\phi_{0,T}c\tau^{2n}=c\tau^{2n}\phi_{0,T}=c\phi_{0,T}\tau^{2n}$,
and cancelling $\tau^{2n}$ on the right gives $\phi_{0,T}c=c\phi_{0,T}$.

(b) If $\phi_T=\bar\theta+\Delta\tau^2$ and $u^{q^2-1}=\Delta$, then
$u\phi_Tu^{-1}=\phi_{0,T}$.

(c) Since $\mathfrak p$ is prime to $\fa$, the scalar matrix $s$
is invertible.  Part~(a) and $A$-linearity give
\[
 \alpha(v)^{q^{2n}}=c^{-1}\phi_{0,\mathfrak p}(\alpha(v))
                    =c^{-1}\alpha(sv).
\]
Thus $c^{-1}$ is an isomorphism from $(\phi_0,\alpha\circ s)$
to the Frobenius-marked pair
$\bigl(\phi_0,v\mapsto\alpha(v)^{q^{2n}}\bigr)$.
\end{proof}

\begin{lemma}
\label{lem:special}
Let $R$ be a discrete valuation ring with fraction field $K$ and algebraically closed
residue field $\kappa$, $\mathcal{X}$ a smooth proper $R$-scheme of relative dimension one
whose generic fibre $\mathcal{X}_K$ is geometrically connected, and $H$ a finite group acting
on $\mathcal{X}$ over $R$, faithfully on $\mathcal{X}_K$ and on the special fibre
$\mathcal{X}_\kappa$.  Then $\mathcal{X}_\kappa$ is an irreducible smooth projective curve,
and if $K(\mathcal{X}_K)^H$ contains a nonconstant $f$ with $[K(\mathcal{X}_K)^H:K(f)]=d$,
then $\kappa(\mathcal{X}_\kappa)^H$ contains a nonconstant $u$ with
$[\kappa(\mathcal{X}_\kappa)^H:\kappa(u)]\le d$.
\end{lemma}

\begin{proof}
The direct image of $\mathcal{O}_{\mathcal{X}}$ is a finite torsion-free $R$-algebra contained
in $H^0(\mathcal{X}_K,\mathcal{O})=K$ and integral over $R$, hence equal to $R$; by
Zariski's connectedness theorem \cite[Cor.~4.3.2]{EGA3} the fibre
$\mathcal{X}_\kappa$ is connected and, being smooth, is irreducible. By
Artin's theorem $[K(\mathcal{X}_K):K(\mathcal{X}_K)^H]=\#H$, so $f$ has degree $d\,\#H$ on
$\mathcal{X}_K$.  Let $\mathcal{D}$ be the closure in $\mathcal{X}$ of its divisor of poles:
an $H$-stable effective Cartier divisor ($\mathcal{X}$ is regular), flat over $R$.
Indeed each of its components is the closure of a closed
point of $\mathcal{X}_K$, finite and dominant over $\operatorname{Spec}R$;
and at a point $x$ of $\mathcal{X}_\kappa$ the local ring of $\mathcal{X}$ is
regular, hence factorial, a uniformizer $\varpi$ of $R$ is a prime element
of it because $\mathcal{X}_\kappa$ is integral, and $\varpi$ (no component of $\mathcal{D}$ being $\mathcal{X}_\kappa$) does not divide
a local equation of $\mathcal{D}$, so $\mathcal{O}_{\mathcal{D},x}$ has no
$\varpi$-torsion.
The scheme $\mathcal{D}$ is proper over $R$, and its fibres are finite
because each of its components is finite over $R$; so $\mathcal{D}$ is
finite over $R$ \cite[Prop.~4.4.2]{EGA3}.  Being also flat, it is
$\operatorname{Spec}B$ for an $R$-algebra $B$ that is free of finite rank
as an $R$-module.  Hence
$\dim_\kappa(B\otimes_R\kappa)=\dim_K(B\otimes_RK)=\deg\mathcal{D}_K=d\,\#H$,
since $\mathcal{D}_K$ is the divisor of poles of $f$.  As
$\mathcal{D}\times_R\kappa$ is finite, a local equation of $\mathcal{D}$
does not vanish identically on the integral curve $\mathcal{X}_\kappa$, so
$\mathcal{D}\times_R\kappa$ is an effective Cartier divisor on
$\mathcal{X}_\kappa$ with $\mathcal{O}(\mathcal{D})|_{\mathcal{X}_\kappa}
=\mathcal{O}(\mathcal{D}\times_R\kappa)$, and
$\deg(\mathcal{D}|_{\mathcal{X}_\kappa})=\dim_\kappa(B\otimes_R\kappa)=d\,\#H$.
The $R$-module
$M=H^0(\mathcal{X},\mathcal{O}(\mathcal{D}))$ is free, and $M^H\otimes_RK=(M\otimes_RK)^H$, as
$K$ is flat over $R$, contains $1$ and $f$; so $M^H$ is free of rank at least two; it is saturated in $M$, since $M$ is torsion-free.
Restriction to $\mathcal{X}_\kappa$ has kernel $\varpi M$, so
it is injective on $M^H/\varpi M^H$, and its image contains two linearly independent
$H$-invariant sections $s_1,s_2$ of $\mathcal{O}(\mathcal{D})|_{\mathcal{X}_\kappa}$.  The
rational function $u=s_1/s_2$ is nonconstant and $H$-invariant, and its divisor of poles is at
most $\divv(s_2)$, of degree $d\,\#H$.  As $[\kappa(\mathcal{X}_\kappa):
\kappa(\mathcal{X}_\kappa)^H]=\#H$, we get $[\kappa(\mathcal{X}_\kappa)^H:\kappa(u)]\le d$.
\end{proof}

\begin{proposition}
\label{prop:gonality}
Let $\fa\in A$ be monic of positive degree, $\mathfrak{p}$ a prime of $A$ of odd degree $n$
not dividing $\fa$, and $\cJ\subseteq\SL_2(A/\fa)$ a subgroup.  Then every connected
component of $(M_\fa/\cJ)\otimes_k\kbar$ has a smooth projective model $\tilde X$ with
\[
  \gon(\tilde X)\ \ge\ \frac{[\SL_2(A/\fa):\cJ]}{(q+1)(q^{2n}+1)}.
\]
\end{proposition}

By Lemma~\ref{lem:components} the bound in terms of
$[\GL_2(A):\Gamma]$ has coefficient
$1/((q-1)(q+1)(q^{2n}+1))$.  It is positive for every $q$ and
uniform in $\fa$ and $\cJ$ for fixed $\mathfrak p\nmid\fa$.

\begin{proof}
We first reduce to levels having at least two distinct prime
factors.  Choose a prime $\mathfrak m\nmid\fa$ different from
$\mathfrak p$ and put $\fa'=\fa\mathfrak m$.  Work over $k$.
For $N'=(\fa')\subset N=(\fa)$ let $K(N)$ and $K(N')$ denote the
principal congruence subgroups of $\GL_2(\Ahat)$.  Restriction
of level structure induces
\[
 \begin{aligned}
 M_{\fa'}/\cH &\cong M_\fa,\qquad
 \cH=K(N)/K(N')=1\times\GL_2(A/\mathfrak m),\\
 G'&=\GL_2(A/\fa')=G\times\GL_2(A/\mathfrak m)
 \end{aligned}
\]
by \cite[\S1, (1.1)--(1.2), p.~4]{Pin12} and the Chinese
remainder theorem.  Indeed the inclusion of the marking modules
$(N^{-1}/A)^2\hookrightarrow((N')^{-1}/A)^2$ is multiplication
by $\mathfrak m$ in the coordinates given by division by $\fa$
and $\fa'$.  Precomposition therefore restricts through reduction
modulo $\fa$.  The isomorphism is $G'/\cH=G$-equivariant for
our right actions, whence
\[
 M_\fa/\cJ\cong M_{\fa'}/(\cJ\times\GL_2(A/\mathfrak m)).
\]
By \eqref{eq:compstab} at level $\fa'$,
a connected component of $(M_\fa/\cJ)\otimes_k\kbar$ is $X''/\mathcal{T}$, where $X''$ is a
component of $M_{\fa'}\otimes_k\kbar$ and $\mathcal{T}$ is its stabilizer in
$\cJ\times\GL_2(A/\mathfrak{m})$, that is, its intersection with
$G'^1=\{h\in G':\det h\in\Fq^\times\}$.  For $\gamma\in\cJ$, the
determinant $(1,\det h)$ of $(\gamma,h)$ lies in the diagonal $\Fq^\times$ only if $\det h=1$.
So $\mathcal{T}=\cJ'=\cJ\times\SL_2(A/\mathfrak{m})\subseteq\SL_2(A/\fa')$, the component is a
component of $(M_{\fa'}/\cJ')\otimes_k\kbar$, $[\SL_2(A/\fa'):\cJ']=[\SL_2(A/\fa):\cJ]$, and
$\mathfrak{p}\nmid\fa'$.  So we may assume that $\fa$ has two distinct prime factors.

Let $X$ be the component and $d=\gon(\tilde X)$.  By \eqref{eq:compstab}, $X$ is the image of
a component $X'$ of $M_\fa\otimes_k\kbar$ that is stable under $\cJ\subseteq G^1$, and
$X=X'/\cJ$.  The group $\bar\cJ$ acts faithfully on $X'$: since the fibres of $j$ are finite,
$X'$ has a point $(\phi,\alpha)$ with $j(\phi)\ne0$, and if $\gamma\in\cJ$ acts trivially on
$X'$, then it fixes this point, so $u\alpha=\alpha\gamma$ for an automorphism $u\in\Fq^\times$
of $\phi$, and $\gamma=u$.  Choose
$f\in\kbar(X)=\kbar(X')^{\cJ}$ of degree $d$ and a finite extension $K_0\subset\kbar$ of $k$
over which all components of $M_\fa\otimes_k\kbar$, the action of $\cJ$ on $X'$, and $f$ are
defined.  Choose a place $w$ of $K_0$
above $\mathfrak{p}$ and let $R$ be the strict henselization of the local ring of $K_0$ at $w$,
a discrete valuation ring with fraction field $K\subset\kbar$ and residue field $\Fbar$, an
algebraic closure of $A/\mathfrak{p}$; as $\mathfrak{p}\nmid\fa$, $R$ is an
$A[1/\fa]$-algebra.

By Fact~\ref{fact:goodred}(ii), $\overline{\mathcal{M}}_\fa\otimes_{A[1/\fa]}R$ is smooth and
proper over $R$, hence regular; so its connected components are irreducible, and each is the
closure of its generic fibre, a component of $\overline{\mathcal{M}}_\fa\otimes K$.  Let
$\mathcal{X}$ be the one with generic fibre the smooth projective model of $X'_K$, and $W$ its
special fibre.  Then $\cJ$ acts on $\mathcal{X}$, and $G^1$ preserves $\mathcal{X}$ and $W$
by \eqref{eq:compstab}.  As $\overline{\mathcal{M}}_\fa\smallsetminus\mathcal{M}_\fa$ is finite
over $A[1/\fa]$, $W^\circ=W\cap(\mathcal{M}_\fa\otimes\Fbar)$ is infinite, while by
Lemma~\ref{lem:jzero}(b) only finitely many points of $\mathcal{M}_\fa\otimes\Fbar$ have
$j=0$; so it contains a
point with $j\ne0$, and $\bar\cJ$ acts faithfully on $W$ by the argument above.  By
Lemma~\ref{lem:special} with $H=\bar\cJ$ (as $X'_K/\cJ$ is geometrically integral, $f$ has
degree $d$ over $K$ too), $W$ is irreducible and
\begin{equation}\label{eq:gonspec}
  \gon\bigl((W/\cJ)^\sim\bigr)\le d,
\end{equation}
where $(W/\cJ)^\sim$ is the smooth projective curve with function field $\Fbar(W)^{\cJ}$.

The special fibre of $\overline{\mathcal{M}}_\fa\otimes R$ is the disjoint union of the
special fibres of its connected components, which $G$ permutes transitively by
\eqref{eq:compstab}; so the translates $W^\circ g$, $g\in G$, cover
$\mathcal{M}_\fa\otimes\Fbar$.  By Fact~\ref{fact:goodred}(i) and the remark after it, the
points of $\mathcal{M}_\fa\otimes\Fbar$ are the classes of pairs $(\phi,\alpha)$ over $\Fbar$,
with characteristic map $T\mapsto\bar\theta$ given by $A[1/\fa]\to R\to\Fbar$.  Let $P_0$ be
the set of those with $j(\phi)=0$.  Write
$\fa=\prod_{i=1}^s\lambda_i^{e_i}$ with distinct monic primes
$\lambda_i$ and $e_i\ge1$.  Since $\mathfrak p\nmid\fa$, each
$\lambda_i$ differs from the characteristic prime of $\phi_0$.
The primary decomposition and part~(i) of
\cite[Thm.~3.2.5, p.~11]{Tae06}, followed by the Chinese remainder
theorem, give isomorphisms of $A/\fa$-modules
\[
  \phi_0[\fa](\Fbar)
  \cong\bigoplus_{i=1}^s\phi_0[\lambda_i^{e_i}](\Fbar)
  \cong\bigoplus_{i=1}^s(A/\lambda_i^{e_i})^2
  \cong(A/\fa)^2 .
\]
Thus $\phi_0$ admits a full level structure and $P_0$ is nonempty.
By Lemma~\ref{lem:jzero}(b) every class in $P_0$ has a representative
on $\phi_0$.  Any two such markings differ by precomposition with
an element of $G$, so $P_0$ is one $G$-orbit.  The stabilizer in
$G/\Fq^\times$ of a point
$(\phi_0,\alpha)$ has order $q+1$: $(\phi_0,\alpha g)$ is isomorphic to $(\phi_0,\alpha)$ if
and only if $\alpha g=u\alpha$ for some $u\in\mathbb{F}_{q^2}^\times$, and
$u\mapsto\alpha^{-1}u\alpha$ embeds $\mathbb{F}_{q^2}^\times$ in $G$ (an element $u\ne1$ moves every nonzero point of $\phi_0[\fa]$); its image contains the scalar subgroup $\Fq^\times$, so its image in $G/\Fq^\times$ has order $q+1$.  As $P_0$ is $G$-stable and meets some $W^\circ g$, it meets $W^\circ$; the set
$P_0\cap W^\circ$ is $G^1$-stable, so it has at least $\#(G^1/\Fq^\times)/(q+1)=
\#\SL_2(A/\fa)/(q+1)$ points.  The group $\cJ$ acts on it through $\bar\cJ$, so the image
$Z=W^\circ/\cJ$ of $W^\circ$ in $(\mathcal{M}_\fa\otimes\Fbar)/\cJ$ has at least
\begin{equation}\label{eq:jzerocount}
  \frac{\#\SL_2(A/\fa)}{(q+1)\,\#\bar\cJ}\ \ge\ \frac{[\SL_2(A/\fa):\cJ]}{q+1}
\end{equation}
points above $j=0$.

Let $\mathbb{F}_{Q_0}\subset\Fbar$ be the field with $Q_0=q^{2n}$ elements; it contains
$A/\mathfrak{p}$.  The curve $Y_0=(\mathcal{M}_\fa\otimes_{A[1/\fa]}\mathbb{F}_{Q_0})/\cJ$ is
a smooth affine curve over $\mathbb{F}_{Q_0}$, being the quotient of a smooth affine curve by
a finite group, and $Y_0\otimes\Fbar=(\mathcal{M}_\fa\otimes\Fbar)/\cJ$; its component $Z$ has
smooth projective model $(W/\cJ)^\sim$.  The scalar matrix $s$ of $\mathfrak{p}$ is central in
$G$, so right multiplication by $s$ induces an automorphism $R_s$ of $Y_0$ over
$\mathbb{F}_{Q_0}$.  Let $y\in Z$ lie above $j=0$, the image of a point
$x=(\phi_0,\alpha)\in P_0\cap W^\circ$.  The Frobenius $F$ of
Lemma~\ref{lem:frobbound} commutes with the quotient map, and on $\Fbar$-points of a scheme
over $\mathbb{F}_{Q_0}$ it is composition with the $Q_0$-power map of $\Fbar$; by
Fact~\ref{fact:goodred}(i) and the remark after it, it maps $x$ to the class of the Frobenius
twist $\bigl(\phi_0,\,v\mapsto\alpha(v)^{Q_0}\bigr)$ of $x$ (the coefficients of $\phi_0$ lie
in $\mathbb{F}_{Q_0}$), which is $x\cdot s$ by
Lemma~\ref{lem:jzero}(c).  So $F(y)=R_s(y)$.  Lemma~\ref{lem:frobbound} with
$\beta=R_s^{-1}$, applied to the component $Z$ and the set of its points above $j=0$, gives
together with \eqref{eq:jzerocount} and \eqref{eq:gonspec}
\[
  \frac{[\SL_2(A/\fa):\cJ]}{q+1}\ \le\ (Q_0+1)\,\gon\bigl((W/\cJ)^\sim\bigr)\ \le\ (q^{2n}+1)\,d.
  \qedhere
\]
\end{proof}

\section{Projective packets}
\label{sec:packets}

Throughout Sections~\ref{sec:packets}--\ref{sec:thmC} we fix $g\in\kbar$
such that the normalized module $\phi_T=\theta+g\tau+\tau^2$ satisfies
$\End_{\kbar}(\phi)=A$, and a prime $\lambda$ of $A$ of degree $n\ge2$.  Put
$Q=q^n$, fix a root $t_0\in\Fbar$ of $\lambda$, and let $t_i=t_0^{q^i}$ for
$i\in\mathbb{Z}/2n$, so that $t_{i+n}=t_i$.  Let $\mathbb{F}=\mathbb{F}_{q^{2n}}
\subset\Fbar$, regarded as an extension of $A/\lambda$ by $T\mapsto t_0$.

\subsection{The packet of a line}

Let $\mathcal{C}=\kbar\otimes_{\Fq}\mathbb{F}$, with the ring isomorphism
$\mathcal{C}\to\kbar^{\,\mathbb{Z}/2n}$ given by the components
$\varepsilon_i(x\otimes c)=xc^{q^i}$.  Let $\sigma(x\otimes c)=x^q\otimes c$;
then $\varepsilon_i(\sigma y)=\varepsilon_{i-1}(y)^q$.  Put $t=1\otimes t_0$,
so $\varepsilon_i(t)=t_i$, and write
\[
  A_g(t)=\begin{pmatrix}0&1\\t-\theta&-g\end{pmatrix}.
\]
The group $G_{k(g)}$ acts on $\mathcal{C}$ through the first factor.  Let
$V=\phi[\lambda]$ and let $V^{(0)}\subset V\otimes_{\Fq}\mathbb{F}$ be the
kernel of $\phi_T\otimes1-1\otimes t_0$; it is
$V\otimes_{A/\lambda}\mathbb{F}$, a two-dimensional $\mathbb{F}$-space, and
it is stable under $G_{k(g)}$.  For $j\ge0$ let
$r_j\colon V\otimes_{\Fq}\mathbb{F}\to\mathcal{C}$ be
$x\otimes c\mapsto x^{q^j}\otimes c$.

\begin{lemma}
\label{lem:fundamental}
Let $b_1,b_2$ be an $\mathbb{F}$-basis of $V^{(0)}$ and
$\cU=(r_j(b_c))_{0\le j\le1,\,1\le c\le2}\in M_2(\mathcal{C})$.  Then $\cU$
is invertible and $\sigma\cU=A_g(t)\,\cU$.
\end{lemma}

\begin{proof}
For $x\in V^{(0)}$ the identity
$\phi_T(x)^{q^j}=\theta^{q^j}x^{q^j}+g^{q^j}x^{q^{j+1}}+x^{q^{j+2}}$ gives
\begin{equation}\label{eq:rj}
  (t-\theta^{q^j})\,r_j=g^{q^j}r_{j+1}+r_{j+2}\qquad\text{on }V^{(0)}.
\end{equation}
With $j=0$ and $\sigma r_j=r_{j+1}$ this is $\sigma\cU=A_g(t)\cU$.  If the
component $\varepsilon_i(\det\cU)$ vanished, there would be a nonzero $w$ in
$V^{(0)}\otimes_{\mathbb{F},\varepsilon_i}\kbar\subseteq V\otimes_{\Fq}\kbar$
with $\varepsilon_ir_0(w)=\varepsilon_ir_1(w)=0$, and \eqref{eq:rj} would
give $\varepsilon_ir_j(w)=0$ for all $j$.  But $\varepsilon_i r_j$ is the
$\kbar$-linear extension of $x\mapsto x^{q^j}$ to $V\otimes_{\Fq}\kbar$,
and these maps for $0\le j<2n$ are linearly independent by the degree
count in the proof of Proposition~\ref{prop:det}, since $V$ has $q^{2n}$
points; so they span the dual of the $2n$-dimensional space
$V\otimes_{\Fq}\kbar$, which contradicts $w\ne0$.
\end{proof}

Now let $\mathcal{W}=\mathbb{F}v\subset V^{(0)}$ be a line and put
$p=(r_0(v),r_1(v))^{\mathsf T}\in\mathcal{C}^2$.  By
Lemma~\ref{lem:fundamental} every component of $p$ is a nonzero vector, so
$P_i=[\varepsilon_ir_0(v):\varepsilon_ir_1(v)]\in\PP^1(\kbar)$ is defined;
it depends only on $\mathcal{W}$, since $r_j(cv)=(1\otimes c)r_j(v)$.  We
call $P=(P_i)_{i\in\mathbb{Z}/2n}$ the \emph{packet} of $\mathcal{W}$.  From
$\sigma p=A_g(t)p$,
\begin{equation}\label{eq:packet}
  P_{i-1}^{[q]}=A_g(t_i)P_i\qquad(i\in\mathbb{Z}/2n),
\end{equation}
where $[q]$ raises both coordinates to the $q$-th power.  If
$P_i=[1:Z_i]$ with $Z_i\in\kbar^\times$, then
$A_g(t_i)(1,Z_i)^{\mathsf T}=(Z_i,t_i-\theta-gZ_i)^{\mathsf T}$,
so $P_{i-1}$ is in the finite chart and
\begin{equation}\label{eq:affine}
  Z_{i-1}^q=\frac{t_i-\theta}{Z_i}-g .
\end{equation}
At $Z_i=0$ or $P_i=[0:1]$ we use \eqref{eq:packet} directly.
More generally, a \emph{packet system} $(g,P)$ is a normalized module with
$\End_{\kbar}(\phi)=A$ together with a solution $P$ of \eqref{eq:packet},
with the same $t_i$.

\subsection{The reduced field}

\begin{lemma}
\label{lem:reduced}
Suppose that $\mathcal{W}$ is stable under $G_{F_1}$ for a field $F_1\supseteq
k(g)$ with $[F_1:k]\le D_0$.  There is a field $F$ with $k(g)\subseteq F
\subseteq F_1$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F/k(g)$ is separable and $[F:k]\le D_0$;
\item every $P_i$ is $[0:1]$ or $[1:Z_i]$ with $Z_i\in F\mathbb{F}$;
\item for every embedding $\iota\colon F\to\kbar$ over $k$ there is
      a packet system $(\iota g,P^\iota)$ obtained by applying
      $\iota\otimes1$ to the tensor coordinates over
      $F\otimes_{\Fq}\mathbb F$ described below and then taking
      components.  Distinct embeddings give distinct systems.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $e\in\mathcal{C}$ be the idempotent with $e\,\mathcal{C}=
\operatorname{Ann}(r_0(v))$ and put $Z=(1-e)\,r_1(v)\,((1-e)r_0(v)+e)^{-1}$;
then $P_i=[\varepsilon_i(1-e):\varepsilon_i(Z+e)]$.  For $\gamma\in
G_{F_1}$ we have $\gamma v=cv$ with $c\in\mathbb{F}^\times$, so $\gamma$
multiplies $r_0(v)$ and $r_1(v)$ by the unit $1\otimes c$ and fixes $e$ and
$Z$.  Write $e=\sum_\beta e_\beta\otimes\beta$ and
$Z=\sum_\beta z_\beta\otimes\beta$ in an $\Fq$-basis $(\beta)$ of
$\mathbb{F}$.  Since $V\subset k(g)^{\rm sep}$, the elements $e_\beta,
z_\beta$ lie in $k(g)^{\rm sep}$, and they are fixed by $G_{F_1}$; an
element separable over $F_1$ and fixed by $G_{F_1}$ lies in $F_1$.  Let
$F=k(g,e_\beta,z_\beta:\beta)$; this gives (i), and (ii) holds because
$\varepsilon_i(Z)=\sum_\beta z_\beta\beta^{q^i}$.  Put
$R=F\otimes_{\Fq}\mathbb F$ and $b=(1-e,Z+e)^{\mathsf T}$.
The columns $\sigma b$ and $A_g(t)b$ are unimodular over $R$.
Indeed $R$ is a product of fields, $b$ is unimodular by its two
charts, $\sigma$ preserves unimodularity, and $t-\theta$ is a
unit.  Their wedge vanishes by \eqref{eq:packet} after extension
to $\mathcal C$, hence already over $R$.  In each field factor
they are therefore proportional by a nonzero scalar, so
$\sigma b=u_b A_g(t)b$ for some $u_b\in R^\times$.
The map $\iota\otimes1\colon R\to\mathcal C$ commutes with
$\sigma$ and sends $A_g(t)$ to $A_{\iota g}(t)$.  Taking projective
components gives $P^\iota$.  The endomorphism condition is
preserved since $\iota$ extends to an automorphism of $\kbar$
over $k$.  No action on $F\mathbb F$ fixing $\mathbb F$ is required.
Finally the infinite components of $P^\iota$ recover
$(\iota\otimes1)e$, and its finite coordinates, filled in by zero
at infinity, recover $(\iota\otimes1)Z$.  Inverting the Moore
matrix $(\beta^{q^i})$, which is invertible by the degree count in the
proof of Proposition~\ref{prop:det} since $\mathbb F$ has $q^{2n}$
elements, recovers $\iota(e_\beta)$ and
$\iota(z_\beta)$.  Together with $\iota(g)$ these determine
$\iota$ on $F$.
\end{proof}

\subsection{The separable base and normalized valuations}

Let $j_\theta$ be the largest $j\ge0$ with $\theta^{1/p^j}\in F$.
Such $j$ include zero and satisfy
$p^j=[k(\theta^{1/p^j}):k]\le[F:k]\le D_0$,
since $X^{p^j}-\theta$ is Eisenstein at $\theta$.
Put $u=\theta^{1/p^{j_\theta}}$ and $K=\Fq(u)$.
For any finite extension $E/K$, Frobenius gives
$[E^p:K^p]=[E:K]$, whence $[E:E^p]=[K:K^p]=p$ by the tower
law and $K^p=\Fq(u^p)$.
By maximality of $j_\theta$ we have $u\notin F^p$, so
$F=F^p(u)=KF^p$.  Raising this equality to successive $p$-powers
and adjoining $K$ gives $F=KF^{p^r}$ for all $r\ge1$.
For large enough $r$ the $p^r$-th powers of a finite set of
field generators of $F/K$ are separable over $K$.  Indeed each
minimal polynomial has the form $h(X^{p^s})$ with $h$ irreducible
and $h'\ne0$, and one may take $r$ at least the largest such $s$.
These powers generate $KF^{p^r}$ over $K$, so $F/K$ is separable.
For a finite extension $E/K$ and a place $v$ of $E$ above the place $v_0$
of $K$ put $v(x)=\ord_v(x)/e(v|v_0)$, and for a family $(f_v)$ put
\[
  \wsum_v f_v=\frac1{[E:K]}\sum_v e(v|v_0)\,[\kappa(v):\Fq]\,f_v .
\]
The total weight of the places above $v_0$ is $\deg v_0$, the product formula
reads $\tsum_vv(x)=0$ for $x\in E^\times$, and the heights
$h(x)=\tsum_v\max(0,-v(x))$ and, for $P\in\PP^1(E)$ with primitive local
representatives, $h(P)=\tsum_v(-\nu(p))$ for any global representative $p$,
do not change when $E$ is enlarged.  Put
\[
  H=h(g),\quad h_\theta=h(\theta),\quad
  m_v=\max(0,-v(g)),\quad e_v=\max(0,-v(\theta)).
\]
Since $\theta=u^{p^{j_\theta}}$ has its only pole at the place $\infty_K$
of $K$, which has degree one, $h_\theta=p^{j_\theta}\le D_0$, $e_v=h_\theta$
at the places above $\infty_K$ and $e_v=0$ at all other places.  We call
the latter places \emph{finite}.  Note that $e_v$ is the pole order of
$\theta$, not a ramification index.

\begin{lemma}
\label{lem:plateau}
For a packet system $(g,P)$, $\max_ih(P_i)\le(H+h_\theta)/(q-1)$.
\end{lemma}

\begin{proof}
The entries of $A_g(t_i)$ have valuation at least $-m_v-e_v$, since $t_i$ is
a constant.  By \eqref{eq:packet},
$qh(P_{i-1})=h(P_{i-1}^{[q]})\le h(P_i)+H+h_\theta$.  Apply this at an
index $i-1$ where $h(P_{i-1})$ is maximal.
\end{proof}

\subsection{Local types}

\begin{lemma}
\label{lem:types}
Let $(g,P)$ be a packet system and $v$ a place of a field containing all
$Z_i$ with $m=m_v>2e_v$, $e=e_v$, and put $a=-m/q$.  Then every
$P_i=[1:Z_i]$ with $Z_i\ne0$, and exactly one of the following holds:
\[
  \textup{(M)}\ \ v(Z_i)=m+v(t_i-\theta)\ \text{for all }i;\qquad
  \textup{(N)}\ \ v(Z_i)=a\ \text{for all }i.
\]
\end{lemma}

We call $v$ a place of \emph{type M} or of \emph{type N} accordingly.

\begin{proof}
We have $v(t_i-\theta)\ge-e$, $m-e>0>a$ and $m/q-e>-m$.
If $v(Z_i)=a$, then \eqref{eq:affine} gives $v(Z_{i-1})=a$,
since $v((t_i-\theta)/Z_i)>-m$.  If $P_i=[0:1]$, then
\eqref{eq:packet} gives $Z_{i-1}^q=-g$, so $v(Z_{i-1})=a$.
Propagating backwards around the cycle would give $v(Z_i)=a$,
a contradiction.  Also $P_i=[1:0]$ would force $P_{i-1}=[0:1]$.
Thus all $Z_i$ are finite and nonzero.  If $v(Z_{i-1})>a$,
then $v(Z_{i-1}^q+g)=-m$ and $v(Z_i)=m+v(t_i-\theta)>a$.
Iteration gives type M.  If no valuation exceeds $a$, a value
$v(Z_{i-1})<a$ would force
$v(Z_i)=v(t_i-\theta)-qv(Z_{i-1})>m-e>a$.  Thus in this
remaining case every valuation equals $a$, giving type N.
\end{proof}

\section{Interpolation at a pole of the coefficient}
\label{sec:interp}

\subsection{The coefficient algebra}

Fix a packet system $(g,P)$ and a place $v$ of type N, with $m=m_v>2e$,
$e=e_v$.  Put
\begin{equation}\label{eq:consts}
  a=-\frac mq,\quad s=\frac{2m}{q(q-1)},\quad b=s-a=\frac{(q+1)m}{q(q-1)},
  \quad b_j=b(1-q^{-j})\ \ (j\ge0).
\end{equation}
These satisfy the following identities.  Since $(q-1)b=(q+1)m/q=m+m/q$, we have
$q(a+b_j)=-m+qb-bq^{1-j}=m/q+b-bq^{1-j}=-a+b_{j-1}$; also
$-a+b=m/q+(q+1)m/(q(q-1))=2m/(q-1)=qs$ and $(q-1)s=2m/q=-2a$; and
$b_j-b_{j-1}=b(q^{1-j}-q^{-j})$ and $b_i+b_j-b_{i+j}=b(1-q^{-i})(1-q^{-j})$.  Thus
\begin{gather}
  q(a+b_j)=-a+b_{j-1}\ (j\ge1),\qquad qs=-a+b=\frac{2m}{q-1},\qquad
  (q-1)s=-2a,\label{eq:ident}\\
  b_j-b_{j-1}=(q-1)bq^{-j}=\frac{(q+1)m}{q^{j+1}},\qquad
  b_i+b_j-b_{i+j}=b(1-q^{-i})(1-q^{-j})\ge0,\label{eq:ident2}
\end{gather}
with strict inequality in the last relation when $i,j>0$.

Let $\mathbf{C}$ be the completion at (a place above) $v$ of a field
containing the $Z_i$ and $\mathbb{F}$, and let
$R=\mathbf{C}[t]/(\lambda(t))$; we always represent an element of $R$ by its
polynomial of degree $<n$, and write $\nu$ for the minimum valuation of its
coefficients.  Since $\lambda$ is monic with coefficients in $\Fq$ and its
roots $t_0,\dots,t_{n-1}$ are distinct constants:
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item evaluation $R\to\mathbf{C}^n$ at $t_0,\dots,t_{n-1}$ is an isometry
      for $\nu$ (the Vandermonde matrix and its inverse have constant
      entries);
\item reduction modulo $\lambda$ does not lower $\nu$, so
      $\nu(xy)\ge\nu(x)+\nu(y)$, and a monomial of degree $d$ contributes
      after reduction only to degrees $\le d$;
\item the map $\sigma$, raising coefficients to the $q$-th power, is a ring
      endomorphism of $R$ with $\nu(\sigma x)=q\nu(x)$ and
      $(\sigma x)(t_i)=x(t_{i-1})^q$.
\end{enumerate}

Let $y\in R$ interpolate the first half of the packet, $y(t_i)=Z_i$ for
$0\le i<n$.  Then $\nu(y)=a$ and $\nu(y^{-1})=-a$ by (R1).

\begin{lemma}
\label{lem:discrepancy}
Put $D_i=Z_i-Z_{i+n}$.  Then $v(D_i)\ge s-e/(q-1)$ for every $i$, and
\begin{equation}\label{eq:interp}
  \sigma y=(t-\theta)y^{-1}-g+\cE,\qquad
  \nu(\cE)\ge q\Bigl(s-\frac e{q-1}\Bigr),
\end{equation}
where $\cE(t_0)=D_{n-1}^q$ and $\cE(t_i)=0$ for $0<i<n$.
For $y^{(2)}(t_i)=Z_{i+n}$, $0\le i<n$, the same formula
holds with $y^{(2)}$ in place of $y$ and $-\cE$ in place of
$\cE$, with the same valuation bound.
\end{lemma}

\begin{proof}
Subtracting \eqref{eq:affine} at $i$ and at $i+n$ gives
$D_{i-1}^q=-(t_i-\theta)D_i/(Z_iZ_{i+n})$.  Hence the $D_i$ all vanish or
none does, and in the second case $qv(D_{i-1})=v(t_i-\theta)+v(D_i)-2a\ge
-e+v(D_i)-2a$; at an index where $v(D_{i-1})$ is minimal this gives
$(q-1)v(D_{i-1})\ge-e-2a$, that is $v(D_{i-1})\ge s-e/(q-1)$.  By
\eqref{eq:affine} and (R3), $\sigma y-(t-\theta)y^{-1}+g$
vanishes at $t_1,\ldots,t_{n-1}$ and equals
$Z_{n-1}^q-Z_{2n-1}^q=D_{n-1}^q$ at $t_0$.  In the second half
the difference at $t_0$ is $Z_{2n-1}^q-Z_{n-1}^q=-D_{n-1}^q$.
Apply (R1) to each interpolation.
\end{proof}

\subsection{Interpolation slopes}

\begin{lemma}
\label{lem:slopes}
Let $1\le J\le n-1$ and suppose
\begin{equation}\label{eq:L41}
  e<(q-1)bq^{-J}.
\end{equation}
Then the coefficients of $y$ (or of the interpolation of the second half)
satisfy
\[
  v(y_0)=a,\qquad v(y_j)=a+b_j\ \ (1\le j\le J),\qquad
  v(y_j)\ge a+b_J\ \ (J<j<n).
\]
Moreover $v((y^{-1})_0)=-a$ and $v((y^{-1})_j)\ge-a+b_{\min(j,J)}$ for
$j\ge1$.  At a finite place, \eqref{eq:L41} holds for every $J$.
\end{lemma}

\begin{proof}
By \eqref{eq:ident2}, \eqref{eq:L41} gives $b_j-b_{j-1}>e$ for $j\le J$ and
$b-b_J>e/(q-1)$, and with \eqref{eq:ident} it gives
\begin{equation}\label{eq:L42}
  \nu(\cE)\ge q\Bigl(s-\frac e{q-1}\Bigr)=-a+b-\frac{qe}{q-1}>-a+b_{J-1}.
\end{equation}

\emph{Step 1.}  For $k\ge1$, the coefficient of degree $k$ in
\eqref{eq:interp} gives $qv(y_k)\ge-a-e$, since $\nu((t-\theta)y^{-1})\ge
-a-e$, $g$ is constant, and \eqref{eq:L42} holds.  As $m>2e$, $-a-e>qa$,
so $v(y_k)>a$ for $k\ge1$; since $\nu(y)=a$, $v(y_0)=a$.  Put
$Y=y_0^{-1}y-1$, which has zero constant coefficient and $\nu(Y)>0$; then
$y^{-1}=y_0^{-1}\sum_{d\ge0}(-Y)^d$ in the complete algebra $R$.

\emph{Step 2.}  For $1\le j<n$ let $W_j=\min_{j\le k<n}(v(y_k)-a)$.  Assume
$W_i\ge b_i$ for $1\le i<j$, where $j\le J$.  A monomial of $Y^d$ before
reduction is a product of coefficients $Y_{i_1}\cdots Y_{i_d}$, $1\le
i_\ell<n$, times $t^{\sum i_\ell}$; by (R2) it contributes to an output
degree $\ge j$ only if $\sum i_\ell\ge j$.  If some $i_\ell\ge j$ its
valuation is at least $W_j$; otherwise it is at least $\sum b_{i_\ell}\ge
b_{\sum i_\ell}\ge b_j$ by \eqref{eq:ident2}.  Hence the coefficients of
$y^{-1}$ of degree $\ge j$ have valuation at least $-a+\min(W_j,b_j)$, and
in the same way those of degree $\ge j-1$ have valuation at least
$-a+b_{j-1}$.  In \eqref{eq:interp}, the coefficients of degree $\ge j$ of
$ty^{-1}$ come from coefficients of $y^{-1}$ of degree $\ge j-1$ (including
the reduction of $t\cdot t^{n-1}$), those of $\theta y^{-1}$ cost at most
$e$ more, $g$ is constant, and $\cE$ is controlled by \eqref{eq:L42}.  So
\[
  q(a+W_j)\ge-a+\min\{b_{j-1},\ W_j-e,\ b_j-e\}.
\]
If $W_j<b_j$, then $q(a+W_j)<q(a+b_j)=-a+b_{j-1}$, and since
$b_j-e>b_{j-1}$ the minimum must be $W_j-e$; then $(q-1)W_j\ge-(q+1)a-e$,
that is $W_j\ge b-e/(q-1)>b_J\ge b_j$, a contradiction.  Hence $W_j\ge b_j$
for $1\le j\le J$, which gives the inequalities for $y$ and for $y^{-1}$.

\emph{Step 3.}  The constant coefficient of $y^{-1}$ is $y_0^{-1}$ plus
terms of strictly higher valuation, so it has valuation $-a$.  Suppose
$v(y_i)=a+b_i$ for $1\le i<j$, where $j\le J$.  Then the coefficient of
degree $j-1$ of $y^{-1}$ has valuation exactly $-a+b_{j-1}$: for $j\ge2$ its
term $-y_0^{-2}y_{j-1}$ has this valuation, a term using an index $\ge j$
costs at least $b_j>b_{j-1}$, and a term using at least two positive
indices of sum $\ge j-1$ costs more than $b_{j-1}$ by the strict form of
\eqref{eq:ident2}, also after reduction.  In degree $j$ of the right side of
\eqref{eq:interp}, the term $t\cdot(y^{-1})_{j-1}t^{j-1}$ has valuation
$-a+b_{j-1}$; the reduction of $t\cdot(y^{-1})_{n-1}t^{n-1}$ costs at least
$b_j$ since $n-1\ge j$; the term from $\theta y^{-1}$ has valuation at least
$-a+b_j-e>-a+b_{j-1}$; and $\cE$ is higher by \eqref{eq:L42}.  So
$qv(y_j)=-a+b_{j-1}=q(a+b_j)$.  At a finite place $e=0$.
\end{proof}

\begin{corollary}
\label{cor:divis}
Let $w$ be a finite place of $F$ of type N and let $\omega=1/e(w|v_0)$ be
the positive generator of its value group.  If $1\le J\le n-1$, then
$q^{J+1}$ divides $\ord_w(g)$; in particular $\omega\le m/q^{J+1}$.
\end{corollary}

\begin{proof}
The coefficients $y_j$ lie in the unramified extension $F\mathbb{F}$ of $F$
at $w$, so $v(y_J)-v(y_{J-1})=(q+1)m/q^{J+1}$ lies in $\omega\mathbb{Z}$
by Lemma~\ref{lem:slopes} and \eqref{eq:ident2}.  As $m/\omega=-\ord_w(g)$
and $\gcd(q+1,q)=1$, the claim follows.
\end{proof}

\subsection{Contact of two embeddings}

Let $\Omega/K$ be a finite normal extension containing $\mathbb{F}$ and the
images of all $K$-embeddings of $F$, and let $\iota_0$ be the inclusion and
$\iota$ another $K$-embedding of $F$ into $\Omega$.  Let $v$ be a place of
$\Omega$ such that $\iota_0$ and $\iota$ induce the same place $w$ of $F$
and the same embedding of the residue field $\kappa(w)$.  Let $\varpi\in F$
be a uniformizer at $w$, $\omega=v(\varpi)$, and define the \emph{contact}
\begin{equation}\label{eq:contact}
  c=\inf_{x\in\mathcal{O}_{F,w}}v(x-\iota x),\qquad c_0=c-\omega .
\end{equation}

\begin{lemma}
\label{lem:contact}
$c=v(\varpi-\iota\varpi)\ge\omega$, and $v(x-\iota x)\ge v(x)+c_0$ for
every $x\in(F\mathbb{F})^\times$, where $\iota$ is extended to $F\mathbb{F}$
by the identity on $\mathbb{F}$.  Also $v(\iota x)=v(x)$, since $\iota$ and $\iota_0$ induce the same place;
moreover $v(x-\iota x)\ge c$ for every $x$ integral in the completion of
$F\mathbb{F}$ at $w$; and for the packet systems of
Lemma~\ref{lem:reduced},
$\dist_v(P_i,P^\iota_i)\ge c$ for all $i$.
\end{lemma}

\begin{proof}
The algebraic constants of $F$ embed into $\kappa(w)$, so $\iota$ and
$\iota_0$ agree on them, and the extension of $\iota$ by the identity on
$\mathbb{F}$ is well defined on $F\mathbb{F}$.  The completion of
$F\mathbb{F}$ at $w$ is $\kappa((\varpi))$, where $\kappa$ is its field of
constants, which consists of the roots of $X^{\#\kappa}-X$; both embeddings
extend continuously to it and agree on $\kappa$, because the roots of
$X^{\#\kappa}-X$ are determined by their residues.  For $x=\sum_{j\ge j_0}
c_j\varpi^j$ we get $x-\iota x=\sum c_j(\varpi^j-(\iota\varpi)^j)$, and for
every integer $j$, $v(\varpi^j-(\iota\varpi)^j)\ge j\omega+v(\varpi-
\iota\varpi)-\omega$.  This gives both inequalities, and equality for
$x=\varpi$.  The same computation gives $v(x-\iota x)\ge c$ for every $x$
integral in the completion of $F\mathbb{F}$ at $w$: then $j_0\ge0$, the
term $j=0$ vanishes, and each term with $j\ge1$ has valuation at least
$(j-1)\omega+c\ge c$.  For the packets, choose for each $i$ the chart in which the
affine coordinate of $P_i$ is integral; the same chart works for
$P^\iota_i$, and the wedge of the two primitive representatives is a
difference $x-\iota x$ with $x$ integral.
\end{proof}

\subsection{Contact amplification}

\begin{lemma}
\label{lem:amplify}
Let $(g,P)$ and $(g',P')=(\iota g,P^\iota)$ be as in
Lemma~\ref{lem:contact} at a place $v$ of type N for $(g,P)$, let $2\le
J\le n-1$, assume \eqref{eq:L41}, and put
\[
  R_0=4q^Je,\qquad L_J=bq^{-J}+2JR_0+e .
\]
If $2JR_0<b_1$ and $c_0>L_J$, then
\[
  \min_iv(Z_i-Z'_i)\ge s+c_0-bq^{-J}-2JR_0,\qquad
  v(g-g')\ge qs+c_0-L_J .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:contact}, $v(g')=v(g)$ and $v(Z'_i)=v(Z_i)$, so $v$ is
of type N for $(g',P')$ with the same $m$.  Let $y'$ interpolate the first
half of $P'$; its coefficients are $y'_j=\iota y_j$.  Put $\Delta y=y-y'$,
$\Delta g=g-g'$, $\Delta\cE=\cE-\cE'$ and $z=(yy')^{-1}$.  Subtracting the
two instances of \eqref{eq:interp},
\begin{equation}\label{eq:diff}
  \sigma\Delta y=\cB\,\Delta y-\Delta g+\Delta\cE,\qquad
  \cB=(\theta-t)z .
\end{equation}

\emph{The discrepancy.}  By Lemma~\ref{lem:discrepancy} and
Lemma~\ref{lem:contact}, $v(D_{n-1}-\iota D_{n-1})\ge s-e/(q-1)+c_0$, so
$\nu(\Delta\cE)\ge q(s-e/(q-1)+c_0)$.  This exceeds $-a+b+c_0$: by
\eqref{eq:ident} this amounts to $(q-1)c_0>qe/(q-1)$, which holds if $e=0$
because $c_0>0$, and if $e>0$ because $c_0>2JR_0+e\ge8q^Je$.

\emph{The coefficients of $\cB$.}  By Lemma~\ref{lem:slopes} for $y$ and
$y'$, and \eqref{eq:ident2} applied to the convolution (an output degree
$\ge j$ needs an input index $\ge j$ or two indices of sum $\ge j$),
$v(z_0)=-2a$ and $v(z_i)\ge-2a+b_{\min(i,J)}$ for $i\ge1$.  Multiplying by
$\theta-t$ (the factor $t$ shifts degrees by one, with a reduction from
$z_{n-1}$, and $n-1\ge J$), and using $b_{\min(i,J)}-e\ge
b_{\min(i-1,J-1)}$ from \eqref{eq:L41},
\begin{equation}\label{eq:Bcoef}
  v(\cB_0)\ge-2a-e,\qquad v(\cB_1)=-2a,\qquad
  v(\cB_i)\ge-2a+b_{\min(i-1,J-1)}\ (2\le i<n).
\end{equation}
For the equality, $-z_0$ has valuation $-2a$, while $\theta z_1$ and the
reduction term have valuations at least $-2a+b_1-e$ and $-2a+b_J$.

\emph{The differences.}  Let $r_i=v(\Delta y_i)-a$ and
$r_*=\min_{0\le i<n}r_i$.  By Lemma~\ref{lem:contact} and
Lemma~\ref{lem:slopes},
\begin{equation}\label{eq:r-init}
  r_i\ge b_{\min(i,J)}+c_0 .
\end{equation}
If $r_*=\infty$ there is nothing to prove.  The term $-\Delta g$ in
\eqref{eq:diff} is constant and plays no role in degrees $\ge1$.

\emph{Case 1: $r_*<b-R_0$.}  Put $U_j=b_j+q^{-j}r_*$.  Then $U_0=r_*$,
$q(a+U_j)=-a+U_{j-1}$, and $U_j-U_{j-1}=(q-1)q^{-j}(b-r_*)$, which for
$1\le j\le J$ exceeds $4(q-1)e\ge e+e/q$ if $e>0$ and is positive if
$e=0$.  We show by induction that $r_j=U_j$ and $r_k>U_j$ for $k>j$, for
$0\le j\le J$.  For $j=0$: in degrees $\ge1$ the right side of
\eqref{eq:diff} has valuation at least $-a+r_*-e$, so $r_k\ge U_1-e/q>r_*$
for $k\ge1$, and $r_0=r_*$.  For $1\le j\le J$, consider the terms
$\cB_i\Delta y_k$ with $i+k\ge j$, which are the only ones contributing to
degrees $\ge j$.  If $k<j-1$ then $i\ge2$ and, by \eqref{eq:Bcoef} and
\eqref{eq:ident2}, the valuation is at least $-a+U_k+b_{j-1-k}\ge
-a+b_{j-1}+q^{-k}r_*>-a+U_{j-1}$ (as $r_*\ge c_0>0$ by \eqref{eq:r-init}).  If $k=j-1$, the term $\cB_1\Delta
y_{j-1}t^j$ has valuation exactly $-a+U_{j-1}$, and the terms with $i\ge2$
are higher.  If $k\ge j$, the valuation is at least $-a-e+r_k$, since
$v(\cB_i)\ge-2a-e$ for every $i$.  To compare this with $-a+U_{j-1}$, let
$k_*\ge j$ be an index at which $r_k$ is minimal among $k\ge j$.  In degree
$k_*$ every term on the right of \eqref{eq:diff} has valuation at least
$\min\{-a+U_{j-1},\,-a-e+r_{k_*}\}$: the terms with $k<j-1$ and $k=j-1$ by
the two estimates just made (which hold in every degree $\ge j$), those with
$k\ge j$ because $r_k\ge r_{k_*}$, and the discrepancy because
$\nu(\Delta\cE)>-a+b+c_0>-a+U_{j-1}$.  Since $-a+U_{j-1}=q(a+U_j)$,
comparison with the left side gives
$q(a+r_{k_*})\ge\min\{q(a+U_j),\,-a-e+r_{k_*}\}$, hence
$r_{k_*}\ge\min\{U_j,\,b-e/(q-1)\}$, because $(q-1)r\ge-(q+1)a-e$ means
$r\ge b-e/(q-1)$.  As $b-U_j=q^{-j}(b-r_*)>q^{-j}R_0\ge4e$, we have
$b-e/(q-1)>U_j$ if $e>0$, and $b>U_j$ if $e=0$; so $r_k\ge U_j$ for all
$k\ge j$.  Since also $U_j>U_{j-1}+e$, the terms with $k\ge j$ have
valuation at least $-a-e+U_j>-a+U_{j-1}$.  The discrepancy is higher as
well.  Comparing
with the left side, whose coefficients have valuations $q(a+r_k)$, gives
$r_j=U_j$ and $r_k>U_j$ for $k>j$.  For $j=J$ this yields
$r_J=b_J+q^{-J}r_*<b_J+bq^{-J}<b_J+c_0$, contradicting \eqref{eq:r-init}.

\emph{Case 2: $r_*\ge b-R_0$.}  Suppose that $r_*<b_J+c_0-2JR_0$.  By
\eqref{eq:r-init} the minimum $r_*$ is attained at an index $<J$, so there
is a largest $d<J$ with $r_d\le r_*+2dR_0$, and then $r_k>r_d+2R_0$ for all
$k>d$ (for $d<k<J$ by maximality, for $k\ge J$ by \eqref{eq:r-init}).  In
degree $d+1$ of the right side of \eqref{eq:diff}: the term $\cB_1\Delta
y_d$ has valuation exactly $-a+r_d$; the terms with $k<d$ have $i\ge2$ and
valuation at least $-a+r_*+b_1>-a+r_d$, since $2JR_0<b_1$ and $J\ge2$; the
terms with $k=d$, $i\ge2$ are higher by \eqref{eq:Bcoef}; the terms with
$k>d$ have valuation at least $-a-e+r_k>-a+r_d$, because
$r_k>r_d+2R_0$ and $2R_0\ge e$ even when $R_0=e=0$.
The discrepancy is higher since $r_d<b+c_0$.  But
the left side has valuation $q(a+r_{d+1})$ and
\[
  q(a+r_{d+1})-(-a+r_d)=(q-1)(r_d-b)+q(r_{d+1}-r_d)>-(q-1)R_0+2qR_0\ge0,
\]
a contradiction.  Hence $r_*\ge b_J+c_0-2JR_0$.

In both cases $\nu(\Delta y)\ge a+b_J+c_0-2JR_0=s+c_0-bq^{-J}-2JR_0$, and by
(R1) this bounds $v(Z_i-Z'_i)$ for $0\le i<n$; the second half is treated
in the same way.  Put $C=c_0-L_J$, so $v(Z_i-Z'_i)\ge s+C+e$ for all $i$.
Subtracting the two instances of \eqref{eq:affine},
\[
  g-g'=\frac{(\theta-t_i)(Z_i-Z'_i)}{Z_iZ'_i}-(Z_{i-1}-Z'_{i-1})^q,
\]
whose terms have valuations at least $-e+s+C+e-2a=qs+C$ and $q(s+C+e)\ge
qs+C$.
\end{proof}

For $m>0$ write $\Pi(m)=2m/(q-1)=qs$.

\begin{corollary}
\label{cor:amplify}
For every $\eta>0$ there is $J_0(q,\eta)\ge2$, and for every
$J\ge J_0(q,\eta)$ there is $M(q,\eta,J)\ge2$, such that the following
holds.  In the setting of Lemma~\ref{lem:amplify}, if $n>J+1$,
$m>M(q,\eta,J)\,e$ and $c_0>\eta m$, then
\[
  \min\{v(g-g'),\ c_v(P,P')\}\ge\Pi(m)+c_0-\eta m,
  \qquad c_v(P,P')=\min_i\dist_v(P_i,P'_i).
\]
\end{corollary}

\begin{proof}
Since $b/m$ depends only on $q$, choose $J_0=J_0(q,\eta)\ge2$
so that $bq^{-J}<\eta m/2$ for all $J\ge J_0$.  Given such $J$,
choose $M=M(q,\eta,J)\ge2$ so large that $m>Me$ implies
\eqref{eq:L41}, $2JR_0<b_1$ and $2JR_0+e<\eta m/2$.
Indeed these impose only positive upper bounds on $e/m$ depending
on $q,\eta,J$, since $R_0=4q^Je$.  Then $L_J<\eta m<c_0$, and
Lemma~\ref{lem:amplify} gives $v(Z_i-Z'_i)\ge s+C$ and $v(g-g')\ge qs+C$
with $C=c_0-\eta m$.  The vectors $(Z_i^{-1},1)$ and $(Z_i'^{-1},1)$ are
primitive representatives, and their wedge has valuation
$v(Z_i-Z'_i)-2a\ge s+C-2a=qs+C$.
\end{proof}

\section{Nondegeneracy and contact detectors}
\label{sec:detect}

For $\ell\ge0$ let $M_0=1$ and
\[
  M_\ell(g)=(\sigma^{\ell-1}A_g)\cdots(\sigma A_g)\,A_g\in M_2(\kbar[t]),
\]
where $\sigma$ raises the coefficients of a polynomial in $t$ to the $q$-th
power, so that $\sigma A_g=\left(\begin{smallmatrix}0&1\\t-\theta^q&-g^q
\end{smallmatrix}\right)$.  By \eqref{eq:packet},
$P_{i-\ell}^{[q^\ell]}=M_\ell(g)(t_i)P_i$, and $\det M_\ell(g)=
\prod_{j<\ell}(\theta^{q^j}-t)$.  Write $\qb\ell=1+q+\dots+q^{\ell-1}$.

\subsection{A single packet satisfies no relation of bounded degree}

\begin{lemma}
\label{lem:nondeg}
Let $b_0\ge1$, $L\ge0$ and $\delta>0$.  There is $n_1=n_1(q,b_0,L,\delta)$
such that for $n>n_1$ and every packet system $(g,P)$ there is no nonzero
$f\in\kbar[t][X,Y]$, homogeneous in $(X,Y)$ of degree between $1$ and
$b_0$ and of degree at most $L$ in $t$, with $f(t_i,P_i)=0$ for at least
$2\delta n$ indices $i\in\mathbb{Z}/2n$.
\end{lemma}

\begin{proof}
Factor $f$ in $\kbar[t][X,Y]$.  A factor in $\kbar[t]$ vanishes at most
at $L$ of the values $t_i$, hence at most at $2L$ indices.  So for $n$
large some irreducible factor $f_1$ of positive degree $b'\le b_0$ in
$(X,Y)$ vanishes on a set $S$ of at least $\eta\cdot2n$ indices, with
$\eta=\delta/(2b_0)$.  Let $B_1$ be an integer with $(B_1+1)\eta>2$.
Counting incidences, $\sum_{0\le\alpha\ne\beta\le B_1}
\#\bigl((S+\alpha)\cap(S+\beta)\bigr)\ge((B_1+1)^2\eta^2-(B_1+1)\eta)\,2n$:
with $N_x=\#\{\alpha\in[0,B_1]:x\in S+\alpha\}$ for $x\in\mathbb{Z}/2n$, the
left side is $\sum_xN_x^2-(B_1+1)\#S$ and $\sum_xN_x=(B_1+1)\#S$, so the
Cauchy--Schwarz inequality bounds it below by
$(B_1+1)^2(\#S)^2/(2n)-(B_1+1)\#S$, which is increasing in $\#S$ for
$\#S\ge\eta\cdot2n$ because $(B_1+1)\eta>2$.  So there is $j_0\in[1,B_1]$ such that $i$ and $i-j_0$ lie in $S$ for at
least $\eta'\cdot2n$ indices $i$, where $\eta'>0$ depends only on $\eta$.
For such $i$, raising $f_1(t_{i-j_0},P_{i-j_0})=0$ to the power $q^{j_0}$
shows that $f_1$ and
\[
  f_2(t;X,Y)=f_1^{\sigma^{j_0}}\bigl(t;M_{j_0}(g)(t)(X,Y)^{\mathsf T}\bigr)
\]
have the common zero $P_i$ at $t=t_i$.  Their resultant in $(X,Y)$ has
degree at most $2b_0L+b_0^2B_1$ in $t$ and vanishes at at least $\eta'n$
distinct values $t_i$, so for $n$ large it vanishes identically.  Since
$f_1$ is irreducible and $f_2$ is obtained from the irreducible
$f_1^{\sigma^{j_0}}$ by a substitution invertible over $\kbar(t)$, we get
$f_2=c(t)f_1$ with $c\in\kbar(t)^\times$.  Hence the zero set
$\Sigma\subset\PP^1(\overline{\kbar(t)})$ of $f_1$, which is nonempty of
size at most $b_0$, satisfies $M_{j_0}(g)\Sigma=\Sigma^{\sigma^{j_0}}$.

Let $K'\supseteq k(g)$ be the finite extension generated by the
coefficients of $f_1$, and let $\mu$ be a prime of $A$, of degree $n_\mu$,
whose roots $s_l=s_0^{q^l}$ avoid the finitely many constants at which $c$
has a zero or pole or the specialization of $f_1$ drops degree.  Let
$S_l\subset\PP^1(\kbar)$ be the zero set of $f_1(s_l;\cdot)$, and let
$\cU_l$ be the components of the fundamental matrix of
Lemma~\ref{lem:fundamental} for $\phi[\mu]$.  Then
$M_{j_0}(g)(s_l)S_l=S_{l-j_0}^{[q^{j_0}]}$ and
$M_{j_0}(g)(s_l)\cU_l=\cU_{l-j_0}^{[q^{j_0}]}$, so the finite sets
$T_l=\cU_l^{-1}S_l$ satisfy $T_l=T_{l-j_0}^{[q^{j_0}]}$.  Going around the
orbit of $l$, a power of the Frobenius permutes $T_l$, so $T_l\subset
\PP^1(\Fbar)$.  Let $G'\subseteq G_{K'}=\Gal(K'^{\rm sep}/K')$ be the subgroup
fixing $K'\Fbar$; it fixes the $s_l$ and the coefficients of $f_1$, so it
preserves $S_l$; it acts on $\cU_l$ through right multiplication by its image under
$\bar\rho_{\phi,\mu}$ (with $A/\mu$ embedded by $T\mapsto s_l$), and it fixes
the points of $T_l$.  Hence $T_l$ is stable under $\bar\rho_{\phi,\mu}(G')$.
By Fact~\ref{fact:PR} applied to $\phi$ over $K'$ and the consequence
stated after it, $\bar\rho_{\phi,\mu}(G_{K'})=\GL_2(A/\mu)$ for $\deg\mu$
large; as $G'$ is
normal in $G_{K'}$ with abelian quotient, $\bar\rho_{\phi,\mu}(G')\supseteq
\SL_2(A/\mu)$.  But the upper unipotent group of $\SL_2(A/\mu)$ has orbits
of size $\#(A/\mu)$ off its unique fixed point $[1:0]$ of $\PP^1$, and the
lower unipotent group fixes only $[0:1]$; so no nonempty set of size at most
$b_0<\#(A/\mu)$ is stable.  This contradiction proves the lemma; the bound
$n_1$ comes only from the counting and the resultant degree.
\end{proof}

The prime $\mu$ depends on the module, but it is used only to refute an
exact identity; the threshold $n_1$ does not depend on it.

\subsection{Bilinear relations come from isogenies}

For a row $r=(b(t),c(t))$ of polynomials $b=\sum b_jt^j$, $c=\sum c_jt^j$
over $\kbar$, put
\begin{equation}\label{eq:Lmap}
  \cL_g(r)=\sum_jb_j\,\phi_{T^j}+\sum_jc_j\,\tau\phi_{T^j}\in\kbar\{\tau\}.
\end{equation}
The terms have distinct $\tau$-degrees $2j$ and $2j+1$ with leading
coefficient one, so $\cL_g$ is injective.  A direct computation, using
$\tau^2=\phi_T-\theta-g\tau$, gives
\begin{equation}\label{eq:Lident}
  \cL_g(tr)=\cL_g(r)\,\phi_T,\qquad \cL_g((\sigma r)A_g)=\tau\,\cL_g(r).
\end{equation}
Indeed, $\cL_g(tr)=\sum_jb_j\phi_{T^{j+1}}+\sum_jc_j\tau\phi_{T^{j+1}}=\cL_g(r)\phi_T$.  For the
second identity, $(\sigma r)A_g=\bigl((t-\theta)\,\sigma c,\ \sigma b-g\,\sigma c\bigr)$, so
\[
  \cL_g((\sigma r)A_g)=\sum_jc_j^q(\phi_T-\theta)\phi_{T^j}+\sum_j(b_j^q-gc_j^q)\tau\phi_{T^j}
  =\sum_jc_j^q\tau^2\phi_{T^j}+\sum_jb_j^q\tau\phi_{T^j}=\tau\,\cL_g(r),
\]
using $\tau c=c^q\tau$.

\begin{lemma}
\label{lem:isogeny}
Let $L\ge0$.  There is $n_2=n_2(q,L)$ with the following property.  Let
$(g,P)$ and $(g',P')$ be packet systems with $n>n_2$, and suppose that a
nonzero $B\in M_2(\kbar[t])$ of degree at most $L$ satisfies
$P'_i\wedge B(t_i)P_i=0$ for all $i$.  Then there is such a $B$ with
coprime entries and
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(\sigma B)A_g=A_{g'}B$ and $0\ne\det B\in\Fq[t]$;
\item $B(t_i)$ is invertible and $P'_i=B(t_i)P_i$ for every $i$;
\item $f=\cL_g(r_1)$, for the first row $r_1$ of $B$, is an isogeny
      $\phi\to\phi'$ of $\tau$-degree at most $2L+1$, and
      $\cL_g(rB)=\cL_{g'}(r)f$ for every polynomial row $r$;
\item if $\det B\in\Fq^\times$, then $B=\diag(\xi,\xi^q)$ with
      $\xi^{q^2-1}=1$;
\item if $B$ is a scalar matrix, then $(g,P)=(g',P')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Divide $B$ by the greatest common divisor of its entries and
continue to denote the result by $B$.  Let $S$ be the indices
where this divisor does not vanish at $t_i$.  Since each root
occurs twice, $\#S\ge2n-2L$, and the relation holds on $S$.
If $\det B=0$, choose a nonzero polynomial entry
$\beta=B_{ab}$ and put $u=B_{\bullet b}$, $w=B_{a\bullet}$.
The vanishing of the two-row minors gives $\beta B=uw$ over
$\kbar[t]$.  Both $u$ and $w$ are nonzero and have degree at
most $L$.  Hence for every $i\in S$,
\[
 (P'_i\wedge u(t_i))\,w(t_i)P_i=0 ,
\]
including when $\beta(t_i)=0$, where we use any representatives.
One of the nonzero linear forms $X'\mapsto X'\wedge u(t)$ and
$X\mapsto w(t)X$ therefore vanishes on at least $n-L$ indices.
For $n>2L$ this exceeds $n/2$, contrary to
Lemma~\ref{lem:nondeg} with $b_0=1$ and $\delta=1/4$ for $n$
large enough.  Thus $B$ is generically invertible.

For $i\in S$ with $i-1\in S$, raise the relation at $i-1$ to
the $q$-th power and use \eqref{eq:packet} for both systems.
Together with the relation at $i$ this gives the vanishing at
$(t_i,P_i)$ of the quadratic form
\[
 X\longmapsto(A_{g'}BX)\wedge((\sigma B)A_gX).
\]
Indeed the two columns are multiples of $A_{g'}(t_i)P'_i$,
possibly zero.  There are at least $2n-4L$ such indices.
The $t$-degree is at most $2L+2$, so the form vanishes identically
by Lemma~\ref{lem:nondeg} with $b_0=2$, degree bound $2L+2$
and $\delta=1/4$, taking also $n>4L$.  Thus
$(\sigma B)A_g=c(t)A_{g'}B$ with
$c\in\kbar(t)^\times$.  At a point $t\ne\theta$ both $A$-matrices are
invertible, and the primitivity of $B$ and $\sigma B$ shows that $c$ has no
zero or pole there.  So the divisor of $c$ on the $t$-line is supported on
$\{\theta,\infty\}$.  Taking determinants, $c^2=\sigma(\det B)/\det B$,
which has order zero at infinity; as the divisor has degree zero, $c$ is a
nonzero constant.  Replacing $B$ by
$\xi B$ with $\xi^{q-1}=c^{-1}$ gives the first part of (a), and the second
follows by taking determinants: $\sigma(\det B)=\det B$.

(b) A root of $\det B$ at some $t_i$ would make $\lambda$ divide $\det B$,
which has degree at most $2L<n$.  From $(\sigma B)(t_{i+1})=B(t_i)^{[q]}$,
the identity (a) at $t_{i+1}$ and the invertibility of $A_{g'}(t_{i+1})$,
the equality $P'_i=B(t_i)P_i$ at one index implies it at the next; and it
holds at some index because $n$ exceeds the number of excluded indices.

(c) The rows of (a) read $r_2=(\sigma r_1)A_g$ and $(\sigma
r_2)A_g=(t-\theta)r_1-g'r_2$.  By \eqref{eq:Lident} the first gives
$\cL_g(r_2)=\tau f$, and the second gives $\tau^2f=f\phi_T-\theta f-g'\tau
f$, that is $f\phi_T=\phi'_Tf$.  Here $f\ne0$ since $\cL_g$ is injective.
The composition identity follows by checking it on the rows $t^j(1,0)$ and
$t^j(0,1)$, using $f\phi_{T^j}=\phi'_{T^j}f$.

(d) If $\det B\in\Fq^\times$, then $B^{-1}$ is polynomial and
$(\sigma B^{-1})A_{g'}=A_gB^{-1}$, so (c) applied to $B^{-1}$ gives an
isogeny $f'$ with $\cL_{g'}(rB^{-1})=\cL_g(r)f'$.  Taking $r=r_1$ yields
$1=ff'$, so $f=\xi$ is a constant; then $\xi\phi_T=\phi'_T\xi$ forces
$\xi^{q^2-1}=1$, $r_1=(\xi,0)$ and $r_2=(\sigma r_1)A_g=(0,\xi^q)$.

(e) A primitive scalar matrix is a nonzero constant $\beta$, and
$\beta^qA_g=\beta A_{g'}$ forces $\beta^{q-1}=1$ and $g=g'$; then $P'=P$ by
(b).
\end{proof}

\subsection{Detectors}

From here to the end of the section, $K=\Fq(u)$ is a field as in
Section~\ref{sec:packets}, with $u=\theta^{1/p^j}$, and places,
valuations, heights and weighted sums refer to a finite extension $E$ of
$K$ containing $\mathbb{F}$ and all coefficients and packet coordinates
under consideration.  Normalized valuations, primitive representatives and
weighted sums are unchanged when $E$ is enlarged
(Section~\ref{sec:packets}), so nothing below depends on the choice
of~$E$.

Fix one of the following monomial types: homogeneous of degree one or two
in $(X,Y)$, or bihomogeneous of bidegree $(1,1)$ in $(X,Y;X',Y')$; and a
bound $L'$ on the degree in $t$.  Let $r_0\le4(L'+1)$ be the number of
monomials, and suppose the evaluation matrix of these monomials at the
points $(t_i,P_i)$ (respectively $(t_i,P_i,P'_i)$), $i\in\mathbb{Z}/2n$, has
rank $r_0$.  At a place $v$, evaluate at primitive representatives and let
$\delta_v$ be the minimum valuation of the $r_0\times r_0$ minors.

\begin{lemma}
\label{lem:detector}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\delta_v\ge0$.
\item If a polynomial of the given type whose coefficient vector has
      minimum valuation zero has all its values at the
      primitive representatives of valuation at least $a_0$, then
      $\delta_v\ge a_0$.
\item $\tsum_v\delta_v\le C_q(L'+1)(H+H'+h_\theta)$, where $H'=h(g')$ is
      omitted for the single-packet types and $C_q$ depends only on $q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The entries are integral.  (b) Complete the coefficient vector to a
unimodular matrix $U$ over the valuation ring; the minors of the evaluation
matrix $\mathbf{M}$ are those of $\mathbf{M}U$ up to the unit $\det U$, and
$\mathbf{M}U$ has one column of valuation $\ge a_0$ and integral other
columns.  (c) Choose global representatives $p_i$ and, when
needed, $p'_i$.  Fix a nonzero maximal minor $\Delta_0$ of the
resulting matrix and let $I$ be its row indices.  For each
$v$, passing to primitive representatives changes the valuation
of the determinant by $\sum_{i\in I}a_{i,v}$, where
\[
 a_{i,v}=
 \begin{cases}
 -d\,\nu(p_i) & \text{in degree }d=1,2,\\
 -\nu(p_i)-\nu(p'_i) & \text{in bidegree }(1,1).
 \end{cases}
\]
Indeed each row scales by the corresponding homogeneous or
bihomogeneous factor.  Thus
$\delta_v\le v(\Delta_0)+\sum_{i\in I}a_{i,v}$.
The first term sums to zero by the product formula, and
$\tsum_v a_{i,v}$ is $d\,h(P_i)$ or $h(P_i)+h(P'_i)$,
respectively.  Apply Lemma~\ref{lem:plateau} to each height and
use $\#I=r_0\le4(L'+1)$.
\end{proof}

\subsection{The pair detector}

For two packet systems put $c_v(P,P')=\min_i\dist_v(P_i,P'_i)$, and write
$m=m_v$, $m'=m'_v=\max(0,-v(g'))$, $e=e_v$.  Recall $\nuG(t-\theta)=-e$ and
$A_g^{-1}=\left(\begin{smallmatrix}g/(t-\theta)&1/(t-\theta)\\1&0
\end{smallmatrix}\right)$.  Hence
\begin{equation}\label{eq:Mbound}
  \nuG\bigl(M_\ell(g)\bigr),\ \nuG\bigl(M_\ell(g)^{-1}\bigr)
  \ge-\qb\ell\,(m+e),
\end{equation}
and if $m>e$ the right side may be replaced by $-\qb\ell m$.

\begin{proposition}
\label{prop:pair}
Let $\ell\ge1$.  There is $n_3=n_3(q,\ell)$ such that for $n>n_3$ and any
two distinct packet systems $(g,P)\ne(g',P')$ defined over a common finite
extension $E$ of $K$ there are numbers $b_v\ge0$, for the places $v$ of
$E$, with
\begin{gather}
  c_v(P,P')\le C_q(m+m'+e)+b_v\quad\text{for every place }v,
  \label{eq:pair}\\
  \wsum_vb_v\le C_q\frac{\ell+1}{q^\ell}(H+H'+h_\theta)
     +\frac{4\ell h_\theta}{q-1},\label{eq:pairsum}
\end{gather}
where $C_q$ depends only on $q$, not on $\ell$.
\end{proposition}

\begin{proof}
Take $n>n_2(q,2\ell)$ and so large that Lemma~\ref{lem:nondeg} applies with
$b_0=2$, $L=4\ell$ and every $\delta>0$ needed below.

\emph{Independent case.}  Suppose the bidegree-$(1,1)$ monomials of
$t$-degree $\le2\ell$ have independent evaluations.  Put
$M=M_\ell(g)$, $M'=M_\ell(g')$ and $Q_\ell(X,X')=(MX)\wedge(M'X')$, of
$t$-degree at most $2\ell$.  At $t_i$, $M(t_i)p_i=\zeta_i\hat p$ with $\hat
p$ a primitive representative of $P_{i-\ell}^{[q^\ell]}$ and
$v(\zeta_i)\ge-\qb\ell(m+e)$, and similarly for $P'$; contact is
multiplied by $q^\ell$ under the $q^\ell$-th power.  Hence
$v(Q_\ell(t_i;p_i,p'_i))\ge q^\ell c_v-\qb\ell(m+m'+2e)$.  Substituting
$M^{-1},M'^{-1}$ in $Q_\ell$ gives $X\wedge X'$, of coefficient minimum
zero, so $\nuG(Q_\ell)\le\qb\ell(m+m'+2e)$ by \eqref{eq:Mbound}.
Lemma~\ref{lem:detector}(b) gives
$q^\ell c_v\le2\qb\ell(m+m'+2e)+\delta_v$; since $\qb\ell\le q^\ell/(q-1)$
this is \eqref{eq:pair} with $b_v=\delta_v/q^\ell$, and
Lemma~\ref{lem:detector}(c) with $L'=2\ell$ gives \eqref{eq:pairsum}.

\emph{Dependent case.}  Otherwise Lemma~\ref{lem:isogeny} with $L=2\ell$
gives $B$.  Put $f_B(X)=X\wedge B(t)X=B_{21}X^2+(B_{22}-B_{11})XY-B_{12}Y^2$,
which is nonzero by Lemma~\ref{lem:isogeny}(e), and let
$\alpha_B=\nuG(B)$, $\gamma_B=\nuG(f_B)\ge\alpha_B$.  We claim
\begin{equation}\label{eq:loss}
  0\le\gamma_B-\alpha_B\le\frac{m'+\max(m,e)}{q-1}+\kappa_v,
\end{equation}
where $\kappa_v\ge0$ and $\tsum_v\kappa_v\le4\ell h_\theta/(q-1)$.

First, if $\gamma_B>\alpha_B$, then the off-diagonal entries have
valuation $>\alpha_B$ and the diagonal entries agree to valuation
$>\alpha_B$, so both have valuation $\alpha_B$; then $\nuG(\det B)=2\alpha_B$,
and since $\det B\in\Fq[t]\setminus\{0\}$ has $\nuG(\det B)=0$, we get
$\alpha_B=0$.  So either $\gamma_B=\alpha_B$, or $\alpha_B=0<\gamma_B$.

If $\det B$ is constant, Lemma~\ref{lem:isogeny}(d) gives $B=\diag(\xi,
\xi^q)$ with $\xi^q\ne\xi$, so $\alpha_B=\gamma_B=0$; put $\kappa_v=0$.
Otherwise let $\beta\in\Fbar$ be a root of $\det B$, with conjugates
$\beta_j=\beta^{q^j}$ and minimal polynomial $\mu_\beta$ over $\Fq$, of
degree at most $4\ell$.  The matrix $B(\beta_j)$ is nonzero and singular;
let $\alpha_j$ be the minimum valuation of its entries.  Its off-diagonal
entries and the difference of its diagonal entries have valuation at least
$\gamma_B$; if $\alpha_j<\gamma_B$ the diagonal entries would both have
valuation $\alpha_j$ and $B(\beta_j)$ would be invertible.  So
$\gamma_B\le\alpha_j$ for all $j$.  Evaluating (a) of
Lemma~\ref{lem:isogeny} at $\beta_j\ne\theta$,
$B(\beta_j)=A_{g'}(\beta_j)^{-1}B(\beta_{j-1})^{[q]}A_g(\beta_j)$, whose
outer factors have entries of valuation at least
$-m'-v^+(\theta-\beta_j)$ and $-\max(m,e)$, where $v^+=\max(0,v)$.  So
$q\alpha_{j-1}\le\alpha_j+m'+\max(m,e)+v^+(\theta-\beta_j)$, and at an
index $j-1$ where $\alpha_{j-1}$ is maximal,
$(q-1)\gamma_B\le(q-1)\max_j\alpha_j\le m'+\max(m,e)+\max_jv^+(\theta-\beta_j)$.
Put $\kappa_v=v^+(\mu_\beta(\theta))/(q-1)$; since the $v(\theta-\beta_j)$
are all $\ge0$ or all $<0$, $\max_jv^+(\theta-\beta_j)\le(q-1)\kappa_v$, and
$\tsum_v\kappa_v=h(\mu_\beta(\theta))/(q-1)\le4\ell h_\theta/(q-1)$.  With
the dichotomy above this proves \eqref{eq:loss}.

Now let $p_i,p'_i$ be primitive representatives.  By
Lemma~\ref{lem:isogeny}(b), $B(t_i)p_i=\eta_ip'_i$ with
$v(\eta_i)\ge\alpha_B$, so $v(f_B(t_i,p_i))\ge\alpha_B+c_v$.  Let
$F_\ell(X)=f_B^{\sigma^\ell}(M_\ell(g)X)$, a nonzero quadratic form of
$t$-degree at most $4\ell$.  As before,
$v(F_\ell(t_i,p_i))\ge q^\ell(\alpha_B+c_v)-2\qb\ell(m+e)$, and substituting
$M_\ell(g)^{-1}$ gives $\nuG(F_\ell)\le q^\ell\gamma_B+2\qb\ell(m+e)$.  The
quadratic detector of $t$-degree $4\ell$ for $P$ (full rank by
Lemma~\ref{lem:nondeg}) gives $\delta_v\ge
q^\ell(c_v-(\gamma_B-\alpha_B))-4\qb\ell(m+e)$, so by \eqref{eq:loss}
\[
  c_v\le C_q(m+m'+e)+\kappa_v+\delta_v/q^\ell .
\]
Put $b_v=\kappa_v+\delta_v/q^\ell$ and use Lemma~\ref{lem:detector}(c).
\end{proof}

\subsection{Matched poles}

\begin{proposition}
\label{prop:matched}
In Proposition~\ref{prop:pair}, at every place $v$ with
$m_v=m'_v=m>e_v$,
\begin{equation}\label{eq:matched}
  \min\{v(g-g'),\ c_v(P,P')\}\le\Pi(m)+b_v,\qquad\Pi(m)=\frac{2m}{q-1},
\end{equation}
with the same $b_v$ (and $v(0)=\infty$).
\end{proposition}

\begin{proof}
\emph{Independent case.}  The coefficient matrix of $Q_\ell$ is
$M^{\mathsf T}J_0M'$ with $J_0=\left(\begin{smallmatrix}0&1\\-1&0
\end{smallmatrix}\right)$, whose determinant has Gauss valuation
$\nuG(\det M)+\nuG(\det M')=-2\qb\ell e$.  Since $\nuG(\det X)\ge2\nuG(X)$
for a $2\times2$ matrix $X$, $\nuG(Q_\ell)\le-\qb\ell e$.  As $m>e$, the
evaluations satisfy $v(Q_\ell(t_i;p_i,p'_i))\ge q^\ell c_v-2\qb\ell m$, so
$q^\ell c_v\le2\qb\ell m-\qb\ell e+\delta_v$ and $c_v\le\Pi(m)+\delta_v/
q^\ell$.

\emph{Dependent case.}  By \eqref{eq:loss}, $\gamma_B-\alpha_B\le\Pi(m)+
\kappa_v$.  Put $\fd=v(g-g')$.  If $\fd\le\Pi(m)+\kappa_v$ we are done, so
assume $\fd>\Pi(m)+\kappa_v$.  Let $R_j=M_j(g)^{-1}M_j(g')$.  A direct
computation, from the formula for $A_g^{-1}$ recalled before \eqref{eq:Mbound} and from
$M_{j+1}(g)=(\sigma^jA_g)M_j(g)$, gives
\[
  A_g^{-1}A_{g'}-1=\frac{g-g'}{t-\theta}
  \begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
  R_{j+1}-R_j=M_j(g)^{-1}\,\sigma^j\bigl(A_g^{-1}A_{g'}-1\bigr)\,M_j(g'),
\]
so, with $2\qb jm=\Pi(m)(q^j-1)$,
$\nuG(R_{j+1}-R_j)\ge q^j(\fd+e)-2\qb jm\ge\Pi(m)+q^j(\fd-\Pi(m))\ge\fd$.
Hence $\nuG(R_\ell-1)\ge\fd$.  Put $C_\ell=R_\ell B$; since $X\mapsto f_X$ is
linear, $\nuG(f_{C_\ell}-f_B)\ge\nuG((R_\ell-1)B)\ge\fd+\alpha_B>\gamma_B$,
so $\nuG(f_{C_\ell})=\gamma_B$.  Iterating (a) of Lemma~\ref{lem:isogeny}
gives $(\sigma^\ell B)M_\ell(g)=M_\ell(g')B$, hence
\[
  F_\ell(X)=(MX)\wedge(M'BX)=(MX)\wedge(MR_\ell BX)=\det M\cdot
  f_{C_\ell}(X),
\]
and $\nuG(F_\ell)=-\qb\ell e+\gamma_B$.  On the other hand
$F_\ell(t_i,p_i)=\eta_i\,(M(t_i)p_i)\wedge(M'(t_i)p'_i)$ has valuation at
least $\alpha_B-2\qb\ell m+q^\ell c_v$.  The quadratic detector gives
$q^\ell c_v\le2\qb\ell m-\qb\ell e+(\gamma_B-\alpha_B)+\delta_v\le
q^\ell\Pi(m)+\kappa_v+\delta_v$, so $c_v\le\Pi(m)+b_v$.
\end{proof}

\subsection{Places of type M}

\begin{lemma}
\label{lem:typeM}
Let $\ell\ge1$ and $n>n_1(q,1,\ell,1)$.  For every packet system,
\[
  \wsum_{v\ \text{of type M}}m_v\le C_q\frac{\ell+1}{\qb\ell}(H+h_\theta).
\]
\end{lemma}

\begin{proof}
At a place of type M, $p_i=(1,Z_i)$ is a primitive representative with
$v(Z_i)\ge m-e>0$, and $A_g(t_i)p_i=Z_i(1,Z_{i-1}^q)$, so
$M_\ell(g)(t_i)p_i=\bigl(\prod_{j<\ell}Z_{i-j}^{q^j}\bigr)(1,Z_{i-\ell}^{q^\ell})$,
whose second coordinate has valuation at least $\qb\ell(m-e)$.  In each
factor $\sigma^jA_g$ the lower right entry, of valuation $-q^jm$, is the
unique entry of least Gauss valuation, since $m>e$; so the lower right entry
of $M_\ell(g)$ has Gauss valuation exactly $-\qb\ell m$ and the second row
of $M_\ell(g)$ has Gauss valuation $-\qb\ell m$.  Normalizing this row, a
linear form of $t$-degree at most $\ell$, its values at the $p_i$ have
valuation at least $\qb\ell(2m-e)\ge\qb\ell m$, so the linear detector
(full rank by Lemma~\ref{lem:nondeg}) has $\delta_v\ge\qb\ell m$.  Sum over
the places of type M and apply Lemma~\ref{lem:detector}(c).
\end{proof}

\section{The different of the reduced field}
\label{sec:different}

In this section $\mathcal{W}\subset V^{(0)}$ is a line stable under $G_{F_1}$ with
$k(g)\subseteq F_1$, $[F_1:k]\le D_0$; $F$ is the field of
Lemma~\ref{lem:reduced}, $K=\Fq(u)$ is as in Section~\ref{sec:packets}, and
$\Omega$ is a finite Galois extension of $K$ containing $\mathbb{F}$ and all
$K$-conjugates of $F$.  Put
\[
  \cD_F=\frac{\deg_{\Fq}\fD_{F/K}}{[F:K]},
\]
where $\fD_{F/K}$ is the different.  For a $K$-embedding $\iota\ne\iota_0$
of $F$ into $\Omega$ and a place $v$ of $\Omega$, let $c_{\iota,v}$ be the
contact \eqref{eq:contact} if $\iota_0$ and $\iota$ induce the same place
of $F$ and the same residue embedding at $v$, and $c_{\iota,v}=0$
otherwise.

\begin{lemma}
\label{lem:different}
$\displaystyle\cD_F=\sum_{\iota\ne\iota_0}\ \wsum_vc_{\iota,v}$, the outer
sum having at most $D_0-1$ terms.
\end{lemma}

\begin{proof}
Let $v$ be a place of $\Omega$, $w$ the place of $F$ below it (through
$\iota_0$), $v_0$ the place of $K$ below $w$, and $F_w^0$ the maximal
unramified subextension of $F_w/K_{v_0}$, generated by the constants of
$F_w$.  The $K$-embeddings $\iota$ of $F$ into $\Omega$ with
$\iota^{-1}(v)=w$ correspond to the $K_{v_0}$-embeddings of $F_w$ into
$\Omega_v$, and those with the same residue embedding to the
$F_w^0$-embeddings.  The extension $F_w/F_w^0$ is totally ramified, and its
ring of integers is generated by a uniformizer $\varpi$ of $F$ at $w$, since
in an expansion in the basis $1,\varpi,\dots,\varpi^{e(w|v_0)-1}$ the
summands have distinct valuations modulo the value group of $F_w^0$.  By
the derivative formula for the local different \cite[Ch.~III, \S6,
Cor.~2 to Prop.~11 and Prop.~12]{Ser79},
\[
  \frac{\ord_w\fD_{F/K}}{e(w|v_0)}=v(f'(\varpi))
  =\sum_{\iota}v(\varpi-\iota\varpi)=\sum_{\iota\ne\iota_0}c_{\iota,v},
\]
where $f$ is the minimal polynomial of $\varpi$ over $F_w^0$, the middle sum
runs over the $F_w^0$-embeddings other than $\iota_0$, and the last equality
is Lemma~\ref{lem:contact}.  The places $v$ of $\Omega$ above $w$ have
total weight $e(w|v_0)[\kappa(w):\Fq]/[F:K]$, and summing over $w$ gives
$\sum_w\ord_w(\fD_{F/K})\deg w/[F:K]=\cD_F$.
\end{proof}

\begin{proposition}
\label{prop:different}
For every $\varepsilon>0$ there are $N_\varepsilon$ and $C_\varepsilon$,
depending only on $q$, $D_0$ and $\varepsilon$, such that if
$n>N_\varepsilon$ then $\cD_F\le\varepsilon H+C_\varepsilon$.
\end{proposition}

\begin{proof}
Fix $\iota\ne\iota_0$ and let $(g',P')=(\iota g,P^\iota)$ be the packet
system of Lemma~\ref{lem:reduced}(iii); it is distinct from $(g,P)$, and
$h(g')=H$.  Only places $v$ with $c=c_{\iota,v}>0$ contribute.  At such a
place Lemma~\ref{lem:contact} gives $m_v=m'_v=m$, the same type for both
systems when $m>2e$, and $c_v(P,P')\ge c$.  Let $\eta>0$, let $J\ge J_0(q,\eta)$
and $M_*=M(q,\eta,J)$ be as in Corollary~\ref{cor:amplify}, let $\ell\ge1$,
and let $n$ be larger than $J+1$, $n_3(q,\ell)$ and $n_1(q,1,\ell,1)$.  Let
$b_v$ be as in Proposition~\ref{prop:pair} for the pair $(g,P),(g',P')$,
and write $\omega$ for the generator of the value group of $F$ at the
place below $v$, so $c=c_0+\omega$.  We sort the places into four classes.

\emph{(i) $m\le M_*e$.}  By \eqref{eq:pair}, $c\le C_q(2M_*+1)e+b_v$.

\emph{(ii) Type M with $m>M_*e$.}  By \eqref{eq:pair}, $c\le
C_q(2m+e)+b_v$.

\emph{(iii) Type N with $m>M_*e$ and $c_0\le\eta m$.}  Then $c\le\eta
m+\omega$.

\emph{(iv) Type N with $m>M_*e$ and $c_0>\eta m$.}  By
Corollary~\ref{cor:amplify}, $\min\{v(g-g'),c_v(P,P')\}\ge\Pi(m)+c_0-\eta
m$, and by Proposition~\ref{prop:matched} (note $m>e$) this minimum is at
most $\Pi(m)+b_v$.  Hence $c\le\omega+\eta m+b_v$.

At the finite places of classes (iii) and (iv), $\omega\le m/q^{J+1}$ by
Corollary~\ref{cor:divis}; at the places above $\infty_K$, $\omega\le1$,
and these places have total weight one.  Summing, and using
$\tsum e_v=h_\theta\le D_0$, Lemma~\ref{lem:typeM} and \eqref{eq:pairsum}
with $H'=H$,
\[
  \wsum_vc_{\iota,v}\le\Bigl(\eta+q^{-J-1}
  +C_q\frac{\ell+1}{\qb\ell}+C_q\frac{\ell+1}{q^\ell}\Bigr)H
  +C(q,D_0,\eta,J,\ell),
\]
where $C_q$ depends only on $q$.  The factor $2M_*+1$ of
case~(i) multiplies only $\tsum_v e_v=h_\theta\le D_0$, so
its dependence on $J$ enters the additive term alone.
Choose $\eta<\varepsilon/(4D_0)$, then
$J\ge J_0(q,\eta)$ with $q^{-J-1}<\varepsilon/(4D_0)$, then
$M_*=M(q,\eta,J)$, and finally $\ell$ so that the last two coefficients
sum to less than $\varepsilon/(2D_0)$; the coefficients $C_q$ of $H$ do not
depend on $\eta$, $J$, $M_*$ or $\ell$.  Every threshold on $n$
depends only on $q,D_0,\varepsilon$.  Summing over the at most $D_0-1$
embeddings and applying Lemma~\ref{lem:different} proves the claim.
\end{proof}

\section{Proof of Theorem~\ref{thm:C}}
\label{sec:thmC}

Let $F_1$ be the field called $F$ in Theorem~\ref{thm:C}, let
$\mathcal{W}\subset\phi[\lambda]\otimes_{A/\lambda}\mathbb{F}=V^{(0)}$ be a
$G_{F_1}$-stable line, let $F$ be the reduced field of
Lemma~\ref{lem:reduced}, and $K=\Fq(u)$.  We first show that $H=h(g)$ is
bounded in terms of $q$ and $D_0$ once $n$ is large.

Let $\kappa=F\cap\Fbar$, $r=[\kappa:\Fq]$ and $K_c=\kappa(u)$.
The constant extension $K_c/K$ has degree $r$ and is unramified
everywhere \cite[Props.~8.1 and~8.5]{Ros02}.  Its different is
trivial \cite[Thm.~7.12]{Ros02}, so transitivity of the different
at each place \cite[Ch.~III, \S4, Prop.~8]{Ser79} gives
$\fD_{F/K}=\fD_{F/K_c}$.  By Section~\ref{sec:packets}, $F/K$ is
separable.  Thus $F/K_c$ is separable and both fields have full
constant field $\kappa$.  For a nonzero differential $\omega_1$ of
$F$ over $\kappa$, Riemann--Hurwitz \cite[Thm.~7.16]{Ros02} gives
\[
 \deg_{\Fq}\divv(\omega_1)
 =r\bigl(-2[F:K_c]+\deg_\kappa\fD_{F/K_c}\bigr)
 =-2[F:K]+\deg_{\Fq}\fD_{F/K}.
\]
Indeed $K_c$ has genus zero and each residue degree over $\Fq$
is $r$ times the residue degree over $\kappa$.  Hence
\begin{equation}\label{eq:RH}
 \frac{\deg_{\Fq}\divv(\omega_1)}{[F:K]}
 =\wsum_w\frac{\ord_w(\omega_1)}{e(w|v_0)}
 =\cD_F-2 .
\end{equation}
Here $w$ runs over the places of $F$ and $v_0$ lies below $w$ in $K$.

For local calculations choose a place above $w$ in $F\mathbb F$.
This extends the constants from $\kappa$ to $\kappa\mathbb F$,
so it is unramified by the same constant extension result.
A uniformizer $\varpi$ at $w$ remains a
uniformizer, and in $\omega_1=f\,d\varpi$ the integer order
$\ord_w(f)$ is unchanged.  We use $\ord_w$ also at the chosen
place and take $d$ over $\mathbb F$ there.  The finite constant
fields are perfect, so this differential kills $\kappa\mathbb F$
and agrees on $F$ with the differential just used.
Laurent expansion gives $\ord_w(dx)\ge\ord_w(x)-1$ for $x\ne0$,
and $dx$ is regular if $x$ is regular.  Put $m_w=-\ord_w(g)$
at poles of $g$ and $e_w=-\ord_w(\theta)\ge0$ above $\infty_K$.

At a place of type N put $w_i=1/Z_i$, so $v(w_i)=m/q$ and
$Z_{i-1}^q=(t_i-\theta)w_i-g$.  Since $d$ kills $q$-th powers and
constants,
\begin{equation}\label{eq:dg}
  dg=(t_i-\theta)\,dw_i-w_i\,d\theta .
\end{equation}

\emph{Case $dg\ne0$.}  At a finite place of type N, $\theta$ is regular,
so \eqref{eq:dg} gives $\ord_w(dg)\ge m_w/q-1$; by
Corollary~\ref{cor:divis} with $J=1$, $q^2\mid m_w$, so $m_w/q-1\ge
m_w/(2q)$.  At a place of type N above $\infty_K$ the bound is
$m_w/q-1-e_w$.  At a place of type M, $\ord_w(dg)\ge-m_w-1\ge-2m_w$.  At the
remaining poles of $g$, which lie above $\infty_K$ and have $m\le2e$,
$\ord_w(dg)\ge-m_w-1\ge-2e_w-1$; at the remaining places $\ord_w(dg)\ge0$ if
$w$ is finite and $\ge-1$ otherwise.  The places above $\infty_K$ have
total weight one and $e=h_\theta\le D_0$ there, so by \eqref{eq:RH}
\begin{equation}\label{eq:dgbound}
  \cD_F-2\ge\frac{H}{2q}-C_q\wsum_{v\ \text{of type M}}m_v-C(q,D_0).
\end{equation}

\emph{Case $dg=0$.}  If also $d\theta=0$, then $k(g)\subseteq F^p$.
Indeed put $E=F\mathbb F$.  We have $[E:E^p]=p$ by the degree
calculation in Section~\ref{sec:packets}.  If $y\in E\setminus E^p$,
then $E=E^p(y)\cong E^p[X]/(X^p-y^p)$, with $X$ mapping to $y$.
Formal differentiation in $X$ preserves the defining ideal, hence
induces a derivation sending $y$ to $1$ and killing
$\mathbb F\subseteq E^p$.  Thus $dy\ne0$, while every $p$-th
power has zero differential.  Also $E^p\cap F=F^p$, since $E/F$
is a separable extension of constants and any $z\in E$ with
$z^p\in F$ is purely inseparable over $F$.  Applying this to
$g,\theta$ and using $\Fq\subseteq F^p$ gives the inclusion.
So $F/F^p$ would be separable, since $F/k(g)$ is (Lemma~\ref{lem:reduced}); but
$F/F^p$ is purely inseparable of degree $p$.  So $d\theta\ne0$, $\theta\notin
F^p$, $u=\theta$ and $K=k$.  At a place of type N, \eqref{eq:dg} gives
$dw_i/w_i=d\theta/(t_i-\theta)$.  Choose $i,j$ with $t_i\ne t_j$.
Subtracting \eqref{eq:affine} at $i+1$ and $j+1$ gives
$v(Z_i-Z_j)\ge m/q^2-e/q$, hence $x=w_i/w_j-1$ has
$v(x)\ge m/q+m/q^2-e/q>0$, and
\[
  \frac{dx}{1+x}=\frac{t_j-t_i}{(t_i-\theta)(t_j-\theta)}\,d\theta .
\]
At a finite place of type N the factors $t_i-\theta$, $t_j-\theta$ are
regular and $t_j-t_i$ is a nonzero constant, so $\ord_w(d\theta)\ge
\ord_w(dx)\ge\ord_w(x)-1\ge m_w/q+m_w/q^2-1\ge m_w/(2q)$, the last
inequality because $q^2\mid m_w$ (Corollary~\ref{cor:divis} with $J=1$), so
that $m_w/q^2\ge1$.  Above $\infty_K$ the loss is at most
$(2+1/q)e_w+1$.  Elsewhere $d\theta$ is regular at finite places and has
order at least $-e_w-1$ above $\infty_K$.  Since $\tsum_vm_v\le
\tsum_{\rm N}m_v+\tsum_{\rm M}m_v+2h_\theta$, \eqref{eq:RH} gives again
\eqref{eq:dgbound}, with possibly another constant.

In both cases choose $\ell$ in Lemma~\ref{lem:typeM} so that
$C_qC'_q(\ell+1)/\qb\ell<1/(8q)$, where $C'_q$ is the constant there, and
apply Proposition~\ref{prop:different} with $\varepsilon=1/(8q)$.  Then
\eqref{eq:dgbound} gives $H/(2q)-H/(8q)-H/(8q)\le C(q,D_0)$, so
\begin{equation}\label{eq:Hbound}
  h(g)\le C_1(q,D_0)\qquad\text{for }n>N_1(q,D_0).
\end{equation}

\emph{Finiteness.}  There are at most $\log_pD_0+1$ fields $K=\Fq(u)$ with
$u=\theta^{1/p^j}$, $p^j\le D_0$.  Over each, an element of degree at most
$D_0$ and height at most $C_1$ has a monic minimal polynomial whose
coefficients, elementary symmetric in at most $D_0$ conjugates counted with
multiplicity, have height at most $D_0C_1$, hence are rational functions in
$u$ of bounded degree; there are finitely many.  So $g$ lies in a finite set
$G_0(q,D_0)\subset\kbar$ that depends only on $q$ and $D_0$.

\emph{Conclusion.}  For each $g\in G_0(q,D_0)$ with $\End_{\kbar}(\phi)=A$,
Fact~\ref{fact:PR} and the consequence stated after it give $N_g$ such that $\bar\rho_{\phi,\lambda}(G_{k(g)})=
\GL_2(A/\lambda)$ for $\deg\lambda>N_g$.  For $F_1\supseteq k(g)$ with
$[F_1:k]\le D_0$ the image of $G_{F_1}$ then has index at most $D_0$, and
so does its intersection with $\SL_2(A/\lambda)$ in $\SL_2(A/\lambda)$.  The
orbit of any line of $\PP^1(\mathbb{F}_{Q^2})$ under $\SL_2(\FQ)$ has at
least $Q$ elements (use the upper unipotents if the line is not $[1:0]$,
and the lower ones otherwise), so a subgroup of index at most $D_0<Q$ fixes
no line.  For clarity write $\phi^{(g)}_T=\theta+g\tau+\tau^2$.
Theorem~\ref{thm:C} follows with the integer
\pushQED{\qed}
\[
 N_0=\left\lceil\max\left(
 \{N_1,\log_q D_0\}\cup
 \{N_g:g\in G_0(q,D_0),\ \End_{\kbar}(\phi^{(g)})=A\}
 \right)\right\rceil .\qedhere
\]
\popQED

\section{Large residual image}
\label{sec:large}

Fix $D\ge1$ and put $D_1=(q^2-1)D$.  In Sections~\ref{sec:large}
to~\ref{sec:small}, $\phi_T=\theta+g\tau+\tau^2$ is a normalized module
over a finite extension $L/k$ with $[L:k]\le D_1$ and $\End_{\overline
L}(\phi)=A$.  All thresholds depend only on $q$ and $D$.

\subsection{The local model at the moving prime}

Let $\lambda$ be a prime of degree $n$, $Q=q^n$, and $w$ a place of $L$
above $\lambda$.  If $g$ is integral at $w$ put $\xi=1$; otherwise let
$\xi^{q-1}=g^{-1}$.  Let $K'=L_w(\xi)$, let $v$ be the normalized integer
valuation of $K'$, and put $\phi'=\xi^{-1}\phi\,\xi$, so
$\phi'_T=\theta+g_1\tau+g_2\tau^2$ with $g_1=g\xi^{q-1}$, $g_2=\xi^{q^2-1}$
integral and $\min(v(g_1),v(g_2))=0$.  The torsion of $\phi'$ is that of
$\phi$ multiplied by $\xi^{-1}$, compatibly with $G_{K'}\subseteq G_L$, so
$\bar\rho_{\phi',\fa}(G_{K'})$ is conjugate to a subgroup of
$\bar\rho_{\phi,\fa}(G_L)$.  Put
\[
  E=v(\lambda(\theta))=e(K'/k_\lambda)\le(q^2-1)D_1 .
\]
Reduction rank one ($v(g_2)>0$) is \emph{bad stable reduction}; $g_2$ a
unit is good reduction.

\begin{lemma}
\label{lem:localmodel}
Let $U\subset\phi'[\lambda]$ be the set of points of positive valuation.
There is $\fh\in\{1,2\}$, with $\fh=1$ in bad stable reduction, such that
$\#U=Q^\fh$ and the valuations of the nonzero points of $U$ sum to $E$.
For every $r>0$ the set $\{x\in U:v(x)\ge r\}$ is an $A/\lambda$-subspace,
and a residue class $c\in A/\lambda$ acts on the leading residue of a point
of $U$ by multiplication by $c(\bar\theta)$.
\end{lemma}

\begin{proof}
The reduction $\bar\phi'$ has characteristic $\lambda$, so the lowest term
of $\bar\phi'_\lambda$ is $c\tau^s$ with $s>0$; comparing lowest terms in
$\bar\phi'_\lambda\bar\phi'_T=\bar\phi'_T\bar\phi'_\lambda$ gives
$\bar\theta^{q^s}=\bar\theta$, and $\bar\theta$ has degree $n$ over $\Fq$,
so $n\mid s$; and $s\le n\cdot\operatorname{rank}\bar\phi'$.  So $s=n\fh$.
The coefficients of $\phi'_\lambda(X)$ below degree $Q^\fh$
have positive valuation and that of $X^{Q^\fh}$ is a unit.
The Newton polygon of $\phi'_\lambda(X)/X$ therefore gives
$Q^\fh-1$ roots of positive valuation whose valuations sum to
$v(\lambda(\theta))=E$.  Including zero gives $\#U=Q^\fh$.
The zero class acts by zero.  For a nonzero class choose its
representative $c$ of degree $<n$.  The linear coefficient
$c(\theta)$ of $\phi'_c$ is a unit, and at a nonzero point
$x\in U$ every higher term has valuation strictly greater than
$v(x)$ by integrality.  Thus the valuation is preserved and the
leading residue is multiplied by $c(\bar\theta)$.  Together with
the ultrametric inequality this proves the subspace assertion.
\end{proof}

\subsection{Bad stable reduction}

\begin{lemma}
\label{lem:bad}
Suppose $v(g_1)=0<v(g_2)=d_2$, and let $\ff\in A$ be $\lambda$, $\lambda^2$
or a prime $\mu\ne\lambda$.  The integral points of $\phi'[\ff]$ form a
submodule $\phi'[\ff]_{\rm int}$ of order $\#(A/\ff)$, equal to the points of
positive valuation if $\ff\in\{\lambda,\lambda^2\}$, and fixed by inertia
if $\ff=\mu$.  The quotient $\phi'[\ff]/\phi'[\ff]_{\rm int}$ is free of rank
one over $A/\ff$, and $G_{K'}$ acts on it through $\Fq^\times$.  For
$\ff=\lambda^2$ the integral submodule is free of rank one over
$A/\lambda^2$ and a direct summand.
\end{lemma}

\begin{proof}
For $v(x)=r<0$ the three terms of $\phi'_T(x)$ have valuations
$v(\theta)+r\ge r>qr$, $qr$ and $d_2+q^2r$, respectively.
The minimum is attained twice precisely at
$r_0=-d_2/(q(q-1))$.  If $r<r_0$, then
$v(\phi'_T(x))=d_2+q^2r<qr<r_0$, so the valuations of the
iterates tend to $-\infty$, impossible for a torsion point
whose $A$-orbit is finite.  If $r_0<r<0$ then
$v(\phi'_T(x))=qr$.  Let $\deg\ff=a_0$ and
$r(\ff)=r_0/q^{a_0-1}$.
If $r(\ff)<r<0$, the iterates $\phi'_{T^j}(x)$, $j\le a_0$, have the
strictly decreasing valuations $q^jr$, so $v(\phi'_\ff(x))=q^{a_0}r$ and
$x\notin\phi'[\ff]$.

We show that $\ff$-division points of valuation $r(\ff)$ exist.  Write
$\phi'_{T^j}=\sum_ic^{(j)}_i\tau^i$, so that
$c^{(j+1)}_i=\theta c^{(j)}_i+g_1\bigl(c^{(j)}_{i-1}\bigr)^q+g_2\bigl(c^{(j)}_{i-2}\bigr)^{q^2}$.
All $c^{(j)}_i$ are integral, as $\theta$, $g_1$ and $g_2$ are.  By
induction on $j\ge1$,
\[
  v\bigl(c^{(j)}_j\bigr)=0,\qquad
  v\bigl(c^{(j)}_{j+1}\bigr)=d_2,\qquad
  v\bigl(c^{(j)}_{j+s}\bigr)\ge\qb s\,d_2\quad(s\ge1).
\]
For $j=1$ these read $v(g_1)=0$, $v(g_2)=d_2$ and $c^{(1)}_{1+s}=0$ for
$s\ge2$.  In the step from $j$ to $j+1$: $c^{(j+1)}_{j+1}$ is the unit
$g_1(c^{(j)}_j)^q$ plus terms of valuation at least $d_2$; the three terms
of $c^{(j+1)}_{j+1+s}$ have valuations at least $\qb{s+1}d_2$, $q\qb sd_2$
and $d_2+q^2\qb{s-1}d_2$, each at least $\qb sd_2$; and for $s=1$ the first
two exceed $d_2$ while the third, $g_2(c^{(j)}_j)^{q^2}$, has valuation
exactly $d_2$.  Now $\phi'_\ff=\sum_{j\le a_0}f_j\phi'_{T^j}$ with
$f_j\in\Fq$ and $f_{a_0}=1$.  For $s\ge1$ the coefficient of $\tau^{a_0+s}$
in $\phi'_{T^j}$ with $j<a_0$ is $c^{(j)}_{j+(a_0-j+s)}$, of valuation at
least $\qb{a_0-j+s}d_2>\qb sd_2$, and that of $\tau^{a_0}$ is
$c^{(j)}_{j+(a_0-j)}$, of positive valuation.  Hence the coefficients $c_i$
of $\phi'_\ff=\sum_ic_i\tau^i$ satisfy $v(c_i)\ge0$ for $i<a_0$,
$v(c_{a_0})=0$, $v(c_{a_0+1})=d_2$ and $v(c_{a_0+s})\ge\qb sd_2$ for
$s\ge1$.  In the Newton polygon of $\phi'_\ff(X)=\sum_ic_iX^{q^i}$, the points
$(q^{a_0+s},v(c_{a_0+s}))$, $s\ge1$, lie on or above the line through
$(q^{a_0},0)$ and $(q^{a_0+1},d_2)$, whose height at $q^{a_0+s}$ is
$d_2(q^s-1)/(q-1)=\qb sd_2$, and the points with $i<a_0$ lie on or above
height $0$.  So $(q^{a_0},0)$ is a vertex of the Newton polygon, the side
to its right has slope $d_2/(q^{a_0+1}-q^{a_0})$ and contains
$(q^{a_0+1},d_2)$, and $\phi'_\ff$ has roots of valuation
$-d_2/(q^{a_0}(q-1))=r_0/q^{a_0-1}=r(\ff)$.  For such a root $x$ and
$0\ne c\in A$ with $\deg c<a_0$, the valuations of $\phi'_{T^j}(x)$ for
$j\le\deg c$ are $q^jr(\ff)$, since $q^{j-1}r(\ff)\ge q^{a_0-2}r(\ff)>r_0$;
these are distinct, and the term of degree $\deg c$ has the least, so
\begin{equation}\label{eq:radius}
  v(\phi'_c(x))=q^{\deg c}r(\ff).
\end{equation}
The reduction $\bar\phi'$ has rank one.  For $\ff=\lambda^j$,
$\bar\phi'_{\lambda^j}$ is a unit times $\tau^{jn}$, so the Newton polygon
of $\phi'_{\lambda^j}$ gives exactly $Q^j$ integral roots, all of positive
valuation; at level $\lambda^2$ their $\lambda$-torsion is the level-$\lambda$
integral submodule, of order $Q$, so the integral submodule is cyclic of
order $Q^2$, generated by a primitive vector, and a direct summand.  For
$\ff=\mu$, $\bar\phi'_\mu$ is separable of degree $\#(A/\mu)$, so there are
$\#(A/\mu)$ integral roots, with distinct reductions, generating an
unramified extension.  By \eqref{eq:radius} the class of a point of
valuation $r(\ff)$ is killed by no nonzero class of $A/\ff$, so the
quotient, of order $\#(A/\ff)$, is free of rank one.  If $\gamma\in G_{K'}$
acts on it by the class of $c$ with $\deg c<a_0$, then $\gamma x-\phi'_c(x)$
is integral, so $v(\phi'_c(x))=r(\ff)$ and $\deg c=0$ by \eqref{eq:radius}.
\end{proof}

\subsection{Inertia at the moving prime}

\begin{lemma}
\label{lem:inertia}
Let $I\subseteq G_{K'}$ be the inertia group and $\bar I$ its image in
$\GL(\phi'[\lambda])$.  For $Q$ larger than a bound depending only on $q$
and $D_1$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if all nonzero points of $U$ have the same valuation and $\fh=2$, there
      is an $\FQ$-linear identification $\phi'[\lambda]\cong\mathbb{F}_{Q^2}$
      under which $\bar I$ contains multiplication by a subgroup of
      $\mathbb{F}_{Q^2}^\times$ of index at most $E$;
\item if $\fh=1$, then $\bar I$ contains an element conjugate to
      $\diag(z,1)$ with $z$ of order at least $(Q-1)/(E(q-1))$;
\item if the nonzero points of $U$ have two valuations, then $\fh=2$, the
      reduction is good, and in a suitable basis $\bar I$ contains
      $\{\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right):x\in S\}$
      for an additive subgroup $S\subseteq\FQ$ with $\#S\ge Q/E$.
\end{enumerate}
In cases (a) and (b) the action of $\bar I$ on $U$ is through a cyclic group
of order prime to $p$ and at least $(Q^\fh-1)/E$.
\end{lemma}

\begin{proof}
Suppose all nonzero $x\in U$ have valuation $\delta_*=E/(Q^\fh-1)$.  Fix
$x_0\ne0$ in $U$.  The leading-residue map $x\mapsto\overline{x/x_0}$ is
injective on $U$ (differences of distinct points of $U$ again have valuation
$\delta_*$) and $\FQ$-linear by Lemma~\ref{lem:localmodel}; let $W$ be its
image.  Inertia acts trivially on residues, so $\gamma\in I$ acts on $W$
by multiplication by the residue $u_\gamma$ of $\gamma x_0/x_0$.  The
inertia group of $K'(U)/K'$ acts faithfully on $U$, by the scalars
$u_\gamma$, and its order is divisible by the reduced denominator of
$\delta_*$, which is prime to $p$ and at least $(Q^\fh-1)/E$.  If $\fh=2$,
this cyclic group $C$ has order $>Q-1$, so $\FQ(C)\supsetneq\FQ$, and since
$W$ is a two-dimensional $\FQ$-space stable under $C$, $\FQ(C)=\mathbb{F}_{Q^2}$
and $W$ is a line over it; this is (a).  If $\fh=1$, inertia acts on
$\phi'[\lambda]/U$ trivially in good reduction (the quotient maps
injectively to the reduction) and through $\Fq^\times$ in bad reduction
(Lemma~\ref{lem:bad}).  For a generator $\gamma$ of the action on $U$,
$\gamma^{q-1}$ is trivial on the quotient and acts on $U$ by an element $z$
of order at least $(Q-1)/(E(q-1))>1$; being triangular with distinct
eigenvalues, it is conjugate to $\diag(z,1)$.  This is (b).

If there are two valuations, then $\fh=2$ (the layers are $\FQ$-subspaces),
the reduction is good, and both layers have dimension one.
Write $\delta_1>\delta_2$ for the two valuations and $c_Q$ for the
coefficient of $X^Q$ in $\phi'_\lambda(X)$, whose leading coefficient is a
unit.  For $\delta_2<\mu<\delta_1$, the form of Newton polygons in
Section~\ref{subsec:val}, applied to $\phi'_\lambda(X)$, shows that
$m(\mu)$ is attained only at index $Q$ (the root $0$ and the $Q-1$ roots of
valuation $\delta_1$), so $v(c_Q)+Q\mu=Q\mu+(Q^2-Q)\delta_2$.  With
Lemma~\ref{lem:localmodel}, the valuations are therefore
$\delta_1=a_1/(Q-1)$ and $\delta_2=b_1/(Q(Q-1))$ with positive integers
$a_1+b_1=E$.  The $p$-part of the reduced denominator of $\delta_2$ is at
least $Q/E$, so $\bar I$ has a $p$-subgroup of order at least $Q/E$.  A
$p$-subgroup of $\GL_2(\FQ)$ fixes a nonzero vector and is conjugate to a
group of upper unitriangular matrices.
\end{proof}

\subsection{The rank-two alternative}

Write $u(x)=\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right)$ and
$l(y)=\left(\begin{smallmatrix}1&0\\y&1\end{smallmatrix}\right)$.

\begin{lemma}
\label{lem:coset}
If $Y\subseteq\SL_2(\FQ)$ has index at most $B_0$ and $Q>B_0!$, then
$Y=\SL_2(\FQ)$.
\end{lemma}

\begin{proof}
The kernel $N$ of the action of $\SL_2(\FQ)$ on the cosets of $Y$ has index
at most $B_0!<Q$, so it contains some $u(x_0)$ with $x_0\ne0$.  Conjugating
by $\diag(a,a^{-1})$ gives $u(a^2x_0)\in N$, and the squares span $\FQ$
additively ($x=((x+1)/2)^2-((x-1)/2)^2$ in odd characteristic; every element
is a square in characteristic two).  So $N$ contains all $u(x)$, and by
conjugation with $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
all $l(y)$; these generate $\SL_2(\FQ)$.  So $N=\SL_2(\FQ)$ and $Y\supseteq N$.
\end{proof}

\begin{proposition}
\label{prop:alternative}
Let $B_0\ge1$ and let $G\subseteq\GL_2(\FQ)$ contain one of the following:
\textup{(a)} a subgroup of index at most $B_0$ of a nonsplit torus
$\mathbb{F}_{Q^2}^\times$; \textup{(b)} an element conjugate to
$\diag(z,1)$ with $z$ of order at least $(Q-1)/B_0$; \textup{(c)} a group
$\{u(x):x\in S\}$, in some basis, with $S$ additive and $\#S\ge Q/B_0$.
If $Q$ is larger than a bound depending only on $B_0$, then either
$G\supseteq\SL_2(\FQ)$, or a subgroup of $G$ of index at most two fixes a
point of $\PP^1(\mathbb{F}_{Q^2})$.
\end{proposition}

\begin{proof}
\emph{Torus cases.}  In (a) let $T_0$ be the given subgroup and
let $V$ be the affine plane of multiplication matrices of
$\mathbb F_{Q^2}$ in an $\FQ$-basis.  In (b) use a basis over
$\FQ$ in which the given element is $\diag(z,1)$, let $T_0$ be
the group it generates and put $V=\{\diag(y,1):y\in\mathbb A^1\}$.
In either case $T_0\subset V(\FQ)\cap G$ has order prime to $p$.
Write $d=\dim V$.  We have $\#T_0\ge (Q^d-1)/B_0$.

Over $\overline{\FQ}$ choose the two eigenlines $L_1,L_2$ of the
ambient torus as coordinate axes, keeping the given order in (b).
They are defined over $\mathbb F_{Q^2}$.  In (a) the two embeddings
of $\mathbb F_{Q^2}$ split its multiplication algebra as the full
diagonal algebra.  Thus $\mathfrak t$, the tangent space of $V$ at
$1$ after scalar extension, is the diagonal space in (a) and
$\overline{\FQ}E_{11}$ in (b).  Let $W$ be the $\overline{\FQ}$-span
of the spaces $x\mathfrak t x^{-1}$ for $x\in G$.  It contains
$E_{11}$ and is stable under conjugation by $G$.  Under conjugation
by $T_0$, the diagonal matrices, $E_{12}$ and $E_{21}$ have the characters
$1,\chi,\chi^{-1}$, where $\chi$ is the ratio of the eigenvalues; $\chi$ has
order at least $(Q+1)/B_0$ in case (a) and $(Q-1)/B_0$ in case (b), hence
greater than two, so the three characters are distinct and $W$ is the sum
of its intersections with the three weight spaces.  If $W$ is diagonal,
each $xE_{11}x^{-1}\in W$ is a diagonal idempotent of rank one, that is
$E_{11}$ or $E_{22}$, so $G$ permutes $\{L_1,L_2\}$.  If $W$ meets only the
upper root space, then $E_{12}\in W$, $W$ is upper triangular, $L_1$ is the
only line invariant under $W$, and $G$, which normalizes $W$, fixes $L_1$;
similarly for the lower root space.  If $W$ meets both root spaces and
$W\ne M_2$, then $W$ is spanned by $E_{11},E_{12},E_{21}$, its orthogonal for
the trace form is $\overline{\FQ}E_{22}$, so $G$ fixes the idempotent $E_{22}$
(its trace is one) and both lines.  In these cases a subgroup of index at
most two fixes a line.

Suppose now that $W=M_2$.  Choose $x_1,\ldots,x_s\in G$, $s\le4$,
so that the spaces $x_j\mathfrak t x_j^{-1}$ span $M_2$, adding
a space whenever it increases the dimension.  In the original
$\FQ$-coordinates use the polynomial map
\[
 \Phi\colon V^s\simeq\mathbb A^{M_0}\longrightarrow M_2,\qquad
 (v_j)_j\longmapsto\prod_{j=1}^s x_jv_jx_j^{-1},
 \qquad M_0=ds\le8 .
\]
Its degree is at most four.  At $(1,\ldots,1)$ its differential is
$(h_j)_j\mapsto\sum_j x_jh_jx_j^{-1}$.  This has rank four after
scalar extension, hence over $\FQ$.  Fix a $4\times4$ Jacobian
minor $J$ nonzero there.  Its degree is at most $12$, so it has at most
$12Q^{M_0-1}$ zeros in $\FQ^{M_0}$.  Indeed, for total degree
$D$ and degree $e$ in the last variable, the leading coefficient
has degree at most $D-e$.  Induction from the univariate root
bound gives at most $(D-e)Q^{M_0-2}$ exceptional base points,
with at most $Q$ zeros above each and at most $e$ above each
other base point.
The tuples in $T_0^s$ number at least
$(Q^d-1)^s/B_0^s\ge (2B_0)^{-4}Q^{M_0}$, and all map into $G$.
For $Q$ sufficiently large in terms of $B_0$, at least half of
these tuples have $J\ne0$.

Fix $X\in M_2(\FQ)$ and the $M_0-4$ coordinates outside this
minor.  Write $Y_1,\ldots,Y_4$ for the remaining coordinates
and $f_i(Y)=\Phi_i(Y)-X_i$ for the four equations.  Each common
zero with $J\ne0$ lifts to a zero of
$f_i(Y)+zY_i^5$ over $\overline{\FQ}[[z]]$, by solving successively
for each coefficient of $z$ with the invertible Jacobian at $z=0$.
Distinct initial zeros give distinct points over
$\overline{\FQ}((z))$.  Over this field the quotient by the four
deformed equations is spanned by the $5^4$ monomials with each
exponent below five, since replacing $Y_i^5$ by $-f_i/z$ lowers
total degree.  Distinct points give pairwise comaximal
maximal ideals, so the Chinese remainder theorem bounds their
number by $5^4$.  This also works in
characteristic five.  Each fibre on $J\ne0$ therefore contains
at most $5^4Q^{M_0-4}$ rational tuples.  It follows that
$\#G\gg_{B_0} Q^4$.  Thus
\[
 [\SL_2(\FQ):G\cap\SL_2(\FQ)]\le [\GL_2(\FQ):G]\ll_{B_0}1 .
\]
Taking an integer upper bound for this index and increasing the
threshold on $Q$ accordingly, Lemma~\ref{lem:coset} gives
$G\supseteq\SL_2(\FQ)$.

\emph{Unipotent case.}  If the line fixed by $\{u(x):x\in S\}$ is
$G$-stable we are done.  Otherwise a conjugate of this group fixes a second
line, and in a basis adapted to the two lines $G$ contains $u(x)$, $x\in S$,
and $l(y)$, $y\in S'$, with $\#S,\#S'\ge Q/B_0$.  The products
$u(x)l(y)u(z)$ with $y\ne0$ are pairwise distinct, since their lower-left,
upper-left and lower-right entries are $y$, $1+xy$ and $1+yz$.  So
$\#(G\cap\SL_2(\FQ))\gg Q^3$, and Lemma~\ref{lem:coset} applies again.
\end{proof}

For comparison, when $L=k$, $q$ is odd and $0\ne g\in A$,
the normalized model has good reduction at every finite prime
and $j=g^{q+1}\ne0$.  Chen's Theorem~A \cite{Che26} gives full
residual image for $n\ge3$ in this case.  Even after restriction
to an extension of $k$ of degree at most $D_0$, this family has
no stable line over $\mathbb F_{Q^2}$ if $Q+1>D_0$.  Indeed
restriction costs index at most $D_0$, whereas the two
$\GL_2(\FQ)$-orbits have sizes $Q+1$ and $Q(Q-1)$, since the
rational lines form one orbit and the stabilizer of a nonrational
line fixes its conjugate as well and has order $Q^2-1$.  Here
$Q=q^n$ and $n\ge3$, so $Q(Q-1)\ge Q+1$.  In the general case
below the module may be defined only over $L$, and
Proposition~\ref{prop:alternative} can require a further
extension of degree two.  We therefore use Theorem~\ref{thm:C}
with degree bound $2D_1$.

\begin{theorem}
\label{thm:residual}
There is $N(q,D)$ such that for every normalized $\phi$ over $L$ as above
and every prime $\lambda$ with $\deg\lambda>N(q,D)$,
$\bar\rho_{\phi,\lambda}(G_L)\supseteq\SL_2(A/\lambda)$.
\end{theorem}

\begin{proof}
Let $G=\bar\rho_{\phi,\lambda}(G_L)$.  By Lemma~\ref{lem:inertia}, $G$
contains a subgroup as in (a), (b) or (c) of
Proposition~\ref{prop:alternative} with $B_0=E(q-1)\le(q^2-1)(q-1)D_1$.  If
$G\not\supseteq\SL_2(A/\lambda)$, a subgroup of index at most two fixes a
line in $\phi[\lambda]\otimes_{A/\lambda}\mathbb{F}_{Q^2}$; it is the image of
$G_{L'}$ for an extension $L'/L$ of degree at most two, and $g\in L'$ with
$[L':k]\le2D_1$.  Theorem~\ref{thm:C} with $D_0=2D_1$ excludes this for
$n>N_0(q,2D_1)$.
\end{proof}

\section{Lifting to the \texorpdfstring{$\lambda$}{lambda}-adic group}
\label{sec:lift}

Let $\lambda$ be a prime with $\deg\lambda>N(q,D)$, $O=A_\lambda$ with
uniformizer $\pi=\lambda$ and residue field $\FQ$, and let $H_\lambda$ be the
image of $\rho_\phi(G_L)$ in $\GL_2(O)$.  By Theorem~\ref{thm:residual}
the reduction of $H_\lambda$ contains $\SL_2(\FQ)$.

\begin{proposition}
\label{prop:firstlayer}
If $\deg\lambda$ is larger than a bound depending only on $q$ and $D$, then
$H_\lambda$ contains an element $\equiv1+\pi M\pmod{\pi^2}$ with
$M\bmod\pi\notin\FQ\cdot1$.
\end{proposition}

\begin{proof}
Use the local model of Section~\ref{sec:large} at a place $w$ above
$\lambda$; it suffices to find such an element in the image of inertia,
since conjugation preserves the property.  The kernel of reduction from
level $\pi^2$ to level $\pi$ consists of matrices $1+\pi M$, of which only
$Q$ are scalar modulo $\pi^2$.  Let $\delta_*<1$ be the least valuation of a
nonzero point $x\in U$.  The polynomial $\phi'_\lambda(Y)-x$ has a unit
coefficient in degree $Q^\fh$, coefficients of positive integer valuation in
lower positive degrees and integral coefficients above, so by its Newton
polygon it has a root $y$ of valuation $\delta_*/Q^\fh$.

\emph{$\fh=2$, one valuation.}  Then $\delta_*=E/(Q^2-1)$ and the image of
inertia at level $\lambda$ has order prime to $p$ (Lemma~\ref{lem:inertia}),
while at level $\lambda^2$ its order is divisible by the $p$-part of the
denominator of $\delta_*/Q^2$, which is at least $Q^2/E$.  So the kernel of
reduction has at least $Q^2/E>Q$ elements, and one is not scalar.

\emph{$\fh=2$, two valuations.}  Then $\delta_*=b_1/(Q(Q-1))$ with $b_1\le E$,
the $p$-part of the denominator of $\delta_*/Q^2$ is at least $Q^3/E$, and the
image at level $\lambda$ has $p$-part at most $Q$, the $p$-part of
$\#\GL_2(\FQ)$.  Again the kernel has at least $Q^2/E>Q$ elements.

\emph{$\fh=1$.}  Let $U_2$ be the set of points of positive valuation in
$\phi'[\lambda^2]$; it is free of rank one over $O/\pi^2$ and a direct
summand.  In bad reduction this is Lemma~\ref{lem:bad}.  In good reduction
with $\fh=1$, the lowest term of $\bar\phi'_\lambda$ is $c\tau^n$ with
$c\ne0$ (Lemma~\ref{lem:localmodel}), so the lowest term of
$\bar\phi'_{\lambda^2}=\bar\phi'_\lambda\bar\phi'_\lambda$ is
$c^{1+Q}\tau^{2n}$; by the Newton polygon, $\phi'_{\lambda^2}(X)$ has
exactly $Q^2$ roots of positive valuation, counting $0$.  They form an
$A$-submodule $U_2$ whose $\lambda$-torsion is $U$, of order $Q$; so $U_2$
is cyclic of order $Q^2$, and a generator, having annihilator $\lambda^2$,
does not lie in $\lambda\,\phi'[\lambda^2]$ and therefore spans a direct
summand.  The point $y$ lies in $U_2$ and
generates it, since $\phi'_\lambda(y)=x\ne0$.  The ramification index of
$K'(y)/K'$ is divisible by the $p$-part of the denominator of
$\delta_*/Q=E/(Q(Q-1))$, which is at least $Q/E>1$; so the character of
inertia on $U_2$, with values in $(O/\pi^2)^\times$, has nontrivial $p$-part,
and its $p$-elements lie in $1+\pi O/\pi^2$.  On $\phi'[\lambda^2]/U_2$,
inertia acts trivially in good reduction and through $\Fq^\times$ in bad
reduction (Lemma~\ref{lem:bad}).  In a basis adapted to $U_2$, inertia acts
modulo $\pi^2$ by upper triangular matrices, and taking $p$-parts we get
$\gamma_1$ acting as $\left(\begin{smallmatrix}1+\pi b&*\\0&1
\end{smallmatrix}\right)$ with $b\not\equiv0$, whose reduction is $u(x)$
for some $x\in\FQ$.  By Lemma~\ref{lem:inertia}(b) inertia contains $\gamma_2$
whose reduction is triangular with diagonal ratio $\alpha\ne1$.  The set
$S$ of $s\in\FQ$ such that $u(s)$ is the reduction of an element of the
inertia image is an additive group stable under multiplication by $\alpha$,
so $\alpha-1$ acts bijectively on it.  Choose $\gamma_3$ in the inertia image
reducing to $u(x/(\alpha-1))$.  The commutator $[\gamma_2,\gamma_3]$ has
trivial diagonal modulo $\pi^2$ and reduction $u(x)$.  Hence
$\gamma_1[\gamma_2,\gamma_3]^{-1}$ lies in the kernel of reduction and has
diagonal $(1+\pi b,1)$ modulo $\pi^2$, so it is not scalar.

All thresholds depend only on $E\le(q^2-1)D_1$.
\end{proof}

\begin{proposition}
\label{prop:lift}
If $\deg\lambda$ is larger than a bound depending only on $q$ and $D$, the
closure $D_\lambda$ of the commutator subgroup of $H_\lambda$ is
$\SL_2(A_\lambda)$.
\end{proposition}

\begin{proof}
For a unit $u$ with $u^2\ne1$ (which exists as $Q>3$),
$[\diag(u,u^{-1}),u(x)]=u((u^2-1)x)$, and similarly for $l(y)$; so
$\SL_2(\FQ)$ is perfect, and the reduction of $D_\lambda$ is $\SL_2(\FQ)$.
For $i\ge1$ let $\mathfrak{D}_i\subseteq\mathfrak{sl}_2(\FQ)$ be the image of
$D_\lambda\cap(1+\pi^iM_2(O))$ under $1+\pi^iX\mapsto X\bmod\pi$; it is an
additive group stable under conjugation by $\SL_2(\FQ)$.

\emph{Claim.}  An additive subgroup $\mathfrak{V}\subseteq\mathfrak{sl}_2(\FQ)$
stable under conjugation by $\SL_2(\FQ)$ and containing the differences
$xMx^{-1}-M$ ($x\in\SL_2(\FQ)$) for some noncentral $M\in M_2(\FQ)$ equals
$\mathfrak{sl}_2(\FQ)$, if $Q>3$.  Indeed, for
$M=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$,
\begin{equation}\label{eq:uconj}
  u(x)Mu(x)^{-1}-M=\begin{pmatrix}xc&x(d-a)-x^2c\\0&-xc\end{pmatrix}.
\end{equation}
If $c\ne0$ or $a\ne d$, choose $x$ with $x(d-a)-x^2c\ne0$; if $c=0$, $a=d$,
$b\ne0$, first conjugate $M$ by the Weyl element.  Conjugating the
resulting upper triangular difference by $\diag(u,u^{-1})$ with $u^2\ne1$ and
subtracting gives a nonzero multiple of $E_{12}$; scaling by squares and
adding gives $\FQ E_{12}$, the Weyl element gives $\FQ E_{21}$, and
\eqref{eq:uconj} for $M=yE_{21}$ then gives every $\diag(z,-z)$.  These
span $\mathfrak{sl}_2(\FQ)$, also when $p=2$.

By Proposition~\ref{prop:firstlayer}, $H_\lambda$ contains $1+\pi M$ with
$M$ noncentral modulo $\pi$; commutators with lifts in $D_\lambda$ of
elements of $\SL_2(\FQ)$ give $xMx^{-1}-M\in\mathfrak{D}_1$, so
$\mathfrak{D}_1=\mathfrak{sl}_2(\FQ)$.  For the higher layers, multiplying out
gives
\begin{equation}\label{eq:bracket}
  [1+\pi X,1+\pi^iY]\equiv1+\pi^{i+1}(XY-YX)\pmod{\pi^{i+2}}\qquad(i\ge1).
\end{equation}
If $p$ is odd, take $X=\diag(1,-1)$ from $\mathfrak{D}_1$ and $Y=E_{12}$
from $\mathfrak{D}_i$: the bracket $2E_{12}$ is noncentral, and by the claim
$\mathfrak{D}_{i+1}=\mathfrak{sl}_2(\FQ)$.  If $p=2$, the homomorphism
$O^\times\to(\FQ,+)$, $z\mapsto(z^{Q-1}-1)/\pi\bmod\pi$, is surjective, and
on $\det(1+\pi X)$ it takes the value $(Q-1)\tr X$.  If every element of the
first kernel of $H_\lambda$ had $\tr X\equiv0$, the composite with $\det$
would factor through the reduction of $H_\lambda$, which contains the
perfect group $\SL_2(\FQ)$ with quotient of order prime to $p$, so it would
vanish; then $\det H_\lambda$ would lie in a subgroup of index $Q$ of
$O^\times$, contradicting \eqref{eq:det} once $Q>(q-1)D_1$.  So
$H_\lambda$ contains $1+\pi X$ with $\tr X\ne0$, and $[X,E_{12}]$ has
upper right entry $X_{11}-X_{22}=\tr X\ne0$; by \eqref{eq:bracket} and the
normality of $D_\lambda$ in $H_\lambda$, it lies in $\mathfrak{D}_{i+1}$,
which is therefore $\mathfrak{sl}_2(\FQ)$.  Since the kernel of
$\SL_2(O/\pi^{i+1})\to\SL_2(O/\pi^i)$ is $1+\pi^i\mathfrak{sl}_2(\FQ)$,
$D_\lambda$ maps onto every $\SL_2(O/\pi^i)$, and being closed it equals
$\SL_2(O)$.
\end{proof}

\section{Independence of the large primes}
\label{sec:indep}

Let $H=\rho_\phi(G_L)$ and let $D_{\rm ad}$ be the closure of its commutator
subgroup.  Its projection to $\SL_2(A_\lambda)$ is $D_\lambda$, by
compactness.  Let $N_S\ge1$ be at least the bounds of
Theorem~\ref{thm:residual} and Propositions~\ref{prop:firstlayer}
and~\ref{prop:lift}, and so large that the estimates below hold for
$\deg\lambda>N_S$; let $S$ be the set of primes of degree at most $N_S$ and
$D_S$ the projection of $D_{\rm ad}$ to $\prod_{\lambda\in S}\SL_2(A_\lambda)$.

\begin{lemma}
\label{lem:simplequot}
If $Q>3$, the group $\SL_2(A_\lambda)$ is perfect, and its only nontrivial
finite simple quotient is $\PSL_2(\FQ)$, through the reduction map.
\end{lemma}

\begin{proof}
Perfectness follows from the commutators in the proof of
Proposition~\ref{prop:lift} with $u^2-1$ a unit, since root elements
generate $\SL_2$ over a local ring.  A nontrivial finite simple
quotient is therefore nonabelian.  The kernel of reduction is
pro-$p$, since the successive congruence quotients embed in the
additive group of $M_2(\FQ)$.  Even its abstract finite images
are $p$-groups.  Indeed for any prime $\ell\ne p$ each element has
an $\ell$-th root in the procyclic subgroup it topologically
generates, by taking compatible roots in the finite cyclic
$p$-group quotients.  Thus the $\ell$-th power map on a finite
image is surjective and hence injective, excluding elements of
order $\ell$.  The normal image of the kernel in our nonabelian
simple quotient is therefore trivial.  Reduction is onto
$\SL_2(\FQ)$ by lifting elementary matrices, and its centre maps
trivially to the simple quotient.  The resulting surjection from
$\PSL_2(\FQ)$ is an isomorphism by \cite[Thm.~3.5, p.~5]{KC}.
\end{proof}

\begin{proposition}
\label{prop:indep}
$D_{\rm ad}=\Bigl(\prod_{\lambda\notin S}\SL_2(A_\lambda)\Bigr)\times D_S$.
\end{proposition}

\begin{proof}
\emph{Two large primes.}  Let $\lambda\ne\mu$ be primes of degree $>N_S$.
Suppose the image $B$ of $D_{\rm ad}$ in $\SL_2(A_\lambda)\times
\SL_2(A_\mu)$, which projects onto both factors, is proper.
In each use of Goursat's lemma \cite[Thm.~2.1]{BSZ15} here the subdirect product is
closed by compactness.  Its two kernels are closed, and the
induced isomorphism of the profinite quotients is topological
since its graph is compact.  For a proper subdirect product the
common quotient is nontrivial, so it has a nontrivial continuous
finite simple quotient.  In the present case we obtain by
Lemma~\ref{lem:simplequot} an isomorphism $\beta\colon\PSL_2(A/\lambda)\to
\PSL_2(A/\mu)$ with $\beta(\pi_\lambda(x))=\pi_\mu(x)$ for $x\in D_{\rm ad}$,
where $\pi_\lambda$ is the projection to $\PSL_2(A/\lambda)$; in particular
$\deg\lambda=\deg\mu$, since $\#\PSL_2(\mathbb{F}_{q^n})=
q^n(q^{2n}-1)/\gcd(2,q-1)$ increases with $n$.  Since $H$ normalizes
$D_{\rm ad}$ and $\pi_\lambda(D_{\rm ad})=\PSL_2(A/\lambda)$, $\beta$
intertwines conjugation by the images of each $h\in H$ in
$\PGL_2(A/\lambda)$ and $\PGL_2(A/\mu)$.  The centralizer of $\PSL_2(\FQ)$
in $\PGL_2(\FQ)$ is trivial (an element commuting with every unipotent
subgroup fixes every point of $\PP^1(\FQ)$), so the orders of the images of
every $\gamma\in G_L$ in $\PGL_2(A/\lambda)$ and $\PGL_2(A/\mu)$ coincide.
Fix $w\mid\lambda$ and use $K'=L_w(\xi)$ and $\phi'$ from
Section~\ref{sec:large}.  Use the same local embedding for both
representations and restrict the equality of projective orders
to the image of $I_{K'}$ in $G_L$.  Multiplication by $\xi^{-1}$
identifies both torsion actions there with those of $\phi'$.
In good reduction $I_{K'}$ acts trivially on $\phi'[\mu]$,
since the leading coefficient of $\phi'_\mu$ and its derivative
$\mu(\theta)$ are units, so its roots lift from the residue
field over an unramified extension.  In bad stable reduction
Lemma~\ref{lem:bad} gives triangular action with diagonal
$(1,\chi)$, $\chi\in\Fq^\times$.  For $\chi\ne1$ the matrix is
diagonalizable, and for $\chi=1$ its order divides $p$.
Thus every projective order at $\mu$ is at most $\max(q-1,p)$.

At $\lambda$, Lemma~\ref{lem:inertia}(a) gives an element of
$I_{K'}$ with projective order at least $(Q+1)/E$, since at most
$Q-1$ elements of the cyclic multiplication group are scalar.
In case~(b) the order is at least $(Q-1)/(E(q-1))$ for a suitable
element.  Both bounds exceed $\max(q-1,p)$ for $Q$ large in terms
of $q,D$.  In case~(c) reduction is good and an element acting
as a nonidentity unipotent at $\lambda$ acts trivially at $\mu$.
In each case the two projective orders of the same element differ,
a contradiction.

\emph{All large primes.}  If a nonabelian finite simple group is a quotient
of a finite product of perfect groups, it is a quotient of one factor: the
images of the factors are commuting normal subgroups generating it.  By
induction on the number of factors, using Goursat's lemma and the previous
paragraph, $D_{\rm ad}$ maps onto $\prod_{\lambda\in T}\SL_2(A_\lambda)$ for
every finite set $T$ of primes outside $S$; being closed, it maps onto
$\prod_{\lambda\notin S}\SL_2(A_\lambda)$.

\emph{The small primes.}  A continuous finite simple quotient of
$\prod_{\lambda\notin S}\SL_2(A_\lambda)$ factors through finitely
many coordinates because its kernel is open.  By perfectness and the
finite product argument it is some $\PSL_2(A/\mu)$ with
$\deg\mu>N_S$.  A
nonabelian finite simple quotient of $D_S$ kills its intersection with the
pro-$p$ principal congruence subgroup of level one, so it is a quotient of a
subgroup of $\prod_{\lambda\in S}\SL_2(A/\lambda)$, hence of a subgroup of one
factor (intersect with the kernel of a projection and induct), and its order
is at most $\#\SL_2(\mathbb{F}_{q^{N_S}})$.  This is less than
$\#\PSL_2(\mathbb{F}_{q^{N_S+1}})$, since $q\ge2$.  Thus there is
no common nontrivial continuous finite simple quotient, and
Goursat's lemma gives the product decomposition.
\end{proof}

\section{The small primes}
\label{sec:small}

\subsection{Points of bounded degree on modular curves}

We use the geometric gonality of Section~\ref{subsec:gonality}.
Throughout this subsection curves are smooth, projective and
geometrically integral over $K_1$.  For a component presented by
an affine open we use its smooth projective model over the field
of definition chosen for that model.

\begin{lemma}
\label{lem:noconst}
Let $X$ be a smooth projective geometrically integral curve over a finite
extension $K_1$ of $k$ such that, for some place of $K_1$ above $\infty$, the
Jacobian $\Jac(X)$ acquires split toric reduction over a finite extension of
the completion.  Then no nonzero isotrivial abelian variety is a quotient of
an abelian subvariety of a quotient of $\Jac(X)_{\overline{K_1}}$.
The same conclusion holds for $\Jac(X')_{\overline{K_1}}$ for
every curve $X'$ admitting a finite morphism
$X_{\overline{K_1}}\to X'_{\overline{K_1}}$.
\end{lemma}

\begin{proof}
If there were such a quotient, Poincar\'e reducibility
\cite[Proposition~10.1 and its proof]{MilAV}, with the quasi-inverse of an
isogeny as in the proof of Lemma~\ref{lem:MLnoconst}, would give a nonzero
abelian variety $V_0$ over $\Fbar$ and homomorphisms $f\colon V_0\to\Jac(X)$,
$h\colon\Jac(X)\to V_0$ over $\overline{K_1}$ with $h\circ f=[N]$ for some
$N\ge1$, all defined over a finite extension $K_2$ of $K_1$ containing the
constants of definition of $V_0$.  Choose a place $w$ of $K_2$
above the given place of $K_1$.  Work over the compositum, in an
algebraic closure of the latter completion, of $K_{2,w}$ and a
finite extension giving split toric reduction of $\Jac(X)$.
This is a finite extension of both local fields.  Split toric
reduction persists by \cite[\S7.4, Cor.~4]{BLR90}.  The constant
abelian variety $V_0$ has good reduction, and by the N\'eron mapping
property $f$ and $h$ extend to the N\'eron models.  On the special fibre $f$
maps the proper connected variety $\overline{V_0}$ into the identity
component, a torus, so it is constant, and $[N]=h\circ f$ would vanish on
$\overline{V_0}$; but $[N]$ is an isogeny of a nonzero abelian variety (also
when $p\mid N$).  For $\pi\colon X\to X'$ finite of degree $d$, the
composite of the pullback $\pi^*\colon\Jac(X')\to\Jac(X)$ and the norm is
$[d]$, so homomorphisms $f'\colon V_0\to\Jac(X')$, $h'$ with $h'f'=[N]$ would
give $h'\pi_*\circ\pi^*f'=[dN]$, with $\pi^*f'$ landing in $\Jac(X)$, which
was excluded.
\end{proof}

We adapt the symmetric-power argument of Frey over number fields
\cite{Fre94} (see also \cite{AH91}), replacing Faltings's theorem
by Hrushovski's theorem.
For Schweizer's application of Hrushovski's theorem to
$X_0(\mathfrak p^e)$ \cite{Sch03}, see the account in
\cite[\S5.2, p.~26]{AHP24}.
We give the argument with a rational divisor of degree $d$.

\begin{proposition}
\label{prop:finite}
Let $X$ be a curve over $K_1$ as above, either satisfying the
toric reduction hypothesis of Lemma~\ref{lem:noconst} or dominated
over $\overline{K_1}$ by a curve over $K_1$ satisfying it.
Let $D_1\ge1$.  If
$\gon(X)>2D_1$, then there are only finitely many
$x\in X(\overline{K_1})$ with $[K_1(x):K_1]\le D_1$.
\end{proposition}

\begin{proof}
Suppose there are infinitely many such geometric points.  Each
closed point accounts for only finitely many of them, so infinitely
many closed points have the same degree $d\le D_1$ over $K_1$.
Each is an effective Cartier divisor over $K_1$ since $X$ is
smooth.  Its geometric degree is still $d$, since
$\kappa(P)\otimes_{K_1}\overline{K_1}$ has dimension $d$ over
$\overline{K_1}$ for a closed point $P$ of degree $d$.
This counts multiplicities even for inseparable residue fields.
Distinct closed points give divisors with disjoint supports.

No two distinct effective geometric divisors of degree $d$ are
linearly equivalent, since their difference would give a
nonconstant function of degree at most $d$.  Fix one of the
$K_1$-rational divisors $D'_0$ above and identify $\Pic^d$ with
$\mathcal A=\Jac(X)$ by subtracting $[D'_0]$.  The image $W_d$
of the degree-$d$ Abel map in these coordinates is closed by
properness of the symmetric power.  It contains infinitely many
points of $\Gamma=\mathcal A(K_1)$, which is finitely generated
by Fact~\ref{fact:LN} and the remark following it.

Over $\overline{K_1}$ choose a positive-dimensional irreducible
component $Y$ of the closure of these points.  They are dense in
$Y$ after restriction to it, as is seen on removing the other
components.  Lemmas~\ref{lem:noconst} and~\ref{lem:MLnoconst}
give $Y=x_0+V$ for a positive-dimensional abelian subvariety $V$.
For each $b\in V(\overline{K_1})$ there is a unique effective
divisor $D_b$ of degree $d$ with $[D_b]-[D'_0]=x_0+b$,
since $Y\subseteq W_d$ and the Abel map is injective on geometric
points.  All $D_b+D_{-b}$ have class $2[D'_0]+2x_0$.  They cannot
all coincide, as a fixed effective divisor has only finitely many
effective subdivisors and the $D_b$ are pairwise distinct.
Two different such sums give a nonconstant function of degree
at most $2d\le2D_1$, contradicting $\gon(X)>2D_1$.
\end{proof}

The degree in Proposition~\ref{prop:finite} is the total degree.

\subsection{A congruence certificate}

Let $S$ be a nonempty finite set of primes of $A$.  Put
$\cS=\prod_{\lambda\in S}\SL_2(A_\lambda)$, $\fa_j=\prod_{\lambda\in
S}\lambda^j$ and $\cK(j)=\ker(\cS\to\SL_2(A/\fa_j))$.

\begin{lemma}
\label{lem:commut}
For $j\ge1$, the commutator subgroup of $\cK(j)$ contains $\cK(4j)$, and a
closed subgroup of $\cK(j)$ that maps onto $\cK(j)/\cK(4j)$ is $\cK(j)$.
\end{lemma}

\begin{proof}
It suffices to treat one coordinate, with uniformizer $\pi$.  Let
$u=1+\pi^j$; then $v_\pi(u^2-1)\le2j$, also when $p=2$, and
$[\diag(u,u^{-1}),u(x)]=u((u^2-1)x)$ for $x\in\pi^jO$ gives every $u(x)$
with $x\in\pi^{3j}O$; likewise every $l(y)$ with $y\in\pi^{3j}O$.  For
$x\in\pi^{3j}O$ and $y\in\pi^jO$,
\[
  l(y)u(x)l(-y)=\begin{pmatrix}1-xy&x\\-xy^2&1+xy\end{pmatrix}
\]
lies in the commutator subgroup, which is normal in $\cK(j)$.  Removing the
off-diagonal entries with root elements of level $3j$ leaves
$\diag(1-xy,(1-xy)^{-1})$; with $y=\pi^j$ this gives every diagonal element
of $\SL_2$ congruent to $1$ modulo $\pi^{4j}$, and Gaussian elimination
gives every element of $\cK(4j)$.  For the second claim: $\cK(j)$ is
pro-$p$, and if a closed subgroup $\mathcal{U}$ were proper there would be
a continuous surjection $\cK(j)\to\mathbb{Z}/p$ trivial on $\mathcal{U}$
(through a finite quotient in which the image of $\mathcal{U}$ is proper and
a maximal subgroup containing it, which is normal of index $p$); it kills
commutators, hence $\cK(4j)$, and so factors through
$\cK(j)/\cK(4j)$, onto which $\mathcal{U}$ maps; a contradiction.
\end{proof}

For a closed subgroup $\cH\subseteq\prod_{\lambda\in S}\GL_2(A_\lambda)$, let
$\cH(\fa_j)$ be its image in $\GL_2(A/\fa_j)$, $\cJ_j=\cH(\fa_j)\cap
\SL_2(A/\fa_j)$, $I_j=[\SL_2(A/\fa_j):\cJ_j]$, and $D(\cH)$ the closure of
the commutator subgroup of $\cH$.

\begin{lemma}
\label{lem:certificate}
If $I_{16j}=I_j$ then $\cK(4j)\subseteq D(\cH)$.  Consequently, for every
$b\ge1$, either $\cK(4\cdot16^{b-1})\subseteq D(\cH)$ or $I_{16^b}\ge2^b$.
\end{lemma}

\begin{proof}
Let $V_j\subseteq\cS$ be the preimage of $\cJ_j$; since $\cS\to\SL_2(A/\fa_j)$
is surjective, $[\cS:V_j]=I_j$.  The $V_j$ decrease and $V_j\supseteq\cK(j)$.
If $I_{16j}=I_j$ then $V_{16j}=V_j\supseteq\cK(j)$, so $\cH(\fa_{16j})$
contains the image of $\cK(j)$, so its commutator subgroup
contains the image of $\cK(4j)$ by Lemma~\ref{lem:commut}.
Write any element of the latter image as a finite product of
commutators in $\cH(\fa_{16j})$, interchanging the two entries
for an inverse commutator.  Lift both entries of each commutator
to $\cH$ and form the same product there.  The product lies in
$D(\cH)$ and has determinant one in every factor.  Its reduction
modulo $\fa_{16j}$ is the prescribed element, so it is congruent
to $1$ modulo $\fa_{4j}$.  Thus the closed subgroup
$D(\cH)\cap\cK(4j)$ maps onto $\cK(4j)/\cK(16j)$.
Lemma~\ref{lem:commut} at $4j$ gives
$D(\cH)\supseteq\cK(4j)$.  For the second claim, if $I_{16i}>I_i$ for
$i=1,16,\dots,16^{b-1}$, then each step multiplies the index by an integer
at least two.
\end{proof}

\subsection{Uniformity at the small primes}

\begin{proposition}
\label{prop:small}
Let $S$ be the set of primes of degree at most $N_S$, as in
Section~\ref{sec:indep}.  There is $m_*$, depending only on $q$ and $D$,
such that for every normalized $\phi$ over $L$ as in
Section~\ref{sec:large}, $\cK(m_*)\subseteq D_S$.
\end{proposition}

\begin{proof}
Let $n_S$ be the least odd integer greater than $N_S$, fix a prime $\mathfrak{p}$ of $A$ of
degree $n_S$, and put $I_*=2D_1(q+1)(q^{2n_S}+1)+1$; these depend only on $q$ and $D$.  Let
$\fa$ be monic of positive degree with all its prime factors in $S$, and
$\cJ\subseteq\SL_2(A/\fa)$ a subgroup of index at least $I_*$.  As $\deg\mathfrak{p}>N_S$, the
prime $\mathfrak{p}$ does not divide $\fa$, so by Proposition~\ref{prop:gonality} every
connected component of $(M_\fa/\cJ)\otimes_k\kbar$ has a smooth projective model of geometric
gonality at least $[\SL_2(A/\fa):\cJ]/((q+1)(q^{2n_S}+1))>2D_1$.

Choose $b$ with $2^b\ge I_*$, put $\fa=\fa_{16^b}$, and fix a finite extension $k_\fa$ of $k$ containing the
$\fa$-division points of $\psi_T=\theta-\tau$ over which all geometric
components of $M_\fa$ and of its quotients by the subgroups of
$\SL_2(A/\fa)$ are defined; it depends only on $q$ and $D$; enlarging it, we may assume that the regular projective completions of these components are smooth over $k_\fa$.

Let $\cH=H_S$ be the image of $G_L$ in
$\prod_{\lambda\in S}\GL_2(A_\lambda)$, so $D(\cH)=D_S$.
Let $\alpha\colon(A/\fa)^2\to\phi[\fa]$ be the reduction,
via the Chinese remainder theorem, of the bases defining $H_S$.
By Lemma~\ref{lem:certificate}, either
$\cK(4\cdot16^{b-1})\subseteq D_S$ or $\cJ=\cJ_{16^b}$ has
index at least $I_*$ in $\SL_2(A/\fa)$.  In the second case
put $E=Lk_\fa$.  The field $E$ contains $\psi[\fa]$, so by
Proposition~\ref{prop:det} the matrices of $G_E$ in the basis
$\alpha$ lie in $\cH(\fa)\cap\SL_2(A/\fa)=\cJ$.  By
\eqref{eq:galpoint} the image $\bar x$ of $(\phi,\alpha)$ in
$M_\fa/\cJ$ is fixed by $G_E$.  It is defined over $L^{\rm sep}$
and hence over $E^{\rm sep}$, since separable elements over $L$
remain separable over $E$.  It follows that $\bar x$ is $E$-rational.
In particular
\[
 [k_\fa(\bar x):k_\fa]\le [E:k_\fa]\le [L:k]\le D_1 .
\]
This places $\bar x$ on one of finitely many curves, the smooth
projective models over $k_\fa$ of the connected components of
$(M_\fa/\cJ')\otimes_k k_\fa$ for the subgroups
$\cJ'\subseteq\SL_2(A/\fa)$ of index at least $I_*$.  Each of these curves
is dominated by the smooth projective model of a connected component of
$M_\fa\otimes_kk_\fa$, so by Lemma~\ref{lem:toric}, Lemma~\ref{lem:noconst}
and the first paragraph it satisfies the hypotheses of
Proposition~\ref{prop:finite} over $K_1=k_\fa$.  Hence $\bar x$, and with it $j(\phi)=g^{q+1}$, lies in a
finite set depending only on $q$ and $D$, and $g$ lies in a finite set
$G_1(q,D)$.

Write $\phi^{(g)}_T=\theta+g\tau+\tau^2$ and let
$G_1^A=\{g\in G_1(q,D):\End_{\kbar}(\phi^{(g)})=A\}$.
For $g\in G_1^A$ put
$B_g=D_1[\GL_2(\Ahat):\rho_{\phi^{(g)}}(G_{k(g)})]$.
Set
\[
 B_*=\max\bigl(\{1\}\cup\{B_g:g\in G_1^A\}\bigr).
\]
Here each $B_g$ is finite by Fact~\ref{fact:PR} and its
consequence, and $B_*$ is defined even if there is no such $g$.
For a module in the second case, restriction to $G_L$ costs
index at most $[L:k(g)]\le D_1$.  Projection to level $\fa_j$
and intersection with $\SL_2(A/\fa_j)$ therefore give
$I_j\le B_g\le B_*$ for every $j$.  Choose $b'\ge1$ with
$2^{b'}>B_*$.  Lemma~\ref{lem:certificate} gives
$\cK(4\cdot16^{b'-1})\subseteq D_S$ in that case.  For both
cases take $m_*=4\cdot16^{\max(b,b')-1}$.
\end{proof}

\section{Proof of Theorem~\ref{thm:A} and Corollary~\ref{cor:B}}
\label{sec:proofA}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
First let $\phi$ be normalized over $L$ with $[L:k]\le D_1=(q^2-1)D$.  By
Propositions~\ref{prop:indep} and~\ref{prop:small},
\[
  D_{\rm ad}\supseteq\Bigl(\prod_{\lambda\notin S}\SL_2(A_\lambda)\Bigr)
  \times\cK(m_*)
  =\ker\bigl(\SL_2(\Ahat)\to\SL_2(A/\fa_{m_*})\bigr),
\]
with $\fa_{m_*}=\prod_{\lambda\in S}\lambda^{m_*}$ depending only on $q$ and
$D$.  With $H=\rho_\phi(G_L)$,
\[
  [\GL_2(\Ahat):H]=[\Ahat^\times:\det H]\cdot
  [\SL_2(\Ahat):H\cap\SL_2(\Ahat)]
  \le(q-1)D_1\cdot\#\SL_2(A/\fa_{m_*})
\]
by Proposition~\ref{prop:det}, since $H\cap\SL_2(\Ahat)\supseteq D_{\rm ad}$.
Statement (b) is Theorem~\ref{thm:residual}.

Now let $\phi$ be arbitrary over $L$ with $[L:k]\le D$.  By
Lemma~\ref{lem:normalize} there is $L'\supseteq L$ with $[L':k]\le D_1$ and
a normalized $\tilde\phi$ over $L'$, with $\End_{\kbar}(\tilde\phi)=A$,
whose adelic image is conjugate to $\rho_\phi(G_{L'})\subseteq
\rho_\phi(G_L)$.  So (a), (b) and (c) for $\phi$ over $L$ follow from the
normalized case over $L'$; for (c) note that a principal congruence
subgroup is normal in $\GL_2(\Ahat)$.  We may take
$C(q,D)=(q-1)D_1\,\#\SL_2(A/\fa_{m_*})$ and $\fa_{q,D}=\fa_{m_*}$.
\end{proof}

We use Breuer's orbit count \cite[Prop.~4.1]{Bre10} with
the uniform index of Theorem~\ref{thm:A}(a).  His finite-level
bound \cite[Thm.~3.1]{Bre10} likewise gives the division-field
estimate for fixed $\phi,L$ with a constant depending on them.

\begin{proof}[Proof of Corollary~\ref{cor:B}]
(a) For an isomorphism $\#\ker f=1\le Cd$, since $C\ge1$
and $d\ge1$.  Otherwise $\ker f$ is nontrivial by
Section~\ref{subsec:normal}.  It is a finite $G_{L'}$-stable
$A$-submodule of $\phi[a]$ for some nonzero $a$.  At each
prime $\lambda$ its primary part has the form
$A/\lambda^i\oplus A/\lambda^j$, $0\le i\le j$.
If $i>0$ its $\lambda$-torsion would have dimension two over
$A/\lambda$ and hence equal $\phi[\lambda]$, contrary to
primitivity.  Thus $\ker f\cong A/c$ for a monic nonunit $c$
and is contained in $\phi[c]\cong(A/c)^2$.

A generator has trivial annihilator over $A/c$, so in each
prime-power factor at least one of its coordinates is a unit.
Indeed otherwise the highest nonzero power of the maximal ideal
in that factor would annihilate it.  Complete the generator to
a basis in each factor and use the Chinese remainder theorem.
Thus $\GL_2(A/c)$ acts transitively on these submodules, the
points of $\PP^1(A/c)$, including the $\#(A/c)$ distinct points
$[1:t]$ for $t\in A/c$.  By Theorem~\ref{thm:A}(a) the image at
level $c$ has index at most $C$, so its orbit of $\ker f$ has
at least $\#\PP^1(A/c)/C$ elements.  Stability under $G_{L'}$
bounds this orbit by $[G_L:G_{L'}]\le[L':L]\le d$.
Therefore $\#\ker f=\#(A/c)\le\#\PP^1(A/c)\le Cd$.

(b) For a unit $a$, $\phi[a]=0$, the division field is $L$
and the automorphism group of the zero module has order one.
For a nonunit $a\ne0$, projection of Theorem~\ref{thm:A}(a)
gives index at most $C$ in $\GL_2(A/a)$.  The kernel of this
finite representation fixes exactly $L(\phi[a])$, so the order
of its image is $[L(\phi[a]):L]$, as required.
\end{proof}

For the explicit rank-two family over $k$ of Kumar and Shit
\cite[Thm.~5.1 and Cor.~5.6]{KS26}, the division-field degree
equals $\#\GL_2(A/a)$ at every nonzero level.  Their hypotheses
are odd $q\ge5$, $\Delta=-\ell^{q-1}$ for a monic prime $\ell$,
$g\in A$ prime to $\ell$, $g\equiv r_1\bmod(T^q-T)$ for some
$r_1\in\Fq^\times$, and irreducibility of $X^2-r_1X+(T-c)$
modulo $\ell$ for some $c\in\Fq$.

\section*{Changes from Version~2}

Version~3 adds exact locators, writes out several standard steps, and
states the hypotheses of the cited results of Zywina and of Cornelissen,
Kato and Kool; no result changes.

\section*{Changes from Version~1.1}

The statements of Theorems~\ref{thm:A} and~\ref{thm:C} and of
Corollary~\ref{cor:B} are unchanged.  In Section~\ref{subsec:inputs} each
result quoted from the literature is stated in the form in which it is
used, and the consequences that Version~1.1 included in these statements
are stated and proved separately: those of Facts~\ref{fact:PR}
and~\ref{fact:LN} in the paragraphs after them, the description of the
components of the quotients of Drinfeld modular curves in
Lemma~\ref{lem:components}, and potential split toric reduction for the
Jacobians of the full-level components in Lemma~\ref{lem:toric}, using the
comparison proved in Fact~\ref{fact:BL}.  As a result the numbering in
Section~\ref{subsec:inputs} has changed: Facts~2.5, 2.7 and~2.8 and
Lemma~2.9 of Version~1.1 are Facts~\ref{fact:GR}, \ref{fact:LN}
and~\ref{fact:Hr} and Lemma~\ref{lem:MLnoconst}, Fact~2.6 of Version~1.1
is no longer used (see the end of this section), and
Lemma~\ref{lem:components}, Fact~\ref{fact:BL}, Lemma~\ref{lem:toric},
Fact~\ref{fact:goodred} and Section~\ref{subsec:gonality} are new; all
other numbers are unchanged. Fact~\ref{fact:Hr} now uses the
reduced-stabilizer formulation of Hrushovski's theorem
\cite[Thm.~1.1, pp.~1--2]{RosML}, and
Lemma~\ref{lem:MLnoconst} is proved from that form.  Lemma~\ref{lem:contact} now states the bound for integral elements used
in its proof, and Proposition~\ref{prop:pair} the field over whose places
its bounds are taken.  The proofs of Lemma~\ref{lem:normalize},
Proposition~\ref{prop:det}, Lemmas~\ref{lem:amplify}, \ref{lem:nondeg},
\ref{lem:bad} and~\ref{lem:noconst},
Propositions~\ref{prop:alternative}, \ref{prop:firstlayer}
and~\ref{prop:small}, the identities \eqref{eq:ident}, \eqref{eq:ident2}
and~\eqref{eq:Lident}, and the case
$dg=0$ in Section~\ref{sec:thmC} are written out in more detail.  The account of the finiteness
argument at the small primes now credits Schweizer. The discussion of
related work describes the uniform boundedness conjecture of Poonen and the
survey of Armana, Ho and Papikian, and cites the proof of that conjecture
for $A=\Fq[T]$ in every rank in the new reference \cite[Thm.~5]{Bak26}.
Theorem numbers are added to several references, and several bibliography
entries are completed.

Version~1.1 took the gonality bound used in Section~\ref{sec:small} from
the theorem of Cornelissen, Kato and Kool (Fact~2.6 there), whose constant
is positive only for $q\ge5$.  It is replaced here by
Proposition~\ref{prop:gonality}, which holds for every $q$ and is proved in
the new Section~\ref{subsec:gonality} from the good reduction of the
Drinfeld modular curves (Fact~\ref{fact:goodred}); the first paragraph of
the proof of Proposition~\ref{prop:small} is rewritten accordingly, with an
explicit $I_*$.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}